\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=26mm]{geometry}
\usepackage{enumitem,booktabs,xcolor,xurl}
\usepackage[authoryear,round]{natbib}
\usepackage[unicode,colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\setlist{itemsep=2pt,topsep=4pt}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}
\newcommand{\Lat}{\operatorname{Lat}}\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Ind}{\operatorname{Ind}}\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rank}{\operatorname{rank}}\newcommand{\im}{\operatorname{im}}

\title{Symmetric-group lattices detect regularity for local algebras of rank at most four over unramified \texorpdfstring{$p$}{p}-adic integers}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode}
\date{10 December 2026}
\hypersetup{pdftitle={Symmetric-group lattices detect regularity for local algebras of rank at most four over unramified p-adic integers},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode}}
\begin{document}
\maketitle\vspace{14.5pt}
\begin{abstract}
For a complete noetherian local ring of mixed characteristic with finite
residue field, nonzerodivisor $p$, and special-fibre length at most four,
the symmetric-group lattice induction ring is polynomial on the trivial
representations exactly when the ring is regular, answering Grothendieck's
question on this class. With Swan's comparison, maximality and class
number one characterize polynomiality for number-field orders of degree
at most four. One small singular completed factor obstructs it in any degree.
For singular algebras $O[t]/(t^n+\sum_{i<n}a_it^i)$, $a_i\in pO$,
over unramified DVRs, we construct split countable sums of generic-zero
classes of exact order $\min(n,pr)$: $r$ is the first positive index
with $a_i\notin p^2O$, and the order is $n$ if none exists.
Conductor and tangent families give order-two and infinite cyclic summands.
The detectors respect all coefficient-split exact relations and kill
Young permutation classes.
\end{abstract}

\section{Regularity detected by symmetric-group lattices}

Symmetric-group lattices distinguish every singular complete local
mixed-characteristic ring whose residue field is finite, whose residue
prime is a nonzerodivisor, and whose special fibre has length at most four.
Over the regular rings in this class, their induction ring is freely
generated by the trivial representations. The distinction concerns the
Grothendieck group with all coefficient-split exact relations: a failure
to decompose individual representations is not sufficient.

Grothendieck asked which rings make this induction ring polynomial,
specifically asking whether local rings, or more generally the condition
$K_0(A)=\Z$, suffice. The question is in his Montpellier manuscript
\emph{[Groupes de Witt et formes quadratiques, groupes formels]},
cote~133, manuscript p.~28 (physical PDF p.~29), following the induction-ring
construction on p.~27 \citep{Grothendieck133}.
We use the following precise exact-category convention.
Here $\Lat_A(G)$ is the exact category of $A[G]$-modules finite
projective over the commutative coefficient ring $A$. Its admissible
sequences are all short exact sequences between such modules; they
split as sequences of $A$-modules. For local $A$ these modules are
finite free over $A$. The relations need not split equivariantly.

Write
\[
 R(A)=\bigoplus_{n\ge0}K_0\Lat_A(S_n),\qquad
 \Phi_A:\Z[h_1,h_2,\ldots]\longrightarrow R(A),\quad
 h_n\longmapsto\rho_n=[A_{\mathrm{triv}}].
\]
The degree of $h_n$ is $n$, $S_0$ is the trivial group, and
multiplication is external tensor product followed by induction
from $S_a\times S_b$ to $S_{a+b}$. For a partition $\lambda$ of
$n$, $\Phi_A(h_\lambda)=[A[S_n/S_\lambda]]$, where
$S_\lambda=\prod_iS_{\lambda_i}$. Their integral span is the
\emph{Young span}. All coefficient rings are nonzero and unital.

For a mixed-characteristic coefficient ring of residue characteristic
$p$, write
\[
 K_A(G)=\ker\bigl(K_0\Lat_A(G)\longrightarrow
                         K_0\Lat_{A[1/p]}(G)\bigr).
\]
The generic category still uses coefficient-projective modules;
$A[1/p]$ need not be a field or be reduced. Each detector below is defined
on the entire indicated Grothendieck group.

The positive arithmetic case uses Swan's lattice comparison
\citep[Theorem~3, p.~87]{Swan1963}, and the regular case the modular
Young filtrations of Dipper, James and Mathas
\citep[Theorems~3.26 and~3.30]{DipperJamesMathas1998}. The singular constructions use
Burke and Walker's mixed-characteristic hypersurface equivalence
\citep[Theorem~2.10, p.~8; Appendix~A, pp.~34--37]{BurkeWalker2012},
Orlov's supported-quotient lemmas
\citep[Lemmas~2.1, 2.5 and~2.6, pp.~3--5]{Orlov2011},
and nonconnective localization of Blumberg, Gepner and Tabuada
\citep[Proposition~7.10, pp.~794--795; Theorem~9.8, p.~808; \S9.3, pp.~814--816]{BlumbergGepnerTabuada2013}.
The negative-$K$ vanishing theorem of Antieau, Gepner and Heller
\citep[Theorem~1.1, p.~2]{AntieauGepnerHeller2019}
keeps the supported length detector valid after idempotent completion.
Thomason's dense-subcategory criterion
\citep[Corollary~2.3, p.~6]{Thomason1997} preserves the deep odd
obstruction under that completion. These inputs will be used at the specific steps where ordinary
finite-length calculations alone would be insufficient.

\begin{mainthm}[Local regularity from special-fibre length]
\label{thm:arithmetic-overview}
Let $(A,\mathfrak m,k)$ be a complete noetherian local ring of mixed
characteristic $(0,p)$. Assume that $k$ is finite, that $p$ is a
nonzerodivisor, and that $A/pA$ has composition length at most four.
Then $\Phi_A$ is an isomorphism if and only if $A$ is regular,
equivalently a DVR. Every singular case has a homomorphism on
$K_0\Lat_A(S_p)$ which kills the Young span and is nonzero on $K_A(S_p)$.
No reducedness or generic-field hypothesis is required.
\end{mainthm}

The length is over the ring's own residue field. Equivalently, the
coefficient ring has rank at most four over its complete unramified
Cohen DVR. The degree of the finite residue field over $\F_p$ is
unrestricted. This includes local algebras of absolute $\Z_p$-rank
at most four, and also larger absolute ranks.

\begin{mainthm}[Global obstructions and arithmetic classification]
\label{thm:global-overview}
Let $A$ be an order in a number field $K$. If some singular completed
local factor $A_i$ above a rational prime $p$ has
$\ell_{A_i}(A_i/pA_i)\le4$, there is an $A$-free $S_p$-lattice
outside the Young span. Consequently, if every singular completed
local factor has that length bound, then, for coefficient-projective
lattices, $\Phi_A$ is an isomorphism exactly when
$A=O_K$ and $\operatorname{Cl}(O_K)=0$.
This equivalence holds in particular when $[K:\Q]\le4$.
The positive implication for maximal orders of class number one
holds in every degree.
\end{mainthm}

The ideal-class-group condition is already visible in degree zero.
The global obstruction is realized by a coefficient-free lattice;
its proof transports detector nonvanishing, without asserting that
a completed torsion order or splitting survives algebraization.

\begin{mainthm}[Monogenic coefficients and exact torsion orders]
\label{thm:monic-overview}
Let $O$ be a characteristic-zero DVR with $v_O(p)=1$, with
arbitrary residue field, and set
\[
 A=O[t]/(F),\qquad F=t^n+\sum_{i<n}a_it^i,
 \quad n\ge2,\quad a_i\in pO.
\]
Then $\Phi_A$ is an isomorphism exactly when $a_0\notin p^2O$.
If $a_0\in p^2O$, put
\[
 r=\min\{1\le i<n:a_i\notin p^2O\},\qquad N=\min(n,pr),
\]
with $N=n$ if the set is empty. For $G=C_p$ and $S_p$, the
generic kernel contains a copy of $\bigoplus_{j\ge1}\Z/N$
which splits in $K_0\Lat_A(G)$; for $S_p$ its retraction kills
the Young span. These classes are represented by explicit
polynomial matrices over finite unramified local extensions
of $O$, with no extension needed when its residue field is
infinite. If the completion of $A$ has generic fibre a field,
then $N=n$.
\end{mainthm}

\begin{mainthm}[Uniform first-conductor obstruction]
\label{thm:first-conductor-overview}
Let $O$ be a characteristic-zero DVR with uniformizer $p$, and
let $B$ be any commutative finite free unital $O$-algebra of rank
at least two. For $A=O+pB$, $K_A(S_p)$ contains
$\bigoplus_{j\ge1}\Z/2$ as a direct summand of
$K_0\Lat_A(S_p)$, with a retraction annihilating the Young span.
The residue field is arbitrary and completeness is unnecessary.
At $p=2$ the same conclusion holds for $A=R+2B$ over every
characteristic-zero DVR $R$ of residue characteristic two,
including ramified $R$.
\end{mainthm}

\begin{mainthm}[Free abelian obstructions in odd residue characteristic]
\label{thm:odd-free-overview}
Let $O$ be a characteristic-zero DVR with uniformizer an odd prime
$p$, and let $(A,\mathfrak m)$ be a commutative local algebra finite
free over $O$, whose residue map $O/pO\to A/\mathfrak m$ is an
isomorphism. Suppose that
$p,x,y$ are linearly independent in $\mathfrak m/\mathfrak m^2$
and $xy=\alpha p^2$ for some $x,y\in\mathfrak m$ and $\alpha\in O$.
Then $K_A(S_p)$ contains $\bigoplus_{j\ge1}\Z$ as a direct
summand of the whole lattice group, with a retraction annihilating
the Young span. No completeness or residue-field restriction is
needed. In particular this holds for the quartic field order
$\Z_p[\pi^3,\pi^5]$, where $\pi^4=p$.
\end{mainthm}

The following baseline locates the arithmetic criterion. Singular local
$\Q$-algebras also have polynomial induction rings, so regularity is not
a criterion among all characteristic-zero coefficient rings. The regular,
coherent and Newton statements are credited below and are included to
specify this boundary.

\begin{mainthm}[Positive coefficients and finite characteristic]
\label{thm:baseline}
For every characteristic-zero ring $A$, $\Phi_A$ is split
injective. It is an isomorphism if $A$ is a local $\Q$-algebra,
or if $A$ is noetherian, local and regular. The latter conclusion also
holds when $A$ is coherent and local and every finitely presented $A$-module
has finite projective dimension. If $m1_A=0$ for an integer
$m\ge2$, the nonzero Newton power-sum polynomial
$P_m(h_1,\ldots,h_m)$ belongs to $\ker\Phi_A$.
\end{mainthm}

\begin{center}
\begin{tabular}{lll}
\toprule
Result & Proof & Page\\
\midrule
Local regularity & Theorem~\ref{thm:all-quartic-local} & \pageref{thm:all-quartic-local}\\
Global obstruction & Theorem~\ref{thm:global-obstruction-transfer} & \pageref{thm:global-obstruction-transfer}\\
Monic exact orders & Section~\ref{sec:unramified-distinguished-monic} & \pageref{sec:unramified-distinguished-monic}\\
First conductor & Sections~\ref{sec:first-conductor}--\ref{sec:first-conductor-odd} & \pageref{sec:first-conductor}\\
Infinite cyclic classes & Section~\ref{sec:odd-scalar-factorization} & \pageref{sec:odd-scalar-factorization}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Integral representation theory and the exact category}

Swan's theorem identifies the Grothendieck ring of lattices over
a semilocal Dedekind domain with that over its fraction field
\citep[Theorem~3, p.~87; proof, pp.~91--94]{Swan1963}.
It includes every characteristic-zero DVR and finite group.
Burroughs identifies the polynomial bialgebra for symmetric
groups over $\Z$ \citep[Proposition~1.1 and Theorem~1.2,
pp.~543--545]{Burroughs}. The regular-local proof here combines
finite coefficient resolutions with the modular unitriangularity
and integral Young filtrations recalled below. The class-group
term prevents extending the fraction-field comparison unchanged
to arbitrary global Dedekind domains: for the trivial group the
kernel is already $\operatorname{Pic}(A)$.

Heller and Reiner's localization and class-group calculations
concern Grothendieck groups over Dedekind coefficient rings
\citep[pp.~349--350, 355--356]{HellerReiner1965}.
Dress's hyperelementary induction applies to the exact group of
coefficient-projective representations over a commutative ring
\citep[\S5, pp.~209--211]{Dress1973}. It gives relations among
group-theoretic inductions; it does not assert that the Young
permutation classes span over a singular coefficient ring.
Jacobinski's groups defined by decompositions of modules
\citep[\S5, p.~17]{Jacobinski1968} and Roggenkamp's Grothendieck
groups of lattices over Bass orders
\citep[definitions, pp.~103--104; Theorem~3, p.~108]{Roggenkamp1971}
likewise require their own coefficient and exactness conventions.
In Roggenkamp's setting lattices are projective over an underlying
DVR; they are not required to be projective over the possibly
singular order itself. This distinction prevents a direct use of
those classifications for the category in this paper.

Recent support theory studies the stable categories of
coefficient-projective representations over general noetherian
rings. Barthel, Benson, Iyengar, Krause, and Pevtsova prove
stratification and costratification statements
\citep[Theorem~A, p.~2912; Corollary~10.4, p.~2941]{BarthelEtAl2025}.
Baland and Stevenson compare relative stable and singularity
categories under an Artinian self-injectivity hypothesis
\citep[Theorem~3.4, author pp.~7--8]{BalandStevenson}.
These are categorical structure theorems; the exact torsion
coordinates constructed here require additional additive
invariants and integral witnesses. For monogenic coefficients,
the indispensable categorical input is Burke--Walker's
generic-hypersurface equivalence in mixed characteristic
\citep[Theorem~2.10 and Appendix~A]{BurkeWalker2012}.

Balmer and Gallauer characterize the thick subcategory generated by
permutation modules over an arbitrary commutative noetherian coefficient
ring through cohomological singularity
\citep[Theorem~4.16, preprint p.~12]{BalmerGallauer2022}.
Their Example~3.15 (pp.~8--9) already gives a coefficient-free
representation outside that subcategory over a singular ring.
The additional assertions here concern additive classes in the exact
lattice Grothendieck group: specified generic-zero torsion orders,
split infinite summands, and classification by special-fibre length.

Earlier unpublished AI-generated studies by the same author (credited in
the Authorship and license section below) contain the regular/coherent
theorem, monogenic and curvilinear obstructions, the first arithmetic
examples, and signed Tate multiplicities for free abelian obstructions
over singular quadrics and dyadic coefficient rings. The arithmetic
classification here uses the quartic tangent analysis and transfer of a
completed generic obstruction to a globally free lattice; the uniform
first-conductor construction treats arbitrary finite free coefficient
algebras and, at two, arbitrary ramification; and the scalar
factorization criterion gives free abelian classes in finite quartic
orders at every odd prime, with arbitrary residue field and without
completeness. All proofs needed for these statements are given below.

\section{Proof overview}\label{sec:proof-overview}

Over a regular local coefficient ring, finite resolutions identify
the lattice Grothendieck group with the group of all finite
representations. After inverting the residue characteristic the
group algebra splits into matrix algebras. Modular Young
filtrations show that the torsion boundary is zero. Over a
singular ring the finite-resolution step fails, and new exact
classes can remain even when their generic representations agree.

The first-conductor construction records homology together with
operators coming from the coefficient ring. In the dyadic case
the extra datum is an idempotent defined after a flat coefficient
extension. The connecting homomorphism of an exact sequence
interchanges that idempotent and its complement. Simple objects
fixed by complementation therefore give parity invariants on
the whole lattice group. Explicit involutions have one such
simple as their homology and are isomorphic to their sign twists,
which proves exact order two. The odd-prime construction uses
the complete two-periodic Tate module and its coefficient
boundaries. It obeys the corresponding parity-shift identity.
Free scalar orbits separate the normalizer twists required for
induction from $C_p$ to $S_p$.

For $xy=\alpha p^2$, two separate tangent directions enter an
integral cyclotomic conjugation. Its Tate module is simple and
has no isomorphism to a parity-shifted parameter module. The
difference of the two composition multiplicities is therefore
integer-valued. The same scalar-orbit argument gives a retraction
onto countably many infinite cyclic classes.

For a monic defining equation, finite polynomial matrix
factorizations give a mesh of lattices and its torsion relation.
To prove the relation is sharp one passes to the generic
hypersurface pencil and keeps the singularity category supported
at the selected parameter. A finite-length invariant modulo $N$
survives idempotent completion. The support qualification is
essential: forgetting it can identify a class with zero through
an Euler cancellation. The first coefficient of valuation one
determines the first possible obstruction to constructing a
root in the pencil, and hence the integer $N$.

For relative special-fibre length at most four, the fibre is curvilinear,
has square-zero radical, or has Hilbert function $(1,2,1)$.
The first two cases reduce to the preceding theorems. In the
third, coefficient boundaries handle visible tangent directions;
hidden odd directions reduce to quadratic nodes or a deeper
quadratic equation. Dyadic nodes, ordinary cusps, and higher
tangency require distinct additive invariants. Each construction
is defined on every lattice before its value on the witness is
computed. Finally a determinant-one approximation algebraizes
a generically free completed lattice. This transports
nonvanishing to a globally free lattice without asserting
preservation of its completed torsion order.

\section{Independence and positive coefficient rings}\label{sec:positive}

We first identify the part of the question which is independent of
singularities.

\begin{proposition}\label{prop:split}
For every characteristic-zero ring $A$, the map $\Phi_A$ has a
graded ring retraction. If $A$ is a local $\Q$-algebra, it is an
isomorphism.
\end{proposition}
\begin{proof}
The ring $A\otimes_{\Z}\Q$ is nonzero: otherwise a nonzero integer
would kill $1_A$. Choose a prime of this ring and its residue field
$F$. The composite $A\to F$ has characteristic zero. Extension of
scalars preserves admissible sequences, even when it is not flat,
because their underlying coefficient sequences split. It therefore
gives $R(A)\to R(F)$. Classical symmetric-group character theory
identifies $R(F)$ with $\Z[h_1,h_2,\ldots]$ by the Young classes
\citep[Theorems~2.5 and~2.16, pp.~21 and~28]{Craven}.
The composite with $\Phi_A$ is the identity, proving split
injectivity.

If $A$ is local and contains $\Q$, the rational split Wedderburn decomposition
gives
\[
 A[S_n]\simeq\prod_{\lambda\vdash n}\operatorname{Mat}_{d_\lambda}(A).
\]
Morita equivalence identifies a coefficient-projective representation
with one finite projective multiplicity module for each partition.
Since $A$ is local, every multiplicity module is free. Hence its
Grothendieck group has one integral basis vector for each partition.
The transition from Young permutation modules to irreducibles is
integral unitriangular. This proves the claimed isomorphism in every
degree, compatibly with induction.
\end{proof}

\begin{theorem}\label{thm:regular}
If $A$ is a noetherian regular local ring of characteristic zero,
$\Phi_A$ is an isomorphism.
\end{theorem}
\noindent\emph{Proof idea.} Finite coefficient resolutions reduce the question to the localization
sequence for all finite modules. The modular Young filtrations of Dipper,
James and Mathas make its torsion image vanish; the remaining generic
group has the classical Young basis.

\begin{proof}
Fix $G=S_n$ and put $d=\dim A$. Any finite $A[G]$-module admits
successive finite free $A[G]$-covers. After $d$ steps the remaining
kernel is projective, hence free, over $A$, since the global
dimension of $A$ is $d$
\citep[Proposition~10.110.1, Tag~00O7]{Stacks}. Thus every finite $A[G]$-module has a finite
resolution by lattices. The lattice category is closed under
extensions and kernels of surjections between its objects. Taking
the alternating class of such a resolution gives
\[
 K_0(\Lat_A(G))\simeq G_0(A[G]).
\]
Independence of resolution follows by comparison and the horseshoe
construction: a bounded acyclic complex of coefficient-free modules
has coefficient-free cycles, by splitting successively from its
right-hand end.

If the residue characteristic is zero, Proposition~\ref{prop:split}
applies. Otherwise let it be $p$, and put $B=A/pA$, $C=A[1/p]$.
Localization gives
\[
 G_0(\mathcal T)\longrightarrow G_0(A[G])
       \longrightarrow G_0(C[G])\longrightarrow0,
\]
where $\mathcal T$ consists of finite modules killed by a power of
$p$. A power-of-$p$ filtration reduces its image to finite
$B[G]$-modules.

The simple $\F_p[S_n]$-modules are absolutely irreducible and their
classes are integral combinations of reductions of Young permutation
lattices. These are the splitting and triangularity facts of modular
symmetric-group theory: Specht modules indexed by $p$-regular
partitions give a unitriangular decomposition matrix, and Young's
rule expresses Specht classes integrally in permutation classes
\cite[Theorems~3.26 and~3.30; Definition~3.28; Corollary~4.15, author pp.~12--13 and~18]{DipperJamesMathas1998} and \cite[Theorem~3.12, author p.~18]{Mathas2002}.
For the convention indexing the simple modules by $p$-regular
partitions, see also \cite[Proposition~2.10 and Corollary~2.14,
pp.~26--27]{Craven}.
Let $J$ be the radical of $\F_p[G]$. The nilpotent ideal
$B\otimes_{\F_p}J$ filters any finite $B[G]$-module. By the split
semisimple quotient and Morita equivalence, the factors are finite
direct sums of modules $M\otimes_{\F_p}D$, where $M$ is a finite
$B$-module with trivial action and $D$ is a simple $\F_p[G]$-module.
Tensoring modular composition relations with the vector space $M$
is exact. Therefore it suffices to kill the classes
$[M\otimes_A Y]$, where $Y$ is a Young permutation lattice over $A$.

Resolve $M$ by a finite free $A$-resolution $F_\bullet$ and tensor
with $Y$. Its alternating class is
\[
 [M\otimes_A Y]=\sum_i(-1)^i\rank_A(F_i)[Y]=0.
\]
Indeed $pM=0$, and $p$ is a nonzero element of the regular local
domain $A$, so the Euler rank is zero. Consequently localization
identifies $G_0(A[G])$ with $G_0(C[G])$.

Finally $G_0(A)=\Z[A]$ surjects onto $G_0(C)$, while rank over the
fraction field sends $[C]$ to $1$. Thus $G_0(C)=\Z[C]$. The rational
split matrix decomposition of $C[G]$ now gives one copy of $\Z$
for each partition of $n$. The Young classes form an integral basis
and are precisely the induction monomials in the $\rho_i$.
\end{proof}

\subsection{A relation in finite characteristic}

The following argument works also in composite characteristic and
does not use a classification of modular representations.

\begin{proposition}\label{prop:newton}
If $m1_A=0$ with $m\geq2$, then
$P_m(\rho_1,\ldots,\rho_m)=0$, where $P_m$ is the $m$th Newton
power-sum polynomial in the complete symmetric functions.
\end{proposition}
\begin{proof}
Let $\epsilon_j$ denote the sign class of $S_j$, and set
$\rho_0=\epsilon_0=1$. Contract the exterior algebra of the
permutation lattice $A^r$ by the sum-of-coordinates map.
Exterior multiplication by a chosen basis vector is a coefficient
contracting homotopy. The cycles are free, and the equivariant
Euler relation is
\[
 \sum_{j=0}^r(-1)^j\rho_{r-j}\epsilon_j=0\quad(r>0),
\]
because $\bigwedge^j A^r$ is induced from sign on $S_j$ and trivial
on $S_{r-j}$. Therefore, for
$H(z)=\sum_{r\geq0}\rho_rz^r$ and
$E(z)=\sum_{j\geq0}\epsilon_jz^j$, one has $H(z)E(-z)=1$.

Write $V=\ker(A^m\xrightarrow{\sum}A)$. Its basis is
$e_i-e_m$, $1\leq i<m$. Since $m=0$ in $A$, the invariant vector
$v=\sum_{i=1}^m e_i$ equals $\sum_{i<m}(e_i-e_m)$ and belongs to
$V$. It is primitive, so $W=V/Av$ is free of rank $m-2$.
The exterior-power filtration for $0\to Av\to V\to W\to0$
gives
\[
 [\textstyle\bigwedge^iV]=
 [\textstyle\bigwedge^iW]+[\textstyle\bigwedge^{i-1}W].
\]
Alternation cancels these terms. Using instead
$0\to V\to A^m\to A\to0$ expresses its alternating sum as
\[
 0=\sum_{j=0}^{m-1}(m-j)(-1)^j\rho_{m-j}\epsilon_j.
\]
This is the coefficient of $z^m$ in $zH'(z)E(-z)=zH'(z)/H(z)$,
which is the defining Newton identity. The integral polynomial is
nonzero, since its $h_m$ coefficient is $m$.
\end{proof}

For example, characteristic two gives $2\rho_2-\rho_1^2=0$.
The integer coefficient $2$ is a coefficient in the Grothendieck
group, and has not been reduced modulo the coefficient
characteristic.

\subsection{Coherent coefficients}
\begin{proposition}\label{prop:regular-coherent}
Suppose $A$ is a commutative coherent local ring of characteristic zero
and every finitely presented $A$-module has finite projective dimension.
Then $\Phi_A$ is an isomorphism. In particular every characteristic-zero
valuation domain has this property.
\end{proposition}

\noindent\emph{Proof idea.} The finite-resolution argument above needs coherence to preserve finite
presentation, but it does not need a common bound on projective dimensions.
The additional point is Euler-rank vanishing after localization, without
assuming that the coefficient ring is a domain.

\begin{proof}
Write $G_0^{\mathrm{fp}}$ for the Grothendieck group of finitely
presented modules. For a finite group $G$, a module finitely presented
over $A[G]$ is finitely presented over $A$. Conversely, if an
$A[G]$-module is finitely presented over $A$, choose a finite free
$A[G]$-cover. Its kernel is finitely presented over $A$, by coherence,
and hence finitely generated over $A[G]$. This proves the converse.
The same argument for kernels of matrices shows that $A[G]$ is
coherent, so these module categories are abelian.

Repeated finite free $A[G]$-covers eventually have a kernel projective
over $A$: the finite projective dimension of the coefficient module
decreases at each step. This final kernel is finite free over the local
ring $A$. The resolution argument from the regular-local proof therefore
gives
\[
 K_0(\Lat_A(G))=G_0^{\mathrm{fp}}(A[G]),\qquad
 G_0^{\mathrm{fp}}(A)=\Z[A].
\]
Here independence of the Euler class follows by comparison of
resolutions and the usual split acyclic-complex calculation; the
horseshoe construction makes it additive on exact sequences.

If the residue characteristic is zero, $A$ is a $\Q$-algebra and the
earlier theorem applies. Otherwise let the residue characteristic be
$p$. Localization of finitely presented modules at $p$ has as its
kernel the modules killed by a power of $p$, and gives the finitely
presented module category over $A[1/p][G]$. To see that no finiteness
condition is lost, descend a finite presentation by clearing its
denominators; kernels, images and cokernels remain finitely presented
by coherence. The same clearing of denominators applies to exact
relations. The modular radical filtration and Young triangularity used
in Theorem~\ref{thm:regular} thus apply to this localization sequence.

For completeness, the required Euler-rank vanishing does not assume
that $A$ is a domain. A finitely presented coefficient module $M$
annihilated by $p$ has a finite free resolution. After inversion of
$p$ this is a bounded acyclic complex of projective modules, hence a
split complex. The ring $A[1/p]$ is nonzero, since $A$ has characteristic
zero. Taking ranks at a prime of this ring proves that the alternating
free rank of the resolution is zero. Its tensor product with any Young
lattice therefore has zero class. The modular filtration now proves
\[
 G_0^{\mathrm{fp}}(A[G])\simeq
 G_0^{\mathrm{fp}}(A[1/p][G]).
\]
Also localization makes $G_0^{\mathrm{fp}}(A[1/p])$ a quotient of
$\Z[A]$, and the same rank map shows that this quotient is $\Z$.
Every finitely presented module over $A[1/p]$ has a finite projective
resolution by descending its presentation. Hence its $G_0$ equals its
$K_0$. The rational split matrix-algebra decomposition of the symmetric
group algebra completes the proof, degree by degree.

Finally, a finite matrix over a valuation domain can be diagonalized
by row and column operations. Choose a nonzero entry dividing all the
other entries, clear its row and column, and repeat on the smaller
matrix. The divisibility ordering of a valuation domain permits each
step. Thus a finitely presented module is a finite direct sum of free
modules and modules $A/(a)$, with $a\ne0$; each latter module has the
free resolution $0\to A\xrightarrow{a}A\to A/(a)\to0$.
This also proves coherence and verifies the hypotheses.
\end{proof}

\section{First-conductor coefficient rings}
\label{sec:first-conductor}

The detector records a coefficient-linear idempotent on residual Tate
homology. An exact sequence's connecting map interchanges that idempotent
with its complement, so the multiplicities of complement-fixed simples
are additive modulo two on the whole lattice category. The witnesses
below realize those simples and an integral sign twist proves exact order
two. This constructs obstructions uniformly in the finite algebra whose
first congruence neighbourhood defines the coefficient ring.

\begin{theorem}\label{thm:first-conductor}\label{cor:first-conductor-general}
Let $O$ be a characteristic-zero DVR with uniformizer the prime
integer $p$, and let $B$ be a commutative finite free unital
$O$-algebra of rank at least two. Put $A=O+pB$.
There are homomorphisms
\[
 s:\bigoplus_{j\ge1}\Z/2\longrightarrow K_0\Lat_A(S_p),\qquad
 \eta:K_0\Lat_A(S_p)\longrightarrow\bigoplus_{j\ge1}\Z/2
\]
such that $\eta s=1$, the image of $s$ is in $K_A(S_p)$, and
$\eta$ annihilates the Young span. The residue field is arbitrary;
$O$ need not be complete. No locality, reducedness, or monogenicity
condition is imposed on $B$.
\end{theorem}

At $p=2$ the hypothesis that $O$ is unramified can be removed.
The conductor is then $2B$, rather than the maximal-ideal multiple
of $B$.

\begin{theorem}\label{thm:ramified-first-conductor}
Let $R$ be a characteristic-zero DVR with uniformizer $\pi$ and
residue field $k$ of characteristic two. Let $B$ be a commutative
finite free unital $R$-algebra of rank $d\ge2$, and put $A=R+2B$.
Then $A$ is a singular local ring, and the conclusion of
Theorem~\ref{thm:first-conductor} holds for $S_2=C_2$ over $A$.
\end{theorem}

\subsection{An idempotent on residual homology}

The element $1$ is primitive in the free $R$-module $B$: if
$1\in\pi B$, multiplication by an inverse of $\pi$ in the finite
$R$-algebra $B$ would give $B=\pi B$, contrary to Nakayama's lemma.
Choose a basis $1,b_1,\ldots,b_{d-1}$. Then
\[
 A=R\cdot1\oplus\bigoplus_{i=1}^{d-1}R\cdot2b_i,
 \qquad \mathfrak m_A=\pi R+2B,
 \qquad \mathfrak m_A^2=\pi\mathfrak m_A.
\]
Indeed every maximal ideal lies over $(\pi)$, and the nonconstant
basis elements of $A/\pi A$ have square-zero product. This proves
locality. The last equality follows from $2/\pi\in R$.
The $R$-module $\mathfrak m_A$ has rank $d$, so
$\dim_k\mathfrak m_A/\mathfrak m_A^2=d>1=\dim A$.

Put $S=R/2R$ and $D=B/2B$. Thus $A/2B=S$, and $D$ is finite
free over the Artinian local ring $S$. Define a category
$\mathcal C(S,D)$ whose objects are finite $S$-modules $H$
equipped with a $D$-linear idempotent $E$ on $D\otimes_SH$.
Morphisms are $S$-linear maps whose $D$-extensions intertwine the
idempotents. Flatness of $D$ shows that kernels and cokernels
inherit this structure. The category is abelian and of finite
length. It has an exact involution
\[
 \tau(H,E)=(H,1-E).
\]
Every simple object is killed by $\pi$: its image under the
nilpotent central endomorphism $\pi$ is a subobject and cannot
equal a nonzero simple object. Its simples therefore are exactly
the simples of $\mathcal C(k,B/\pi B)$.

For an $A$-free lattice $L$ with involution $g$, set $\delta=g-1$,
$V=L/2BL$ and $H=\ker\bar\delta/\im\bar\delta$.
Here $BL$ means $B\otimes_AL$, and $2BL\subset L$ under a
coefficient basis; the definition is independent of that basis.
The identity $\delta^2=-2\delta$ gives $\bar\delta^2=0$.
Flatness identifies $D\otimes_SH$ with the homology on $BL/2BL$.
For a cycle represented by $v\in BL$ define
\begin{equation}\label{eq:first-conductor-idempotent}
 E[v]=[-\delta v/2].
\end{equation}
The division is unique because $BL$ is $2$-torsion-free.
The identity $\delta^2=-2\delta$ shows that the output is a
cycle, changing $v$ by $2u$ or by $\delta u$ changes it by a
boundary, and $E^2=E$. This defines a functor
$F:\Lat_A(C_2)\to\mathcal C(S,D)$ on objects and morphisms.

For an admissible sequence $0\to L'\to L\to L''\to0$, a
coefficient splitting writes
\[
 \delta=\begin{pmatrix}\delta'&X\\0&\delta''\end{pmatrix},
 \qquad \delta'X+X\delta''=-2X.
\]
Its homology connecting map $\partial:H''\to H'$ satisfies
\begin{equation}\label{eq:first-conductor-connecting}
 E'\partial+\partial E''=\partial.
\end{equation}
To check this, lift a cycle $v$ with $\delta''v=2w$.
The class $\partial[v]$ is represented by $Xv$; applying
\eqref{eq:first-conductor-idempotent} to the two composites gives
$[Xv+Xw]$ and $[-Xw]$. These formulas hold after flat extension
to $D$, which is precisely the required identity of idempotents.
Let $C$ be the image of $\partial$ as a subobject of $F(L')$.
Writing the other two homology images as $A_0,B_0$ gives
\[
 [F(L')]=[C]+[A_0],\quad [F(L)]=[A_0]+[B_0],\quad
 [F(L'')]=[B_0]+[\tau C].
\]
Consequently
\begin{equation}\label{eq:first-conductor-whole-additivity}
 [F(L')]+[F(L'')]-[F(L)]=[C]+[\tau C].
\end{equation}
For each simple $U\cong\tau U$, its composition multiplicity in
$F(L)$ modulo two is therefore additive on every admissible
sequence. This is a homomorphism on the entire exact
Grothendieck group. For the trivial lattice $E=0$ and all simple
factors are $(k,0)$; for the regular lattice $H=0$.

\subsection{Witnesses and infinitely many coordinates}

Choose $z\in B$ whose residue $z_0\in D_0=B/\pi B$ is outside
$k\cdot1$. For $T\in\GL_n(R)$ put $Z=zT$ and $r=2/\pi$.
The following matrix has entries in $A$:
\begin{equation}\label{eq:first-conductor-ramified-witness}
 g_Z=\begin{pmatrix}
 I-2Z&\pi I\\2rZ(I-Z)&-I+2Z
 \end{pmatrix}.
\end{equation}
Indeed, over $B$ it equals $Pg_0P^{-1}$, where
\[
 P=\begin{pmatrix}I&0\\rZ&I\end{pmatrix},\qquad
 g_0=\begin{pmatrix}I&\pi I\\0&-I\end{pmatrix}.
\]
Thus $g_Z^2=I$, and its generic representation is $n$ copies of
the regular representation. This is an isomorphism of
representations even if $B[1/2]$ is nonreduced. Also
\[
 J=\begin{pmatrix}I&0\\r(2Z-I)&-I\end{pmatrix}\in\GL_{2n}(A)
\]
satisfies $J^2=I$ and $Jg_Z=-g_ZJ$. If $L_T$ is this lattice,
the standard coefficient-split sign sequence
\[
 0\longrightarrow L_T\otimes\operatorname{sgn}
 \longrightarrow A[C_2]\otimes_A L_T\longrightarrow L_T
 \longrightarrow0
\]
has middle term $2n$ regular lattices, with diagonal action.
It follows that
\[
 x_T=[L_T]-n[A[C_2]]\in K_A(C_2),\qquad 2x_T=0.
\]

Modulo $2B$, the differential $g_Z-I$ is
$\left(\begin{smallmatrix}0&\pi I\\0&0\end{smallmatrix}\right)$.
Its homology is
\[
 H=(S/\pi S)^n\oplus\operatorname{ann}_S(\pi)^n\cong k^{2n}.
\]
Use the vectors $re_2$ for the second summand. Formula
\eqref{eq:first-conductor-idempotent} gives the idempotent
\begin{equation}\label{eq:first-conductor-simple-idempotent}
 E(Z_0)=\begin{pmatrix}
 Z_0&-I\\-Z_0(I-Z_0)&I-Z_0
 \end{pmatrix},\qquad Z_0=z_0\bar T,
\end{equation}
on $D_0\otimes_k k^{2n}$. The constant matrix
$\left(\begin{smallmatrix}I&0\\-I&-I\end{smallmatrix}\right)$
intertwines this idempotent with its complement.

Extend $1,z_0$ to a $k$-basis of $D_0$ and first take
$Z_0=uz_0$ for an indeterminate $u$. Let $E_i(u)$ be the
coefficient matrices of \eqref{eq:first-conductor-simple-idempotent}.
The coefficient $E_0$ of $1$ has trace one, and that of $z_0$ is
\[
 E_1(u)=\begin{pmatrix}u&0\\u+au^2&u\end{pmatrix},\qquad
 E_1(u)^2=u^2I,
\]
where $a$ is the coefficient of $z_0$ in $z_0^2$.
Since $E_0(0)=\left(\begin{smallmatrix}0&1\\0&1\end{smallmatrix}\right)$,
direct multiplication gives
\[
 \det[E_0(u),E_1(u)]=u^2+O(u^3)\ne0.
\]
Outside its finite zero set these matrices generate the full
two-by-two matrix algebra after algebraic closure: $E_0$ has
distinct eigenvalues because its trace is one in characteristic
two, and the invertible commutator forces both off-diagonal
entries of $E_1$ in an eigenbasis to be nonzero. The same full
matrix algebra is generated over the coefficient field by
extension and dimension.

If $k$ is infinite, choose countably many nonzero $u_j\in k$
outside that zero set with distinct squares. The resulting
two-dimensional objects $U_j$ are simple, are fixed by $\tau$,
and are pairwise nonisomorphic since $E_1^2=u_j^2I$.
If $k=\F_q$, choose distinct sufficiently large prime degrees
$n_j$, and choose $u_j\in\F_{q^{n_j}}\setminus k$ outside the
same finite exceptional set. Then $u_j^2$ generates that field.
Regard \eqref{eq:first-conductor-simple-idempotent} on
$\F_{q^{n_j}}^2$ as a $k$-object. Its coefficient algebra
contains the whole field through $E_1^2$ and then its full
matrix algebra, so it is simple. Distinct dimensions separate
these objects. Lift multiplication by $u_j$ to an invertible
matrix $T_j$ over $R$; in the infinite-field case use the
one-by-one matrix lifting $u_j$.

The resulting $F(L_{T_j})$ is exactly $U_j$, on a single residue
layer. Let $\eta_j$ be $U_j$-multiplicity modulo two. Equations
\eqref{eq:first-conductor-whole-additivity} and
\eqref{eq:first-conductor-simple-idempotent} give
$\eta_i(x_{T_j})=\delta_{ij}$; each $\eta_j$ kills the trivial
and regular lattices. Every object has finite length, so these
coordinates define a map to the direct sum. The map sending the
$j$th basis vector to $x_{T_j}$ is its section. This proves
Theorem~\ref{thm:ramified-first-conductor} and the dyadic case of
Theorem~\ref{thm:first-conductor}.

\begin{example}\label{ex:first-conductor-dual-numbers}
The smallest nilpotent example is $A=\Z_2[t]/t^2$.
Write $B=\Z_2[z]/z^2$ and identify $A=\Z_2+2B$ by $t=2z$.
On $A^2$ take
\[
 g=\begin{pmatrix}1-t&2\\t&-1+t\end{pmatrix},\qquad
 J=\begin{pmatrix}1&0\\t-1&-1\end{pmatrix}.
\]
Multiplication gives $g^2=J^2=I$ and $Jg=-gJ$.
Thus $x=[(A^2,g)]-[A[C_2]]$ is killed by two, and the
generic conjugacy above shows $x\in K_A(C_2)$.
Its residual homology is $k^2$, $k=\F_2$, with idempotent
\[
 E=E_0+zE_1,\qquad
 E_0=\begin{pmatrix}0&1\\0&1\end{pmatrix},\quad
 E_1=\begin{pmatrix}1&0\\1&1\end{pmatrix}.
\]
The two $E_0$-eigenlines are exchanged by $E_1$, so this is a
simple object of $\mathcal C(k,k[z]/z^2)$. Conjugation by $E_1$
interchanges $E$ and $1-E$. Its multiplicity modulo two is
therefore a whole-group invariant, takes value one on $x$, and
kills the trivial and regular classes. Hence $x$ has exact
order two, also after quotient by the Young span.
\end{example}

\section{First-conductor orders at an odd prime}\label{sec:first-conductor-odd}

The following construction uses the complete graded Tate module, rather
than a single coefficient boundary.  This is necessary when the special
fibre has several independent nilpotent directions.

\begin{theorem}\label{thm:shallow-odd-orders}
Let $p$ be an odd prime, let $O$ be a characteristic-zero DVR
with uniformizer $p$ and residue field $k$, and let $B$ be a nonzero commutative $O$-algebra finite free of rank $d\ge2$.
Set $A=O+pB\subset B$.  Then the generic specialization kernel in
$K_0(\operatorname{Lat}_A(S_p))$ contains a split countable sum of
copies of $\mathbb Z/2$.  Its retraction is defined on the whole
Grothendieck group and kills every Young permutation class.
The residue field is arbitrary and $O$ need not be complete.
No locality, reducedness, or monogenicity hypothesis is imposed on $B$.
\end{theorem}

\subsection{Coefficient boundaries and a graded algebra}

Choose an $O$-basis $1,b_1,\ldots,b_{d-1}$ of $B$, put $x_i=pb_i$,
and write
\[
 b_ib_j=c_{ij,0}+\sum_k c_{ij,k}b_k,\qquad c_{ij,k}\in O.
\]
Then $1,x_1,\ldots,x_{d-1}$ is an $O$-basis of $A$ and
\begin{equation}\label{eq:shallow-products}
 x_ix_j=p^2c_{ij,0}+p\sum_kc_{ij,k}x_k.
\end{equation}
In particular $A$ is local with maximal ideal
$\mathfrak m=(p,x_1,\ldots,x_{d-1})$ and residue field $k$.
The maximal ideal of $A/pA$ is square-zero and has dimension $d-1$.

Let $L$ be an $A$-free $C_p$-lattice and $V=L/\mathfrak mL$.
Use the complete two-periodic cyclic Tate resolution
\citep[II, Propositions~3.4 and~3.6, pp.~81--82]{Milne2020}.
Its differentials alternate between $T-I$ and
$N(T)=I+T+\cdots+T^{p-1}$; write them uniquely as
\[
 d_a=X_a+\sum_i x_iY_{i,a},\qquad X_a,Y_{i,a}\text{ matrices over }O.
\]
Comparison of coefficients in $d_{a+1}d_a=0$ gives
\begin{align}
 X_{a+1}X_a&=-p^2\sum_{i,j}c_{ij,0}Y_{i,a+1}Y_{j,a},
 \label{eq:shallow-constant}\\
 X_{a+1}Y_{k,a}+Y_{k,a+1}X_a
 &=-p\sum_{i,j}c_{ij,k}Y_{i,a+1}Y_{j,a}.
 \label{eq:shallow-linear}
\end{align}
For an integral lift $v$ of a cycle with $X_av=pw$, define
\[
 \beta[v]=[w],\qquad \delta_i[v]=[Y_{i,a}v].
\]
These are odd operators on
$H=\widehat H^0(C_p,V)\oplus\widehat H^1(C_p,V)$.
They are connecting homomorphisms for the coefficient quotients
$A\to O/p^2$, which sends the $x_i$ to zero, and
$A\to k[\epsilon]/\epsilon^2$, which sends $p$ to zero and
$x_j$ to $\delta_{ij}\epsilon$, respectively.
The product formula makes both maps well-defined.
It proves independence of lifts and naturality, also for an arbitrary
change of an $A$-basis.  Alternatively, the constant coefficient of
a chain-map identity has an error divisible by $p^2$, and its $x_i$
coefficient is a chain homotopy modulo $p$.
Equations \eqref{eq:shallow-constant}--\eqref{eq:shallow-linear} give
\begin{equation}\label{eq:shallow-boundary-relations}
 \beta^2=-\sum_{i,j}\bar c_{ij,0}\delta_i\delta_j,
 \qquad
 \beta\delta_k+\delta_k\beta
    =-\sum_{i,j}\bar c_{ij,k}\delta_i\delta_j.
\end{equation}
For the first identity divide $X_{a+1}X_av$ twice by $p$.
For the second apply \eqref{eq:shallow-linear} to $v$, replace
$X_av$ by $pw$, and divide by $p$.

Put $Q(z)=(N(z)-p)/(z-1)\in\mathbb Z[z]$ and define the
periodic degree-minus-one homotopy by $h_a=I$ for even $a$ and
$h_a=-Q(T)$ for odd $a$.  It satisfies $dh+hd=pI$.
On the Tate groups of $V$ it is an odd operator, using periodicity,
and satisfies
\begin{equation}\label{eq:shallow-h-relations}
 h^2=0,\qquad \beta h+h\beta=I,\qquad \delta_i h+h\delta_i=0.
\end{equation}
Indeed the action of $T$ on Tate cohomology is the identity, so
$h^2=-Q(1)=-p(p-1)/2=0$ over $k$, using that $p$ is odd.
For the second formula, the homotopy identity on the coefficient
quotient $O/p^2$ sends $dv=pw$ to
$d(hv)=p(v-hw)$; divide by $p$ and pass to cohomology.
For the third formula expand $h=H+\sum_i x_iK_i$ and compare
its $x_i$ coefficient in $dh+hd=pI$ modulo $p$.
This says that $\delta_i h+h\delta_i$ is a chain homotopy.

Let $\mathcal U$ be the $\mathbb Z/2$-graded associative $k$-algebra
with odd generators $b,z_1,\ldots,z_{d-1},h$ and the relations
\eqref{eq:shallow-boundary-relations}--\eqref{eq:shallow-h-relations},
where $b,z_i$ replace $\beta,\delta_i$.
Thus $H(L)$ is a finite-dimensional graded $\mathcal U$-module.
All maps of lattices induce even $\mathcal U$-linear maps.

For an admissible exact sequence of lattices, its Tate connecting map
anticommutes with every one of $\beta,\delta_i,h$.
For completeness, choose a coefficient splitting and write every
Tate differential in upper triangular blocks.  The off-diagonal
coefficient of the square of the differential gives the sum of the
two composites with $\delta_i$ as a boundary; the additional terms
from \eqref{eq:shallow-products} are divisible by $p$ and disappear.
For $\beta$, divide the constant off-diagonal identity by $p$;
its additional terms are divisible by $p^2$, so again disappear.
Finally the off-diagonal homotopy identity $dh+hd=pI$ gives the
anticommutation with $h$ after reduction modulo $\mathfrak m$.
These calculations also show that all three assertions use the usual
Tate connecting signs, with no characteristic-two convention.
Consequently the connecting map is an even module map into the
parity shift $\Pi H$, on which each odd generator acts with a minus sign.

\begin{lemma}\label{lem:shallow-simple-parity}
If a simple finite-dimensional graded $\mathcal U$-module $S$
is isomorphic to $\Pi S$, then
\[
 \nu_S(L)=[H(L):S]\pmod2
\]
defines a homomorphism $K_0(\operatorname{Lat}_A(C_p))\to\mathbb Z/2$.
Here $[H:S]$ is the Jordan--H\"older multiplicity in the category of
graded modules and even morphisms.  If some $z_i$ acts nontrivially
on $S$, this homomorphism vanishes on every lattice extended from $O$.
\end{lemma}

\begin{proof}
The category of finite-dimensional graded modules is abelian and
of finite length, since every proper submodule decreases vector-space
dimension.  Its Grothendieck group is free on its simple isomorphism
classes.  For an admissible sequence with Tate modules $H',H,H''$,
let $K$ be the kernel of $H'\to H$.  Exactness of the two-periodic
long exact sequence gives, in that Grothendieck group,
\[
 [H']-[H]+[H'']=[K]+[\Pi K].
\]
Taking $S$-multiplicity makes the right side even because $S\cong\Pi S$.
For a lattice defined over $O$, every $\delta_i$ vanishes.  Thus all
its composition factors are annihilated by every $z_i$, and none
can be $S$ when the indicated action on $S$ is nonzero.
\end{proof}

\subsection{Explicit witnesses and their simple Tate modules}

Choose $u\in B$ whose image in $B/pB$ is outside $k\cdot1$, and
write $\bar u=u_0+\sum_i u_i\bar b_i$ with $u_i\in k$.
At least one $u_i$, say $u_{i_0}$, is nonzero.
Let $O'/O$ be a finite unramified local extension with residue field
$k'$, and choose $c\in O'^\times$ whose residue $\eta$ generates
$k'/k$.  Set $B'=O'\otimes_OB$, $A'=O'\otimes_OA$, and put
\[
 \epsilon=pu,\qquad \alpha=1+pcu^2,
\]
\begin{equation}\label{eq:shallow-v}
 v=-c\left(1+\sum_{j=2}^p\binom pj p^{j-2}c^{j-1}u^{2j-2}\right).
\end{equation}
All nonconstant summands in the parentheses belong to $pB'$:
for $j<p$, $p$ divides $\binom pj$, and for $j=p$, $p^{p-2}$
is divisible by $p$.  Thus $v\in A'^\times$, since its residue
in the local ring $A'$ is $-\eta$.  Binomial expansion gives the
exact polynomial identity
\begin{equation}\label{eq:shallow-alpha-relation}
 \alpha^p+\epsilon^2v=1.
\end{equation}
No division by $u$ is used; formula \eqref{eq:shallow-v} is valid
also when $u$ is a zero-divisor.

Let $C_\alpha$ be the companion matrix of
$q_\alpha(z)=(z^p-\alpha^p)/(z-\alpha)$ in its power basis.
Write $a$ for its last coordinate row and $b_0$ for its first
coordinate column.  For $j=0,1,2$ put
\[
 T_j=\begin{pmatrix}
 \alpha&\epsilon^j a\\
 v\epsilon^{2-j}b_0&C_\alpha
 \end{pmatrix}.
\]
Its characteristic polynomial is
$(z-\alpha)q_\alpha(z)-v\epsilon^2=z^p-1$.
Cayley--Hamilton gives $T_j^p=I$ over $A'$.
The endpoint modules $M_0,M_2$ are regular: at $j=0$ the upper
coupling is a unit and the first companion vector is cyclic; at
$j=2$ the lower coupling $v$ is a unit and the first vector is cyclic.
Successive iterates give $p$ basis vectors and the relation $z^p-1$.
The maps $\operatorname{diag}(\epsilon,I)$ and
$\operatorname{diag}(1,\epsilon I)$ intertwine adjacent matrices.
They give the coefficient-split exact mesh
\[
 0\longrightarrow M_1\longrightarrow M_0\oplus M_2
                 \longrightarrow M_1\longrightarrow0.
\]
Explicitly the maps on coefficient vectors are
\[
 (r,w)\longmapsto((r,\epsilon w),(\epsilon r,w)),
\]
and
\[
 ((r_0,w_0),(r_2,w_2))\longmapsto
 (\epsilon r_0-r_2,w_0-\epsilon w_2).
\]
Their kernel equations and the coordinate projections give splittings.
It follows that
\begin{equation}\label{eq:shallow-two-torsion}
 2([M_1]-[A'[C_p]])=0.
\end{equation}

We compute the Tate module of $M_1$ after restriction of coefficients
to $A$.  Reduction modulo $\mathfrak m$ is the direct sum, over $k'$,
of the trivial module and the augmentation module with matrix
$C=C_1$.  Each contributes one dimension to each Tate parity.
Thus $H$ has dimension $2[k':k]$ in each parity.
The operator $h$ has image $U=\operatorname{im}h$ with one $k'$-line
in each parity: the trivial line in odd degree, and the augmentation
invariant line in even degree.  To fix signs, let $e$ be the first
coordinate column in the augmentation block, put
$D(z)=(N(z)-p)/(z-1)$, and choose the even generator
$w=-D(C)e$.  The odd trivial generator is denoted $t$.
Then $a w=-1$, because $aD(C)e=1$.

Modulo $\mathfrak m^2$, the upper coupling is $pu$ and the lower
coupling is $-pcu$; the change of $\alpha$ is $pcu^2$.
The coefficient boundary $\delta_i$ therefore acts on $U$ by
\begin{equation}\label{eq:shallow-Pi}
 \delta_i(w)=-u_i t,\qquad
 \delta_i(t)=\eta u_i w.
\end{equation}
For the first formula, use the coefficient of $T-I$ and $a w=-1$.
For the second, the lower-left coefficient of $N(T)$ is
$D(C)(-\eta u_i e)=-\eta u_iD(C)e=\eta u_iw$.
The terms from the change of $\alpha$ have no contribution on $U$:
they preserve the trivial and augmentation summands, while the
anticommutation with $h$ forces their images into the indicated
opposite summand.  These statements can also be read directly from
the block polynomial $q_\alpha$.
Thus, in the ordered basis $w,t$, the restrictions are
$P_i=u_iP$, where
\[
 P=\begin{pmatrix}0&\eta\\-1&0\end{pmatrix},\qquad P^2=-\eta I.
\]
In particular $P_{i_0}$ is invertible and its square generates the
field $k'$ over $k$.

We now prove that the whole graded $\mathcal U$-module $S_\eta=H$
is simple.  Relations $h^2=0$ and $\beta h+h\beta=1$ give
$\ker h=\operatorname{im}h=U$ and a direct decomposition
$H=U\oplus\beta U$.  Every nonzero graded submodule meets $U$
nontrivially: otherwise its $h$-image would vanish and it would
be contained in $\ker h=U$, a contradiction.
The intersection is stable under every $P_i$.  The even operator
$P_{i_0}^2$ makes each of its parity parts a $k'$-subspace, and the
invertible odd $P_{i_0}$ links the two one-dimensional $k'$-parts.
Therefore the intersection is all of $U$.  Stability under $\beta$
then gives the whole module.

The module is isomorphic to its parity shift.  On $U$ define
\[
 J_0=\begin{pmatrix}0&\eta\\1&0\end{pmatrix}.
\]
It is odd, invertible, and anticommutes with every $P_i$.
The relations give
$\beta^2|_U=-\sum\bar c_{ij,0}P_iP_j$ and
$(\beta\delta_k+\delta_k\beta)|_U
=-\sum\bar c_{ij,k}P_iP_j$; these are scalars in $k'$ because
all $P_i$ are scalar multiples of $P$.
Define $J$ on $H=U\oplus\beta U$ by
$J(u)=J_0u$ and $J(\beta u)=-\beta J_0u$.
The scalar formulas and $J_0P_i=-P_iJ_0$ show, on both summands,
that $J$ anticommutes with $h,\beta,\delta_i$.
It is an invertible odd map, hence an even isomorphism
$S_\eta\to\Pi S_\eta$.
Lemma~\ref{lem:shallow-simple-parity} now detects the class of $M_1$
by value one and kills constant lattices.

\subsection{Independent coordinates and induction}

First suppose that $k$ is finite. Choose distinct prime integers
$r_j>p$ and irreducible polynomials of degree $r_j$ over $k$.  Their monic lifts define finite unramified
local extensions $O_j/O$ without any completeness hypothesis: the special
fibre is a separable field, the maximal ideal is generated by $p$,
and the algebra is finite free over $O$.
Choose $c_j$ lifting a generator $\eta_j$ of the residue extension.
Let $L_j$ be the coefficient restriction of the lattice $M_1$ just
constructed over $A\otimes_OO_j$.
Its Tate module is the simple graded module $S_j=S_{\eta_j}$.
Distinct degrees make these simples nonisomorphic.
The coordinates $\nu_j=\nu_{S_j}$ have finite support on every
lattice, since its Tate module has finite length.

For infinite $k$, instead take $O_j=O$ and $r_j=1$, and choose
nonzero $\eta_j\in k$ in pairwise distinct $\mathbb F_p^\times$-orbits.
There are countably many such choices since each orbit is finite.
The same simplicity argument applies, and the scalar
$-\eta_j u_{i_0}^2$ distinguishes these simples.
In both cases the coordinates $\nu_j$ have finite support.

For a generator twist $T\mapsto T^a$, $1\le a<p$, the usual Tate
comparison maps in degrees $2m,2m+1$ are
$a^m I$ and $a^m(I+T+\cdots+T^{a-1})$.
They are defined over $A$ and commute with every coefficient
extension, hence with its boundary.  On the fixed Tate groups of the
residual module, $T$ acts as identity and these maps are $I$ in
degree zero, $aI$ in degree one, and $aI$ in degree two.
Thus every $\delta_i^2$ is multiplied by $a$ under the canonical
period-two identification.  The two parts of $U=\operatorname{im}h$
remain the same: its odd part is the image of the unchanged map
$h^0=I$, and its even part is the kernel of that map.
Consequently $\delta_{i_0}^2|_U$ on the twisted simple module has
scalar $-a\eta_j u_{i_0}^2$.
The same simplicity proof applies to the twist.

If a twist could be isomorphic to $S_i$, the minimal polynomials
of these scalars would agree.  For finite $k$, distinct $r_i,r_j$ exclude $i\ne j$; for infinite
$k$, the disjoint scalar orbits do so.
For $i=j$, equality means $a\eta_j$ is a $k$-conjugate of $\eta_j$.
For finite $k$, taking norms gives $a^{r_j}=1$; since
$\gcd(r_j,p-1)=1$, this forces $a=1$. For infinite $k$, the
chosen scalar orbits give the same conclusion directly.  Therefore
\[
 \nu_i(L_j^{(a)})=\begin{cases}1&i=j,\ a=1,\\0&\text{otherwise}.
 \end{cases}
\]
Embed $C_p$ as a $p$-cycle in $S_p$ and set
\[
 y_j=[\operatorname{Ind}_{C_p}^{S_p}L_j]-r_j[A[S_p]].
\]
Mackey restriction supplies one copy of every normalizer twist;
all other intersections are trivial and contribute free cyclic
lattices, whose Tate groups vanish.  Hence
$(\nu_i\operatorname{Res}_{C_p}^{S_p})(y_j)=\delta_{ij}$.
The mesh gives $2y_j=0$.  These coordinates and classes give the
claimed split countable sum of $\mathbb Z/2$.
Every Young permutation lattice is constant over $O$, so the
retraction kills it.
Finally $A[1/p]$ is Artinian over a characteristic-zero field.
Its coefficient-free representation Grothendieck group is torsion-free,
by averaging and the decomposition of projectives over an Artinian
algebra.  Hence every $y_j$ is generically zero.
This proves Theorem~\ref{thm:shallow-odd-orders}.

Theorem~\ref{thm:first-conductor} follows from this theorem and
Theorem~\ref{thm:ramified-first-conductor}.

\section{Distinguished monic coefficient rings over unramified DVRs}
\label{sec:unramified-distinguished-monic}\label{sec:singular-distinguished-monic}

A monic equation records more than the singularity of its coefficient
ring: the location of its first coefficient of valuation one determines
the order of the lattice classes constructed below. This gives a
classification of the monogenic coefficient rings considered here. The proof combines explicit integral lattices
with the generic-hypersurface equivalence of Burke and Walker. We give
the supported length construction because its domain must include every
coefficient-split exact relation, including idempotent summands.

\begin{theorem}\label{thm:unramified-distinguished-monic}\label{thm:singular-distinguished-monic}
Let \(O\) be a characteristic-zero DVR with residue field \(k\) of
characteristic \(p>0\), and suppose that its normalized valuation
satisfies \(v_O(p)=1\).  Let
\[
 F(t)=t^n+\sum_{i=0}^{n-1}a_it^i,
 \qquad n\ge2,\quad a_i\in pO,\quad a_0\in p^2O,
 \qquad A=O[t]/(F).
\]
Set
\[
 r=\min\{1\le i<n:a_i\notin p^2O\},\qquad N=\min(n,pr),
\]
with \(r=\infty\), \(N=n\) if this set is empty.
For \(G=C_p\) and \(G=S_p\), there are homomorphisms
\[
 s_G:\bigoplus_{j\ge1}\mathbb Z/N\longrightarrow K_0(\Lat_A(G)),
 \qquad
 \eta_G:K_0(\Lat_A(G))\longrightarrow\bigoplus_{j\ge1}\mathbb Z/N
\]
with \(\eta_Gs_G=1\), and with the image of \(s_G\) in the kernel
of extension to \(A[1/p]\).  For \(G=S_p\), the map \(\eta_G\)
annihilates every Young permutation lattice.  Thus the distinguished
section classes have exact order \(N\), and \(\Phi_A\) is not
surjective in degree \(p\).
The residue field may be finite, infinite, or imperfect, and \(O\)
need not be complete.  No reducedness of \(A[1/p]\) is assumed.
The section classes admit polynomial presentation matrices over finite
\'etale local extensions of \(O\); when \(k\) is infinite these
extensions may all be taken to be \(O\) itself.
\end{theorem}

\subsection{Length on the supported singularity category}

For a Noetherian ring \(S\), write
\(D_{\mathrm{sg}}(S)=D^b(\operatorname{coh}S)/\operatorname{Perf}(S)\).
All categories below carry their usual differential graded, or equivalently
stable, enhancements.  A superscript \(\mathrm{ic}\) denotes idempotent
completion.

For a coefficient field, the cyclic length calculation is
Pavi\'c--Shinder's Example~1.21 \citep[p.~13]{PavicShinder2019}.
Here the base is regular local and the quotient has specified support.
Spectrum-level additivity is needed to retain all idempotent summands.

\begin{lemma}\label{lem:singular-monic-supported-length}
Let \((T,\mathfrak n,k)\) be a noetherian regular local ring of finite
dimension, let \(N\ge1\), put \(S=T[t]/(t^N)\), and let \(Z\) be
its closed point. Put
\[
 \mathcal Q_Z=
 \left(D^b_Z(\operatorname{coh}S)/\operatorname{Perf}_Z(S)\right)^{\mathrm{ic}}.
\]
There is a homomorphism
\[
 \lambda_N:K_0(\mathcal Q_Z)\longrightarrow\mathbb Z/N
\]
which sends a finite-length \(S\)-module \(L\) to
\(\operatorname{length}_T(L)\bmod N\).
The class of \(k\) has exact order \(N\), and its cyclic subgroup
is split by \(\lambda_N\).
Moreover \(\mathcal Q_Z\) is equivalent to the idempotent completion
of the full subcategory of \(D_{\mathrm{sg}}(S)\) consisting of objects
perfect outside \(Z\).
\end{lemma}

\noindent\emph{Proof idea.} Filter restriction of scalars by the powers of $t$. Its graded pieces
are derived reduction to $T$, so spectrum-level additivity of Blumberg,
Gepner and Tabuada identifies the relevant map with multiplication by $N$.
Their localization theorem and Antieau--Gepner--Heller vanishing then
give the detector on the idempotent-complete quotient; a Koszul object
proves that the detected order is attained.

\begin{proof}
Write
\[
 \mathcal P_S=\operatorname{Perf}_Z(S),\quad
 \mathcal C_S=D^b_Z(\operatorname{coh}S),\quad
 \mathcal P_T=\operatorname{Perf}_Z(T),
\]
and let \(j:\mathcal P_S\to\mathcal C_S\) be the inclusion.
Restriction of scalars gives an exact functor
\(R:\mathcal C_S\to\mathcal P_T\): the restricted complex is bounded
coherent with finite-length cohomology and is perfect because \(T\)
is regular.  There is also an exact functor
\[
 G:\mathcal P_S\longrightarrow\mathcal P_T,
       \qquad G(P)=P\otimes_S^{\mathbf L}T.
\]
This derived reduction is used only on perfect \(S\)-complexes.

For \(0\le a\le N\), define exact functors
\[
 L_a(P)=\operatorname{Res}_T(P\otimes_S^{\mathbf L}t^aS).
\]
They take values in \(\mathcal P_T\): in a bounded finite-projective
model for \(P\), every term becomes finite projective over \(T\),
since \(t^aS\) is \(T\)-free.  Localization verifies the support
condition.  The exact sequences
\(0\to t^{a+1}S\to t^aS\to T\to0\) give natural cofiber sequences
\(L_{a+1}\to L_a\to G\).  Their endpoints are \(L_0=Rj\) and
\(L_N=0\).  Additivity therefore supplies a homotopy of maps of
nonconnective \(K\)-theory spectra
\begin{equation}\label{eq:singular-monic-spectrum-filtration}
 \mathbf K(R)\mathbf K(j)\simeq N\mathbf K(G).
\end{equation}
This assertion is at the level of spectra, rather than only of Euler
characteristics.

Nonconnective localization and Morita invariance give a cofiber sequence
\[
 \mathbf K(\mathcal P_S)\longrightarrow\mathbf K(\mathcal C_S)
      \longrightarrow\mathbf K(\mathcal Q_Z).
\]
Use the homotopy in \eqref{eq:singular-monic-spectrum-filtration} in
the square whose horizontal maps are \(\mathbf K(j)\) and
\(N:\mathbf K(\mathcal P_T)\to\mathbf K(\mathcal P_T)\), and whose
vertical maps are \(\mathbf K(G)\) and \(\mathbf K(R)\).
Its map on cofibers is
\begin{equation}\label{eq:singular-monic-cofiber-map}
 \mathbf K(\mathcal Q_Z)\longrightarrow
 \operatorname{cofib}\bigl(N:\mathbf K(\mathcal P_T)
                                  \to\mathbf K(\mathcal P_T)\bigr).
\end{equation}
The localization and additivity inputs, including the use of the
idempotent-completed quotient, are
\cite[Proposition 7.10, pp.~794--795; Theorem 9.8, p.~808;
the localization consequence on p.~814;
Remark 9.33 and Theorem 9.34, pp.~815--816]{BlumbergGepnerTabuada2013}.

Regularity identifies \(\mathcal P_T\) with
\(D^b_Z(\operatorname{coh}T)\).  Its ordinary cohomological
\(t\)-structure is bounded, with heart the finite-length \(T\)-modules.
Truncation triangles and composition series identify
\(K_0(\mathcal P_T)\) with \(\mathbb Z\) by Euler length, and
\cite[Theorem 1.1, author p.~2]{AntieauGepnerHeller2019} gives
\(K_{-1}(\mathcal P_T)=0\).  The long exact sequence of the target
cofiber in \eqref{eq:singular-monic-cofiber-map} therefore gives
\(\pi_0=\mathbb Z/N\).  The resulting map \(\lambda_N\) has the
stated values because restriction sends a finite-length module to
its underlying \(T\)-module.  This construction is already defined
on \(\mathbf K(\mathcal Q_Z)\); no vanishing of
\(K_{-1}(\operatorname{Perf}_Z(S))\), and no extension from an
uncompleted Grothendieck group, has been assumed.

Choose a regular system of parameters \(u_1,\ldots,u_d\) of \(T\).
It is \(S\)-regular because \(S\) is \(T\)-free. Its Koszul complex
represents the perfect supported module
\(S/(u_1,\ldots,u_d)=k[t]/(t^N)\), of length \(N\).
Consequently \(N[k]=0\) in \(K_0(\mathcal Q_Z)\); since
\(\lambda_N([k])=1\), this proves the exact-order and splitting
assertions. For \(d=0\) this is the empty Koszul complex, namely
\(S\) itself, and the same argument applies.

We verify the last assertion to identify the domain that will occur
in the proof. A bounded
coherent complex supported at \(Z\) has a bounded model of
finite-length modules. Some common powers \(u_1^a,\ldots,u_d^a\) kill all its
terms.  A map to it from a bounded projective complex \(P\) factors
through \(P/(u_1^a,\ldots,u_d^a)P\). The latter is represented by tensoring
\(P\) with the Koszul complex on \(u_1^a,\ldots,u_d^a\), so it is perfect and
supported at \(Z\).  The supported-derived model and the
Verdier-quotient factorization criterion are
\cite[Lemmas 2.1, 2.5, and 2.6, author pp.~3--5]{Orlov2011}.
They show that the supported quotient is fully faithful in
\(D_{\mathrm{sg}}(S)\).

For density, represent an object perfect outside \(Z\), up to shift,
by a finite maximal Cohen--Macaulay module \(M\).  Buchweitz's stable-module description, in the formulation proved in
Burke--Walker Appendix~B, identifies singularity-category maps with
stable module maps \cite[equation (1.1), p.~2, and Appendix B,
pp.~37--40]{BurkeWalker2012}.  The stable endomorphism module of
\(M\) is the quotient of \(\operatorname{Hom}_S(M,M)\) by the image
of \(\operatorname{Hom}_S(M,S)\otimes_SM\).  It is finite, and this
description commutes with localization. Its support is contained
in \(Z\), so powers \(u_1^a,\ldots,u_d^a\) kill the stable identity.
The cone of multiplication by \(u_1^a\) on \(M\) is therefore
\(M\oplus M[1]\) in the singularity category. Each remaining
\(u_i^a\) acts as zero on that direct sum, since scalar multiplication
is natural. Iterating the cones produces an object containing \(M\)
as a direct summand and represented by its Koszul complex on
\(u_1^a,\ldots,u_d^a\). That complex has finite-length cohomology.
If \(d=0\), \(S\) is Artinian and \(M\) already has finite length.
Thus the fully faithful functor has dense image, and becomes an
equivalence after idempotent completion. Neither this argument nor
the spectral construction requires completeness of \(T\).
\end{proof}

\subsection{Parameter choices over the residue field}

Put \(g(X)=(1+X)^p-1\).  We choose finite \'etale local extensions
\(D_j/O\), units \(c_j\in D_j\), and \(q_j\in pD_j\) such that
\begin{equation}\label{eq:singular-monic-constant-root}
 g(q_j)+c_ja_0=0.
\end{equation}
The associated closed points of \(\mathbb A^1_k\) will have
pairwise disjoint \(\mathbb F_p^\times\)-orbits, each orbit being
free.  If \(r<\infty\), put \(\beta=a_r/p\in O^\times\).
In the case \(n=pr\) we also require
\begin{equation}\label{eq:unramified-monic-bad-parameters}
 \bar c_j+(-\bar c_j\bar\beta)^p\ne0.
\end{equation}

Here are the exact constant formulas.  If \(a_0=0\), take
\(q_j=0\) and any chosen unit \(c_j\).  Otherwise write
\(a_0=p^\nu u\), with \(\nu\ge2\), \(u\in O^\times\), and take
\begin{equation}\label{eq:unramified-monic-parameter-formulas}
 q_j=p^{\nu-1}\theta_j,\qquad c_j=-g(q_j)/a_0.
\end{equation}
This quotient is integral.  Except when \(p=2,\nu=2\), its residue
is \(-\bar\theta_j/\bar u\).  In that exceptional case its residue
is \(-\bar\theta_j(\bar\theta_j+1)/\bar u\).

Suppose first that \(k\) is finite.  Choose distinct prime integers
\(m_j>p\), and monic polynomials \(Q_j\in O[Z]\) lifting
irreducible polynomials of degree \(m_j\) over \(k\).  Set
\(D_j=O[\theta_j]/(Q_j)\).  It is finite free, with residue field
\(k_j\) of degree \(m_j\) over \(k\), and is local with maximal
ideal \(pD_j\): every maximal ideal of a finite integral extension
contracts to the maximal ideal of \(O\), and its special fiber is
a field.  Gauss's lemma shows that \(D_j\) is a domain.
It is consequently a DVR.  The residue polynomial is separable,
so \(Q_j'(\theta_j)\) is a unit and \(D_j/O\) is finite \'etale.
These assertions do not require \(O\) to be Henselian.

For \(a_0=0\), choose \(c_j=\theta_j\); otherwise use
\eqref{eq:unramified-monic-parameter-formulas}.
The residue \(\bar c_j\) has degree \(m_j\) over \(k\).
In the exceptional quadratic expression, the degree of
\(k(\bar\theta_j)\) over \(k(\bar\theta_j^2+\bar\theta_j)\)
is at most two and divides the odd prime \(m_j\), hence is one.
In all other cases the full degree is immediate.  Therefore
\eqref{eq:unramified-monic-bad-parameters} holds: its left side is
the value of a nonzero degree-\(p\) polynomial over \(k\), whereas
\(\bar c_j\) has degree greater than \(p\).

These closed points have distinct degrees over \(k\).
If \(a\bar c_j\) is a \(k\)-Galois conjugate of \(\bar c_j\),
with \(a\in\mathbb F_p^\times\), taking the norm from \(k_j\)
to \(k\) gives \(a^{m_j}=1\).  Since
\(\gcd(m_j,p-1)=1\), one has \(a=1\).
This proves the required orbit separation.  The degrees and norms
in this argument are relative to \(k\), not to \(\mathbb F_p\).

Now suppose that \(k\) is infinite.  Take \(D_j=O\).
If \(a_0=0\), the possible residues \(\bar c_j\) are all of
\(k^\times\).  The same is true using
\eqref{eq:unramified-monic-parameter-formulas} outside the case
\(p=2,\nu=2\), because its residual expression is a nonzero linear
function of \(\bar\theta_j\).  In that exceptional case the possible
residues are a nonzero scalar multiple of the Artin--Schreier image
\[
 \{x^2+x:x\in k\}.
\]
This image is infinite: each fiber contains at most two elements,
whereas \(k\) is infinite.  Remove zero and, when necessary, the
finitely many roots excluded by
\eqref{eq:unramified-monic-bad-parameters}.  Inductively choose
countably many remaining elements in distinct
\(\mathbb F_p^\times\)-orbits.  At each step only finitely many
additional elements are excluded.  Every nonzero rational point
has a free scalar orbit.  Lift the selected residues, or their
chosen preimages \(\bar\theta_j\), to \(O\), and use the formulas
above.  This proves all parameter requirements without any
perfection assumption on \(k\).

\subsection{Finite polynomial lattices over the original DVR}\label{subsec:singular-monic-polynomial-sections}

Fix one of the resulting \(D=D_j,c=c_j,q=q_j\), and put
\(v=(1+q)^{p-1}\in D^\times\).  The following finite recursion
is over the original ring \(D\):
\begin{equation}\label{eq:singular-monic-finite-jet}
 \gamma_0=q,\qquad
 \gamma_d=-\frac{[t^d]\bigl(g(\sum_{h<d}\gamma_ht^h)+cF\bigr)}{pv}
 \quad(1\le d<N),\qquad
 \alpha_c(t)=\sum_{d<N}\gamma_dt^d.
\end{equation}
Before degree \(r\), all earlier coefficients lie in \(pD\),
and \(g(pC)\) is divisible by \(p^2\).  Since \(a_d\in p^2O\),
the numerator is in \(p^2D\), giving \(\gamma_d\in pD\).
At degree \(r<\infty\), it gives
\(\bar\gamma_r=-\bar c\bar\beta\ne0\).
Thereafter the residual partial polynomial has \(t\)-order \(r\).
Its \(p\)-th power has no term in degree \(d<N\le pr\), and
\(g\) reduces to that \(p\)-th power.  The degree-\(d\) term
of \(cF\) is also divisible by \(p\), since \(d<n\).
Thus every division by \(p\) in
\eqref{eq:singular-monic-finite-jet} is integral.  If \(r=\infty\),
the first argument applies throughout.

The new coefficient changes degree \(d\) by precisely
\(g'(q)\gamma_d=pv\gamma_d\).  The constant equation is
\eqref{eq:singular-monic-constant-root}.  We obtain an exact
polynomial identity
\begin{equation}\label{eq:singular-monic-polynomial-root}
 g(\alpha_c(t))+cF(t)=t^NU_c(t),\qquad
 \alpha_c,U_c\in D[t],\quad\deg\alpha_c<N.
\end{equation}
Its constant residue is
\begin{equation}\label{eq:singular-monic-unit-residue}
 \bar U_c(0)=
 \begin{cases}
 \bar c,&r=\infty\text{ or }n<pr,\\
 (-\bar c\bar\beta)^p,&pr<n,\\
 \bar c+(-\bar c\bar\beta)^p,&n=pr.
 \end{cases}
\end{equation}
It is nonzero by the parameter choices.  The algebra
\(A_D=D[t]/(F)\) is local with maximal ideal \((p,t)\), because
its special fiber is \((D/p)[t]/t^n\).  Hence \(U_c(t)\) is a
unit in \(A_D\), including when \(D\) is not complete.

Set
\[
 h_c(X,t)=\frac{g(X)-g(\alpha_c(t))}{X-\alpha_c(t)}.
\]
For \(0\le i\le N\), define \(M_i(c)\) by generators \(e,f\)
and the two relations given by the columns of
\begin{equation}\label{eq:singular-monic-factorizations}
 \begin{pmatrix}
 X-\alpha_c(t)&t^i\\-U_c(t)t^{N-i}&h_c(X,t)
 \end{pmatrix}.
\end{equation}
The determinant is \(g+cF\).  Equivalently, the relations are
\begin{equation}\label{eq:singular-monic-relations}
 (X-\alpha_c)e=U_ct^{N-i}f,\qquad t^ie+h_c(X,t)f=0.
\end{equation}
They give an \(A_D\)-basis
\begin{equation}\label{eq:singular-monic-free-basis}
 e,\qquad X^jf\quad(0\le j\le p-2).
\end{equation}
Indeed the first relation specifies \(Xe\), while monicity of
\(h_c\) specifies \(X^{p-1}f\).  These prescriptions define an
operator on the free module with the displayed basis, satisfy both
relations, and give inverse maps to the presented module.  The same
argument first works over \(D[t]\).  The adjugate of the matrix
annihilates its cokernel by \(g+cF\), so after imposing \(F=0\)
the operator \(\sigma=1+X\) defines a \(C_p\)-action.

At \(i=0\) eliminate \(e=-h_cf\); the remaining relation is
\((g+cF)f=0\).  At \(i=N\), use the unit \(U_c\) in \(A_D\)
to eliminate \(f=U_c^{-1}(X-\alpha_c)e\), leaving
\((g+cF)e=0\).  Consequently
\begin{equation}\label{eq:singular-monic-endpoints}
 M_0(c)\simeq M_N(c)\simeq A_D[C_p].
\end{equation}

In these bases define
\[
 \alpha_i:M_i\longrightarrow M_{i+1},\quad
 \alpha_i=\operatorname{diag}(t,I_{p-1}),\qquad
 \beta_i:M_{i+1}\longrightarrow M_i,\quad
 \beta_i=\operatorname{diag}(1,tI_{p-1}).
\]
Substitution in \eqref{eq:singular-monic-relations} proves
equivariance; both composites are multiplication by \(t\).
For \(1\le i<N\), the sequence
\begin{equation}\label{eq:singular-monic-mesh}
 0\longrightarrow M_i
 \xrightarrow{(\beta_{i-1},\alpha_i)}M_{i-1}\oplus M_{i+1}
 \xrightarrow{(\alpha_{i-1},-\beta_i)}M_i\longrightarrow0
\end{equation}
is coefficient-split exact.  Write a coefficient vector as \((a,v)\),
where \(a\) is its first coordinate.  The two maps are
\[
 (a,v)\longmapsto((a,tv),(ta,v)),\qquad
 ((a_L,v_L),(a_R,v_R))\longmapsto
                  (ta_L-a_R,v_L-tv_R).
\]
The kernel equations give exactness.  A coefficient left inverse
of the first map and a coefficient right inverse of the second are
\[
 ((a_L,v_L),(a_R,v_R))\longmapsto(a_L,v_R),\qquad
 (a,v)\longmapsto((0,v),(-a,0)).
\]
These are actual splittings even when \(t\) is a zero-divisor.
With \(x_i(c)=[M_i(c)]-[A_D[C_p]]\), the mesh and endpoints give
\begin{equation}\label{eq:singular-monic-annihilation}
 x_i(c)=i x_1(c),\qquad Nx_1(c)=0.
\end{equation}
Thus the annihilation relation holds over the original coefficient ring.

The characteristic polynomial of the \(X\)-operator is
\[
 (Z-\alpha_c)h_c(Z,t)+U_ct^N=g(Z)+cF(t).
\]
This follows from the companion block for \(h_c\); the coupling
to the first coordinate contributes \(U_ct^N\).  The characteristic
polynomial of \(\sigma\) on \(M_i\) is therefore \(Z^p-1\).
Put \(B=A_D[1/p]\), a commutative Artinian algebra, possibly
nonreduced.  Averaging a \(B\)-linear splitting makes
\(M_i[1/p]\) projective over \(B[C_p]\).  This group algebra is
finite \'etale over \(B\).  Over every residue field of \(B\),
the separable characteristic polynomial \(Z^p-1\), with every
irreducible factor occurring once, gives the regular representation.
On each local Artinian factor of \(B[C_p]\) the projective module
therefore has rank one and is free.  Hence
\begin{equation}\label{eq:singular-monic-generic-zero}
 M_i(c)[1/p]\simeq B[C_p],\qquad x_i(c)[1/p]=0.
\end{equation}

\subsection{The detector after completion}

We verify the categorical hypotheses over the complete coefficient
ring without imposing a restriction on its residue field.
Let \(\widehat O\) be the completion, put
\(\widehat A=\widehat O[t]/F\), and set
\[
 Q=\widehat O[[t,X]],\qquad R=Q/(F,g)=\widehat A[C_p].
\]
The ring \(Q\) is regular Noetherian of dimension three.
Distinguished division gives the displayed quotient, and \(F,g\)
is a regular sequence: \(F\) is nonzero, and the lowest nonzero
\(X\)-coefficient of \(g\) on \(\widehat A[[X]]\) is the
non-zero-divisor \(p\).  Form
\[
 Y=\operatorname{Proj}Q[T_F,T_g]/(FT_F+gT_g),
\]
with the natural maps
\(\beta:\mathbb P^1_R\hookrightarrow Y\) and
\(\pi:\mathbb P^1_R\to\operatorname{Spec}R\).
The generic-hypersurface equivalence and its inverse are
\begin{equation}\label{eq:singular-monic-generic-equivalence}
 \mathcal F=\beta_*\pi^*:D_{\mathrm{sg}}(R)
        \simeq D_{\mathrm{sg}}(Y),\qquad
 \mathcal F^{-1}=R\pi_*L\beta^*(-1)[-1].
\end{equation}
The precise inputs are \cite[Theorem 2.10, p.~8; the paragraph
after Corollary 2.11, p.~9; and the formula preceding (4.3),
p.~19]{BurkeWalker2012}.  The ambient ring is regular Noetherian
of finite dimension and the sequence is regular, as just checked.
No coefficient-field, equicharacteristic, or residue-perfectness
hypothesis is needed.

\begin{lemma}\label{lem:monic-finite-support}
For every $\widehat A$-free cyclic lattice $E$, the nonperfect locus
of $\mathcal F(E)$ is a finite set of closed points of
$\mathbb P^1_k$, none at $[T_F:T_g]=[1:0]$.
\end{lemma}
\noindent\emph{Proof idea.} After inverting $p$, averaging gives projectivity. At infinity, the
explicit presentation $X-D_E$ and reduction by the common regular
parameter show perfectness. Openness then leaves only finitely many
special-fibre points, giving a direct-sum-valued detector on every lattice.

\begin{proof}
After inverting $p$, averaging makes $E[1/p]$ projective over
$R[1/p]$. The regular immersion $\beta$ preserves perfect complexes
under pushforward. Thus the nonperfect locus of $\mathcal F(E)$
is contained in the special fibre $\mathbb P^1_k$.

On the chart at infinity put $v=T_g/T_F$. Its equation is
$F+vg=0$, and $\mathcal F(E)$ is the module $E[v]$.
The element $v$ is regular on this chart ring and on $E[v]$.
Modulo $v$ the ring is $Q/(F)=\widehat A[[X]]$ and the module
is $E$. If $D_E$ is the matrix by which $X=\sigma-1$ acts on
$E\cong\widehat A^d$, then
\[
 0\longrightarrow\widehat A[[X]]^d
 \xrightarrow{X-D_E}\widehat A[[X]]^d
 \longrightarrow E\longrightarrow0
\]
is exact. Indeed $g(D_E)=0$ implies $D_E^p\in p\operatorname{End}(E)$,
so power-series evaluation at $D_E$ converges. Formal division
by $X-D_E$ gives the displayed cokernel. For injectivity, the
coefficients of $(X-D_E)\sum_j b_jX^j=0$ satisfy
$b_j=D_E^r b_{j+r}$ for every $r$; $p$-adic separation forces
all $b_j$ to vanish.

Localize the chart at the closed point at infinity. A minimal free
resolution of $E[v]$ remains a minimal free resolution after reduction
by $v$: the common regular element gives vanishing of the positive
Tor groups. The reduced module has projective dimension at most one
by the displayed presentation. Hence the reduced resolution terminates,
and Nakayama's lemma makes the original resolution terminate as well.
Thus $\mathcal F(E)$ is perfect at infinity.

The perfect locus of a bounded coherent complex on a noetherian
scheme is open: a sufficiently high syzygy being finite free is an
open condition. Its complement here is therefore a closed proper
subset of $\mathbb P^1_k$, so consists of finitely many closed points.
No cardinality or perfection condition on $k$ was used.
\end{proof}

Complete the chart \(z=T_F/T_g\) after extension to
\(\widehat D_j=D_j\otimes_O\widehat O\), at the selected residue
point \(z=\bar c_j\).  Write \(z=c_j+w\).
The formal constant root is obtained from
\[
 G(B)=g(pB)/p^2,\qquad
 G(B)+z(a_0/p^2)=0,
 \qquad G'(B)=(1+pB)^{p-1}.
\]
The chosen constant \(q_j/p\) is an exact solution at \(w=0\),
and the derivative is a unit.  Formal implicit-function iteration,
followed by multiplication by \(p\), gives the chosen branch
\(\gamma_0(z)\in p\widehat D_j[[w]]\)
for the root of \(g(\gamma_0)+za_0=0\).
Repeat the finite recursion
\eqref{eq:singular-monic-finite-jet} over \(\widehat D_j[[w]]\).
It gives
\begin{equation}\label{eq:singular-monic-root-factorization}
\begin{gathered}
 g(\alpha(z,t))+zF=t^NU(z,t),\qquad
 U\in\widehat D_j[[w,t]]^\times,\\
 \alpha(c_j,t)=\alpha_{c_j}(t).
\end{gathered}
\end{equation}
All coefficient divisibility checks remain valid modulo \(p\),
regardless of perfection of the residue field.

The root equation defines the closed immersion
\begin{equation}\label{eq:singular-monic-root-section}
 \iota_j:\operatorname{Spec}S_j\longrightarrow
 \operatorname{Spec}\widehat D_j[[w,t,X]]/(g+(c_j+w)F),
 \qquad S_j=\widehat D_j[[w,t]]/(t^N).
\end{equation}
It has Tor dimension one.  In the regular ambient power-series ring,
the quotient by \(X-\alpha\) is the domain \(\widehat D_j[[w,t]]\)
and the potential reduces to the nonzero element \(t^NU\).
To check regularity on the hypersurface directly, an equality
\((X-\alpha)b=(g+zF)d\) forces \(d\) to be divisible by
\(X-\alpha\) after reduction modulo that element.  Cancellation
in the ambient domain then gives \(b\in(g+zF)\).
Derived root pullback is consequently bounded and preserves perfect
objects.
The image of every source lattice is perfect off the target
closed point, by the finite-support argument above.
Lemma~\ref{lem:singular-monic-supported-length} applies with
\(T=\widehat D_j[[w]]\), a complete regular local ring of
dimension two.  That lemma has no residue-field hypothesis and
already includes the idempotent-completion and supported-category
arguments.  Composing its length map with these functors and with
completion defines
\begin{equation}\label{eq:singular-monic-detector}
 \rho_j:K_0(\Lat_A(C_p))\longrightarrow\mathbb Z/N.
\end{equation}
Every step sends arbitrary coefficient-split exact sequences to
triangles.  This is therefore a whole-category additive detector.

There are only finitely many nonzero selected coordinates on any
lattice: its original nonperfect support is finite, and the chosen
closed points are distinct.  Thus \((\rho_j)_j\) takes values in
the direct sum, even when \(k\) is uncountable.
It kills the regular lattice and the trivial lattice.  The former
is perfect; the latter has generic-hypersurface image \(Y/(X)\)
near a selected unit parameter, where \(X\) is regular since the
potential modulo \(X\) is \(zF\ne0\).

\subsection{Evaluation and split sections}

Work over \(\widehat D_j\), abbreviating \(c_j\) by \(c\).
Before imposing \(F\), the source matrix defines a module \(L_i\)
over \(\widehat D_j[[t,X]]\), free over \(\widehat D_j[[t]]\)
in the basis \eqref{eq:singular-monic-free-basis}.  The polynomial
operator extends to the formal-power-series action: modulo \((p,t)\)
it is nilpotent, including at the endpoints by the eliminations
already displayed.  Thus the asserted formal module and basis are
well-defined.  Multiplication by \(F\) on \(L_i\) is injective,
and \(M_i=L_i/FL_i\).

Let \(j_c\) be the closed constant section \(z=c\) of \(Y_{\widehat D_j}\),
with source \(\operatorname{Spec}\widehat D_j[[t,X]]/(g+cF)\).
On this chart the immersion \(\beta\) is defined by \(F\), since
\(g=-zF\).  Its derived pullback of \(j_{c*}L_i\) has no higher
Tor because \(F\) is regular on \(L_i\), and gives \(M_i\)
on the constant section of \(\mathbb P^1_R\).  The twist
\((-1)\) is trivial on that section; its projection to
\(\operatorname{Spec}R\) is the identity and has no higher direct
images.  The inverse in \eqref{eq:singular-monic-generic-equivalence}
therefore gives \(M_i[-1]\), so
\begin{equation}\label{eq:singular-monic-image-shift}
 \mathcal F(M_i)\simeq j_{c*}L_i[1].
\end{equation}

Multiplication by \(X-\alpha_c(t)\) on \(L_i\) has determinant,
up to sign, \(t^NU_c(t)\), by its characteristic polynomial.
It is injective over the domain \(\widehat D_j[[t]]\).
Since \(\alpha(z,t)\) specializes to the exact finite polynomial
\(\alpha_c(t)\), the root pullback of \(j_{c*}L_i\) has no
higher Tor.  It is killed by \(w\) and over
\(S_0=\widehat D_j[[t]]/(t^N)\) has presentation
\begin{equation}\label{eq:singular-monic-root-presentation}
 -U_ct^{N-i}f=0,\qquad t^ie+p v(t)f=0,
 \quad v(t)=(1+\alpha_c(t))^{p-1}\in S_0^\times.
\end{equation}
It is the ideal \(J_i=(p,t^i)\subset S_0\), through
\[
 e\longmapsto p v(t),\qquad f\longmapsto-t^i.
\]
Here is the complete syzygy check.  If \(a p v-bt^i=0\) in
\(S_0\), reduction modulo \(p\) gives
\(b=t^{N-i}u+p b_1\).  The element \(p\) is regular on
\(S_0\), so the original equality gives \(av=b_1t^i\).
Consequently
\[
 (a,b)=(b_1/v)(t^i,pv)+u(0,t^{N-i}).
\]
These are precisely the displayed relation columns, since \(U_c\)
is a unit.  This calculation includes \(i=0,N\).

As an \(S_j\)-module killed by \(w\), the ideal fits in
\[
 0\longrightarrow J_i\longrightarrow S_j/(w)
      \longrightarrow S_j/(p,w,t^i)\longrightarrow0.
\]
The middle term is perfect, because \(w\) is regular on \(S_j\).
The last term has length \(i\) over \(\widehat D_j[[w]]\).
This uses that \(p\) is a uniformizer, and introduces no
ramification multiplier.  The shift \([1]\) in
\eqref{eq:singular-monic-image-shift} reverses the negative sign
of the ideal class.  Hence the detector starting over
\(\widehat D_j\) satisfies
\begin{equation}\label{eq:singular-monic-witness-values}
 \rho_c([M_i])=i\pmod N.
\end{equation}

If \(k\) is infinite, \(D_j=O\), so there is no coefficient-degree
factor.  If \(k\) is finite, the completed extension
\(\widehat D_j/\widehat O\) is Galois with residue extension
\(k_j/k\).  For clarity, this follows directly from Hensel lifting:
the reduction of \(Q_j\) splits into \(m_j\) distinct roots over
\(k_j\); each lifts uniquely in \(\widehat D_j\), giving the
\(m_j\) automorphisms.  Distinct roots have unit differences, and
the Chinese remainder theorem gives
\[
 \widehat D_j\otimes_{\widehat O}\widehat D_j
          \simeq\prod_{\tau\in\operatorname{Gal}(k_j/k)}\widehat D_j.
\]
The polynomial recursion commutes with these automorphisms.
Consequently restriction to \(O\), followed by completion and
extension back to \(\widehat D_j\), splits the witness into
conjugates supported at \(\tau(\bar c_j)\).
Exactly one survives at the selected point.  Thus, with
\(m_j=[D_j:O]\) and \(m_j=1\) in the infinite case, define
\[
 y_j=[\operatorname{Res}_{D_j/O}M_1(c_j)]-m_j[A[C_p]].
\]
The evaluation is
\begin{equation}\label{eq:singular-monic-coordinate-values}
 \rho_i(y_j)=\delta_{ij}\pmod N.
\end{equation}
No residue degree is divided out, so no condition on
\(\gcd(m_j,N)\) is required.  By
\eqref{eq:singular-monic-annihilation}, \(Ny_j=0\), and the
generic regularity argument shows that \(y_j\) is generically zero.
These give the cyclic split section.
For completeness, coefficient restriction does not enlarge the original
support point: the finite \'etale coefficient map has exact pushforward
preserving perfect complexes, flat base change commutes with \(\pi^*\),
and the closed immersion \(\beta_*\) commutes with that base change.
Thus the generic-hypersurface image of a restricted witness is the
finite pushforward of its image before restriction.  Its nonperfect
support maps to its selected closed point over \(k\).  Distinct
degrees in the finite-field case, or distinct rational points in the
infinite-field case, therefore give the stated zero off-diagonal values.

We fix the normalizer convention explicitly.  For
\(a\in\{1,\ldots,p-1\}\), put
\[
 \phi_a(X)=(1+X)^a-1,\qquad
 V_a(X)=\sum_{h=0}^{a-1}(1+X)^{ph}.
\]
Then \(g(\phi_a(X))=V_a(X)g(X)\), with \(V_a(0)=a\).
The formal change
\[
 (X,z)\longmapsto(\phi_a(X),V_a(X)z)
\]
is an automorphism, multiplies the potential by a unit, and commutes
with the generic-hypersurface diagram.  Under its geometric pullback,
support at \(\bar c\) moves to \(a^{-1}\bar c\).

If its induced ring automorphism is \(h_a(\sigma)=\sigma^a\),
geometric pullback of a module is \(R\otimes_{h_a,R}M\).
The identification \(r\otimes m\mapsto h_a^{-1}(r)m\) makes
the generator act by the inverse group twist.  Thus the concrete
twist \(M^{(a)}\) whose generator acts as \(\mathcal T^a\), when
\(\mathcal T\) acts on \(M\), has its support multiplied by \(a\).
These conventions give inverse bijections of
\(\mathbb F_p^\times\), and both preserve the identity label.

The selected nonzero rational points have disjoint free scalar orbits
when \(k\) is infinite.  In the finite case the relative norm
argument above excludes every nonidentity scalar-conjugate collision,
and the distinct degrees exclude collisions between different indices.
Therefore for the concrete twists
\begin{equation}\label{eq:singular-monic-normalizer-values}
 \rho_i(y_j^{(a)})=
 \begin{cases}1,&i=j\text{ and }a=1,\\0,&\text{otherwise}.
 \end{cases}
\end{equation}
In particular the inverse labeling convention in Mackey's formula
does not change the unique surviving term.

Set \(z_j=\operatorname{Ind}_{C_p}^{S_p}y_j\), and
\(\eta_{S_p}=(\rho_i)_i\operatorname{Res}_{C_p}^{S_p}\).
For a double coset outside the normalizer, the intersection of
\(C_p\) with its conjugate is trivial, since it has prime order.
Its Mackey contribution is induced from the underlying coefficient
class of \(y_j\), which is zero by its virtual coefficient rank.
The quotient \(N_{S_p}(C_p)/C_p=\mathbb F_p^\times\) supplies
each scalar twist once.  Therefore
\(\eta_{S_p}(z_j)=e_j\).  Induction preserves the actual
annihilation relation and generic vanishing.  This gives the
symmetric-group section and proves exact order \(N\).

Finally, a degree-\(p\) Young lattice restricts to a trivial cyclic
lattice when its partition is \((p)\); every other Young subgroup
has order prime to \(p\), so its restriction is a sum of regular
cyclic lattices.  Both types are killed.  All sources, meshes and
generic isomorphisms were constructed over the original \(O\).
Only the detectors used completion.  This proves
Theorem~\ref{thm:unramified-distinguished-monic} in full.

\begin{corollary}\label{cor:distinguished-monic-regularity}
Let \(O\) be any characteristic-zero DVR with \(v_O(p)=1\), let \(n\ge2\), and
let \(F=t^n+\sum_{i<n}a_it^i\) with every \(a_i\in pO\).
For \(A=O[t]/(F)\), the following are equivalent:
\[
 \Phi_A\text{ is an isomorphism};\qquad\Phi_A\text{ is surjective};\qquad A\text{ is regular};\qquad
 a_0\in pO\setminus p^2O.
\]
In the regular case \(A\) is a DVR.  In every other case
Theorem~\ref{thm:singular-distinguished-monic} gives the stated
split infinite torsion obstruction already in degree \(p\).
\end{corollary}

\begin{proof}
The algebra \(A\) is finite free over \(O\), has dimension one,
and is local with maximal ideal \((p,t)\), since its special
fiber is \(k[t]/(t^n)\).  If \(a_0=pu\) with \(u\)
a unit, write
\(F=t^n+p(u+\sum_{i\ge1}(a_i/p)t^i)\).  The expression in
parentheses is a unit in \(A\), so \(p\in(t^n)\) and the maximal
ideal is generated by \(t\).  Thus \(A\) is a one-dimensional
regular local ring, hence a DVR; alternatively \(F\) is Eisenstein.
Its polynomial-generation property follows from
Theorem~\ref{thm:regular}.
If \(a_0\in p^2O\), then \(F\in(p,t)^2\) in the regular local
ring \(O[t]_{(p,t)}\).  Thus the cotangent space of \(A\) has
dimension two while \(\dim A=1\), so \(A\) is singular.  Here
\(N\ge2\), and the preceding theorem proves nonsurjectivity.
\end{proof}

\begin{corollary}\label{cor:unramified-monic-completed-field}\label{cor:singular-monic-generic-field-order}
Under the hypotheses of Theorem~\ref{thm:unramified-distinguished-monic},
suppose that \(\widehat K[t]/(F)\) is a field, where
\(\widehat K=\operatorname{Frac}(\widehat O)\).
Then \(N=n\), so the split section has countably many generators
of exact order \(n\).  This includes arbitrary residue fields.
\end{corollary}

\begin{proof}
The constant term is nonzero, since \(F\) is irreducible of
degree \(n\ge2\).  Write \(\nu=v_O(a_0)\ge2\).
A complete discretely valued field has a unique extension of its
absolute value to a finite extension; hence that valuation is
Galois invariant \cite[Tags 04GM, 032L and 09E8]{Stacks}.  The cited statements require
completeness, not finiteness or perfection of the residue field.
Thus every conjugate root of \(F\) has valuation \(\nu/n\).
The elementary symmetric expressions give
\[
 v_O(a_i)\ge\frac{(n-i)\nu}{n}.
\]
If \(r<\infty\), its valuation-one coefficient forces
\(r\ge n(1-1/\nu)\ge n/2\), so \(pr\ge n\).
If \(r=\infty\), \(N=n\) by definition.  This proves the claim.
For a noncomplete base the hypothesis deliberately concerns the
completed generic algebra.
\end{proof}

\begin{example}\label{ex:singular-monic-p2-lower-coefficient}
Let \(p=2\), \(F=t^3+2t+4\), and \(A=O[t]/(F)\), with \(O=\mathbb Z_2\) or \(O=\mathbb Z_{(2)}\).  Then \(r=1\) and \(N=2<n=3\).
Take
\[
 D=O[\theta]/(\theta^3+\theta+1),\quad
 q=2\theta,\quad c=-\theta(\theta+1),\quad s=1+q,
\]
and put
\[
 a(t)=q-\frac{c}{s}t,\qquad
 U(t)=\frac{c^2}{s^2}+ct.
\]
The polynomial defining \(D\) has no root modulo two, hence is
irreducible and separable there.  Thus \(D\) is finite \'etale local
of degree three over \(O\); over \(\mathbb Z_2\) it is the
unramified cubic extension.  Both \(c\) and \(s\) are units.
Direct expansion, using \(q^2+2q+4c=0\), gives
\[
 g(a(t))+cF(t)=t^2U(t),\qquad g(X)=X^2+2X.
\]
Consequently
\[
 \mathcal T=
 \begin{pmatrix}1+a(t)&-t\\ U(t)t&-1-a(t)\end{pmatrix}
 \quad\text{satisfies}\quad
 \mathcal T^2=I-cF(t)I=I
 \quad\text{over }A_D.
\]
Let \(L\) be the corresponding rank-two \(A_D\)-lattice.
The residue \(\bar c=\bar\theta^2+\bar\theta\) has degree three,
so the one-conjugate evaluation above gives
\[
 \left[\operatorname{Res}_{D/O}L\right]-3[A[C_2]]
\]
exact order two and generic value zero.  The same finite formulas
work over \(\mathbb Z_{(2)}\), because \(s\) remains a unit.
Since \(S_2=C_2\), this symmetric-group class also lies outside the
Young span.  No assertion that the generic algebra is a field is needed.
\end{example}

\begin{remark}\label{rem:distinguished-completed-field-hypothesis}
The completed-field condition cannot be replaced by irreducibility
only over \(\Q\) for the localized base.  The polynomial
\(t^3+2t+4\) has none of its possible integer roots
\(\pm1,\pm2,\pm4\), so it is irreducible over \(\Q\).
But \(F(2u)=4(2u^3+u+1)\), and the latter cubic has a simple
root modulo two.  Hensel's lemma gives a root in \(\Q_2\).
Here \(r=1\) and \(N=2<3\).
\end{remark}

\section{Coefficient rings with a one-dimensional tangent space in the special fibre}
\label{sec:curvilinear-special-fibre}

The monic criterion also applies when the coefficient residue field
is arbitrary.  A Cohen coefficient ring separates the residue
field from the nilpotent direction in the special fibre.  We make
this reduction explicit, with the relative degree kept separate from the absolute rank.
For an Artinian local ring $(C,\mathfrak n,k)$, write
\[
 \operatorname{edim}(C)=\dim_k\mathfrak n/\mathfrak n^2.
\]
Thus $\operatorname{edim}(C)\leq1$ means that its maximal ideal
has at most one generator.  This condition concerns the special
fibre, rather than the embedding dimension of the coefficient ring
itself.

\begin{theorem}\label{thm:curvilinear-special-fibre}
Let $(A,\mathfrak m,k)$ be a complete noetherian local ring of mixed
characteristic $(0,p)$.  Suppose that multiplication by $p$ is
injective on $A$, that $A/pA$ is Artinian, and that
\[
 \operatorname{edim}(A/pA)\leq1.
\]
Then the following conditions are equivalent:
\[
 \Phi_A\text{ is an isomorphism},\qquad
 A\text{ is regular},\qquad A\text{ is a DVR}.
\]
More precisely, there is a complete DVR $O\subset A$, with
uniformizer $p$ and residue field $k$, such that, for
$n=\operatorname{length}_{A/pA}(A/pA)$,
\begin{equation}\label{eq:curvilinear-presentation}
 A\cong O[t]/F,\qquad
 F=t^n+\sum_{i=0}^{n-1}a_it^i,\qquad a_i\in pO.
\end{equation}
If $n=1$, then $A=O$.  If $A$ is singular, then $n\geq2$ and
$a_0\in p^2O$.  Let $r$ be the least $1\leq i<n$ for which
$a_i\notin p^2O$, with $r=\infty$ if there is none, and put
\[
 N=\min(n,pr),\qquad N=n\text{ when }r=\infty.
\]
The degree-$p$ generic specialization kernel contains a subgroup
isomorphic to $\bigoplus_{\mathbb N}\Z/N$ which is split in
$K_0(\Lat_A(S_p))$.  Its retraction is defined on that whole
Grothendieck group and annihilates every Young permutation class.
The same assertion holds for $C_p$.  In the singular case, if $A[1/p]$ is a field,
then $N=n$.
\end{theorem}

The integer $n$ in the presentation is the length of the special
fibre over its own residue field.  When that field is finite of
degree $f$ over $\F_p$, the rank of $A$ over $\Z_p$ is $fn$.
It is the relative degree $n$, rather than $fn$, that appears in
the field-case obstruction.

\subsection{The coefficient presentation}

\begin{lemma}\label{lem:curvilinear-cohen-presentation}
Let $(A,\mathfrak m,k)$ be a complete noetherian local ring of mixed
characteristic $(0,p)$, with $p$ a nonzerodivisor and $A/pA$ Artinian.
There is a complete coefficient DVR $O\subset A$ with uniformizer $p$
and residue field $k$, and $A$ is finite free over $O$.
If $\operatorname{edim}(A/pA)\le1$, the monic presentation
\eqref{eq:curvilinear-presentation} exists.
\end{lemma}

\noindent\emph{Proof idea.} Cohen's coefficient ring separates the residue field from the nilpotent
special-fibre direction. Completeness lifts a residue basis to a coefficient
basis, and the nonzerodivisor hypothesis proves its independence. A cyclic
special-fibre maximal ideal then gives the monic equation.

\begin{proof}
The Cohen structure theorem supplies a coefficient ring of $A$
\cite[Theorem~10.160.8, Tag~032A]{Stacks}.  Since $A$ has
characteristic zero, this coefficient ring is a complete DVR $O$
with uniformizer $p$, and its residue field maps isomorphically
to $k$.  Equivalently, the map from the Cohen DVR into $A$ is
injective: its kernel is an ideal of that DVR, and a nonzero
kernel would contain a power of $p$, contrary to injectivity of
multiplication by $p$ on the nonzero ring $A$.

Put $C=A/pA$.  The map $O/pO\to C$ is injective.  Indeed, a
nonzero residue class from $O/pO$ maps to an element of $A$
whose image in $k$ is nonzero; that element is a unit, and
cannot belong to $pA$.  This identifies $k$ with a coefficient
field of $C$.

The Artinian hypothesis gives an integer $c\geq1$ with
$\mathfrak m^c\subset pA$.  Consequently
\[
 p^jA\subset\mathfrak m^j,\qquad
 \mathfrak m^{cj}\subset p^jA\quad(j\geq1).
\]
The $p$-adic and maximal-ideal-adic topologies on $A$ are
therefore equivalent.  In particular $A$ is complete and
separated for the $p$-adic topology.

Choose a $k$-basis $\bar b_1,\ldots,\bar b_d$ of $C$ and
lifts $b_1,\ldots,b_d\in A$.  These lifts form an $O$-basis
of $A$.  For surjectivity, express any element of $A$ modulo
$pA$ as a $k$-linear combination of the $\bar b_i$, lift its
coefficients to $O$, subtract, and divide the difference by
$p$.  Repeating this operation gives coefficients in $O$ as
convergent $p$-adic series, and represents the original element
as their linear combination of the $b_i$.  For independence,
reduce an equality $\sum_i c_i b_i=0$ modulo $pA$.  The basis
property forces every $c_i\in pO$.  Since $p$ is a
nonzerodivisor on $A$, divide the equality by $p$ and repeat.
Each $c_i$ then belongs to $\bigcap_jp^jO=0$.  Thus $A$ is
finite free over $O$.

For the final assertion assume $\operatorname{edim}(C)\le1$.
Write $\mathfrak n$ for the maximal ideal of $C$. If
$\operatorname{edim}(C)=0$, Nakayama's lemma gives
$\mathfrak n=0$, so $C=k$ and the preceding basis argument,
with $b_1=1$, gives $A=O$.

Otherwise choose $\bar t\in\mathfrak n$ whose image spans
$\mathfrak n/\mathfrak n^2$.  Nakayama's lemma gives
$\mathfrak n=(\bar t)$.  Let $n$ be the least positive
integer with $\bar t^n=0$.  Repeatedly subtracting a residue
in the coefficient field and dividing by $\bar t$ shows that
\[
 1,\bar t,\ldots,\bar t^{n-1}
\]
span $C$ over $k$.  They are independent: in a nonzero
relation, the lowest nonzero coefficient would express
$\bar t^j$ times a unit as zero for some $j<n$.  This
contradicts the definition of $n$.  Hence
$C\cong k[t]/t^n$, and both its $k$-dimension and its
composition length are $n$.

Choose any lift $t\in\mathfrak m$ of $\bar t$.  The same
basis argument now proves that $1,t,\ldots,t^{n-1}$ is an
$O$-basis of $A$.  There is a unique relation
\[
 t^n+\sum_{i=0}^{n-1}a_it^i=0,\qquad a_i\in O.
\]
Reducing modulo $p$ proves $a_i\in pO$ for every $i$.
The homomorphism $O[T]/(T^n+\sum_i a_iT^i)\to A$ carries
one displayed $O$-basis onto the other and is therefore an
isomorphism.  This proves the lemma.
\end{proof}

\subsection{Regularity and the obstruction}

\noindent\emph{Proof idea.} The coefficient presentation turns regularity into the first-order
constant-term test. In the singular case the monic detector supplies the
nonzero class, including its exact order.

\begin{proof}[Proof of Theorem~\ref{thm:curvilinear-special-fibre}]
The lemma gives the asserted presentation and proves that $A$
is finite flat over the DVR $O$.  Therefore $\dim A=1$.
When $n=1$ we have $A=O$ and the positive regular-ring theorem
applies.

Suppose $n\geq2$.  The local ring $O[t]/F$ has maximal ideal
$(p,t)$.  The localization of $O[t]$ at $(p,t)$ is a regular
local ring of dimension two.  In its cotangent space, the
image of $F$ is the image of $a_0$: the term $t^n$ and every
$a_it^i$ with $i\geq1$ belong to $(p,t)^2$.  Thus the
quotient has embedding dimension one exactly when
$a_0\notin p^2O$, and embedding dimension two otherwise.
Since it has dimension one, this is exactly the stated
regularity criterion.  A one-dimensional noetherian regular
local ring is a DVR.

In the regular case the positive theorem for regular local
coefficient rings proves that $\Phi_A$ is an isomorphism.
In the singular case,
Theorem~\ref{thm:unramified-distinguished-monic} applies to
the coefficient DVR $O$ and the polynomial $F$.  Its section
and whole-group Young-killing retraction give the claimed
split subgroup, with $N=\min(n,pr)$.  Here $N\geq2$,
because $n\geq2$, $p\geq2$, and every finite $r$ is
positive.  The retraction is nonzero, so $\Phi_A$ is not
surjective.  This proves both implications in the criterion.

If $A[1/p]$ is a field, completeness of $O$ makes this exactly
the hypothesis of Corollary~\ref{cor:unramified-monic-completed-field}.
Its valuation argument gives $N=n$, with no cardinality or
perfection assumption on $k$.
\end{proof}

\subsection{Orders with square-zero special-fibre radical}

\begin{lemma}\label{lem:squarezero-fibre-overring}
Let $O$ be a characteristic-zero DVR with uniformizer $p$, let
$(A,\mathfrak m)$ be a nonzero commutative local algebra finite free
over $O$, and suppose $O/pO\to A/\mathfrak m$ is an isomorphism.
Assume that the maximal ideal of $A/pA$ has square zero.
Then either $A$ is a DVR, or
\[
 B=p^{-1}\mathfrak m\subset A[1/p]
\]
is a commutative $O$-algebra finite free of the same rank as $A$,
with $A=O+pB$.  In the latter case, if $A$ is not a DVR, that
rank is at least two.
\end{lemma}

\noindent\emph{Proof idea.} The square-zero special fibre forces the maximal-ideal square into
$pA$. If $p$ is tangent-visible this constructs the first-conductor
overring; otherwise the maximal ideal is invertible and hence principal,
forcing a DVR.

\begin{proof}
The special-fibre assumption is precisely $\mathfrak m^2\subset pA$.
If $p\notin\mathfrak m^2$, then every element $pa$ of $\mathfrak m^2$
has $a\in\mathfrak m$: otherwise $a$ is a unit and $p=a^{-1}pa$
would lie in $\mathfrak m^2$.  Thus
$\mathfrak m^2\subset p\mathfrak m$.  It follows that
$p^{-1}\mathfrak m$ is closed under multiplication, and it contains
$1$ because $p\in\mathfrak m$.  It is finite free over $O$, since
$\mathfrak m$ is a finite torsion-free $O$-module.  The inclusions
$pA\subset\mathfrak m\subset A$ show that it has the same rank
as $A$.  The residue-field hypothesis gives $A=O+\mathfrak m$, so
$A=O+pB$.

If $p\in\mathfrak m^2$, then $\mathfrak m^2=pA$.
Since $p$ is a nonzerodivisor, fractional ideals in $A[1/p]$ give
$\mathfrak m\cdot(p^{-1}\mathfrak m)=A$.  Write
$1=\sum_j a_jb_j$ with $a_j\in\mathfrak m$ and
$b_j\in p^{-1}\mathfrak m$.  At least one product $a_jb_j$
is a unit in the local ring $A$; fix such $a,b$.
The element $a$ is a nonzerodivisor because $ab$ is a unit.
For $x\in\mathfrak m$, the product $bx$ belongs to $A$, and
$x/a=(bx)/(ab)\in A$.  Thus $\mathfrak m=aA$.
The finite flat algebra $A$ has Krull dimension one; its embedding
dimension is therefore one.  It is a regular local ring, hence a
DVR.  This argument did not assume in advance that $A$ was a domain.
Finally a rank-one finite free $O$-algebra with primitive identity
is $O$ itself, so the non-DVR case has rank at least two.
\end{proof}

\begin{corollary}\label{cor:squarezero-special-fibre-classification}
Let $O$ be a characteristic-zero DVR with uniformizer $p$ and
residue field $k$. Let $A$ be a nonzero commutative local algebra
finite free over $O$, with residue field $k$, and assume the
maximal ideal of $A/pA$ has square zero. Then the symmetric-group induction
ring of $A$ is polynomial on its trivial classes if and only if
$A$ is regular.  Every nonregular case has a split countable sum of
$\mathbb Z/2$ in its degree-$p$ generic kernel, with a whole-group
retraction annihilating the Young classes.
\end{corollary}

\begin{proof}
A regular local finite flat algebra over $O$ has dimension one and
is a DVR, so the regular coefficient theorem applies.  In every
other case the lemma writes $A=O+pB$ with $B$ finite free of rank
at least two and gives $\mathfrak m^2\subset p\mathfrak m$.
The uniform first-conductor theorem, Theorem~\ref{thm:first-conductor},
applies to this single overring $B$ and gives the asserted obstruction
over every residue field.
\end{proof}

\begin{proposition}\label{prop:finite-residue-coefficient-ring}
Let $(A,\mathfrak m,k)$ be a complete noetherian local ring of mixed
characteristic $(0,p)$, assume $p$ is a nonzerodivisor, and suppose
$A/pA$ is Artinian. Then $A$ is finite free over a complete coefficient
DVR with uniformizer $p$ and residue field $k$. If the maximal ideal
of $A/pA$ has square zero, the preceding polynomiality classification
applies. No finiteness or perfection of $k$ is required.
\end{proposition}
\begin{proof}
The first assertion is the first part of
Lemma~\ref{lem:curvilinear-cohen-presentation}, whose successive
approximation and independence argument used only the Artinian
hypothesis. Apply Corollary~\ref{cor:squarezero-special-fibre-classification}
to the resulting finite free coefficient algebra for the second.
\end{proof}

\section{Socle directions visible in the tangent space}

Only the first-order coefficient boundaries and the homotopy for
multiplication by $p$ are needed for the following extension of the
first-conductor construction.

\begin{theorem}\label{thm:tangent-socle-orders}
Let $O$ be a characteristic-zero DVR with uniformizer an odd prime $p$
and residue field $k$.  Let $(A,\mathfrak m)$ be a nonzero
commutative local $O$-algebra finite free over $O$, with residue field
$k$.  Suppose $p\notin\mathfrak m^2$ and that there is an element
\[
 \epsilon\in\mathfrak m\setminus(pA+\mathfrak m^2)
 \quad\text{such that}\quad
 (\epsilon/p)\mathfrak m\subset\mathfrak m
 \quad\text{inside }A[1/p].
\]
Then the degree-$p$ generic lattice kernel contains a split countable
sum of copies of $\mathbb Z/2$, with a whole-group retraction
annihilating every Young permutation class.
\end{theorem}

\subsection{The coefficient maps and the invariant}
\label{sec:visible-tate-operators}

The independent classes of $p,\epsilon$ in $\mathfrak m/\mathfrak m^2$
can be extended to a $k$-basis $p,x_1=\epsilon,x_2,\ldots,x_e$.
There is an isomorphism of $O$-modules
\[
 A/\mathfrak m^2\cong O/p^2O\oplus\bigoplus_{i=1}^e kx_i,
\]
where $x_ix_j=px_i=0$.  Indeed the chosen classes span, and an
$O$-linear relation would contradict their independence in the
cotangent space after its constant term is reduced modulo $p$.
Thus projection onto $O/p^2O$ is a ring map, as are the maps to
$k[\varepsilon]/\varepsilon^2$ selecting the individual $x_i$.
The first map may be chosen to send $\epsilon$ to zero.

For an $A$-lattice, apply these coefficient quotients and take
connecting maps on the Tate cohomology of its residue representation.
Denote the resulting odd maps by $\beta,\delta_1,\ldots,\delta_e$.
The same polynomial homotopy as before supplies an odd map $h$ with
\[
 h^2=0,\qquad \beta h+h\beta=I,\qquad
 \delta_i h+h\delta_i=0.
\]
These identities use respectively $p$ odd, the homotopy $dh+hd=pI$
on the $O/p^2O$ quotient, and its coefficient-of-$\varepsilon$
identity on the dual-number quotient.
All the maps anticommute with the connecting homomorphism of an
admissible lattice sequence, by the upper triangular differential
and homotopy identities.

Let $\mathcal F$ be the graded $k$-algebra freely generated by these
odd symbols subject only to the displayed three relations.  In
particular no curvature or multiplication-table relation is imposed
on $\beta^2$ or $\beta\delta_i+\delta_i\beta$.
Every residue Tate module is a finite-dimensional graded
$\mathcal F$-module.  For a simple module $S\cong\Pi S$, its
composition multiplicity modulo two is additive on lattice exact
sequences: the exact two-periodic cycle has defect $[K]+[\Pi K]$,
where $K$ is the kernel of its first map.  If any $\delta_i$ acts
nontrivially on $S$, this invariant kills all lattices defined over
$O$.  This argument is the same finite-length category calculation
as the simple-parity lemma and requires no further relations in
$\mathcal F$.

\subsection{The lattice and its first-order calculation}

Put $u=\epsilon/p$ and $w=pu^2=u\epsilon$.  The hypothesis that
$u$ preserves $\mathfrak m$ gives $w\in\mathfrak m$.
Extend coefficients to any finite unramified local extension $O'/O$
and choose a unit $c\in O'$ with residue $\eta$.
The endomorphism $u$ still preserves the extended maximal ideal.
Define
\[
 \alpha=1+cw,
 \qquad
 v=-c\left(1+\sum_{j=2}^p\binom pj p^{j-2}c^{j-1}u^{2j-2}\right).
\]
This expression belongs to $A'=A\otimes_OO'$ and satisfies
$v\equiv-c\pmod{\mathfrak mA'}$.
For $j<p$, the summand is
$(\binom pj/p)c^{j-1}w^{j-1}\in\mathfrak mA'$.
For $j=p$, it is $c^{p-1}u^2w^{p-2}$, which is also in
$\mathfrak mA'$ because $p-2\ge1$ and $u$ preserves that ideal.
Thus $v$ is a unit.  Binomial expansion gives
$\alpha^p+\epsilon^2v=1$.
Let $C_\alpha$ be the companion matrix in the power basis of
$q_\alpha(z)=(z^p-\alpha^p)/(z-\alpha)$; let $a$ be its last
coordinate row and $b_0$ its first coordinate column, as in the companion construction in Section~\ref{sec:first-conductor-odd}.
The rank-$p$ matrices
\[
 T_j=\begin{pmatrix}
 \alpha&\epsilon^j a\\v\epsilon^{2-j}b_0&C_\alpha
 \end{pmatrix},\qquad j=0,1,2,
\]
therefore have characteristic polynomial $z^p-1$ and define cyclic
lattices.  The endpoint cyclic bases and the coefficient-split mesh
prove $2([M_1]-[A'[C_p]])=0$ exactly as above.

We record all first-order matrices, including the entries required
for parity self-isomorphism.  Use the even Tate basis consisting of
the trivial vector and the augmentation invariant $-D(C)b_0$, and
the odd basis consisting of the trivial vector and the augmentation
coinvariant $b_0$; here $C=C_1$ and $D(z)=(N(z)-p)/(z-1)$.
For a general choice of the $O/p^2O$ projection, write its images
of $\epsilon,w$ as $pe_0,pw_0$.  For $\delta_i$, let $e_i,w_i$
be the first-order coefficients of $\epsilon,w$ along $x_i$.
All these scalars are in $k$; in our chosen basis $e_1=1$, $e_i=0$
for $i>1$, and $e_0$ may be taken zero.
The two parity matrices are
\[
 \beta^0=\begin{pmatrix}\eta w_0&-e_0\\-\eta e_0&1\end{pmatrix},
 \qquad
 \beta^1=\begin{pmatrix}1&e_0\\\eta e_0&\eta w_0\end{pmatrix},
\]
\[
 \delta_i^0=\begin{pmatrix}\eta w_i&-e_i\\-\eta e_i&0\end{pmatrix},
 \qquad
 \delta_i^1=\begin{pmatrix}0&e_i\\\eta e_i&\eta w_i\end{pmatrix}.
\]
Here $h^0=\operatorname{diag}(1,0)$ and
$h^1=\operatorname{diag}(0,1)$.
To verify the formulas directly, $(C-I)(-D(C)b_0)=pb_0$ gives
the constant augmentation Bockstein, while the norm of the trivial
module is $p$.  Differentiating $q_\alpha$ at $\alpha=1$ gives
$D(z)$, and differentiating $N(C_\alpha)(C_\alpha-I)
=(\alpha^p-1)I$ gives $N'(C_\alpha)=-D(C)$ there.
The upper coupling evaluates to $-1$ on the even augmentation
generator and to $1$ through the odd norm boundary; the lower
coupling contributes the opposite pair.  These are the displayed
four blocks.  Terms of $\mathfrak m^2$ have zero image in every
coefficient quotient, so they cannot change this calculation.

Matrix multiplication gives, on both parities,
\[
 \beta^2=\eta(w_0-e_0^2)I,
 \qquad
 \beta\delta_i+\delta_i\beta
       =\eta(w_i-2e_0e_i)I.
\]
Moreover $U=\operatorname{im}h$ has one dimension in each parity
over the parameter field $k'$, and
\[
 \delta_i|_U=e_iP,\qquad
 P=\begin{pmatrix}0&\eta\\-1&0\end{pmatrix},\qquad P^2=-\eta I.
\]
These statements establish the scalar relations on $U$ explicitly;
they are not deductions from an unproved presentation of the
coefficient ring.

Choose $\eta$ to generate $k'/k$ and restrict coefficients to $A$.
The resulting graded Tate module $S_\eta$ is simple.  A nonzero
submodule meets $U$ by $\beta h+h\beta=1$; its intersection is
stable under $P$, and $P^2$ generates $k'$.  Since $U$ has one
$k'$-line in each parity and $P$ is invertible, that intersection
is $U$.  Applying $\beta$ gives $H=U\oplus\beta U$.

For self-parity, let $J_0=\left(\begin{smallmatrix}0&\eta\\1&0\end{smallmatrix}\right)$
on $U$, and extend by $J(\beta u)=-\beta J_0u$.
The matrix $J_0$ anticommutes with every $e_iP$ and commutes with
the scalar formulas for $\beta^2$ and
$\beta\delta_i+\delta_i\beta$.  Consequently $J$ anticommutes
with all odd generators and is invertible.  It gives
$S_\eta\cong\Pi S_\eta$.
The simple-coordinate invariant therefore detects the lattice
class by one modulo two and kills all constant classes.

When $k$ is finite, take parameter extensions of distinct prime
degrees greater than $p$.  Their simple modules have distinct dimensions.
Under a generator
twist $T\mapsto T^a$, the square of $\delta_1$ on $U$ changes from
$-\eta$ to $-a\eta$, by the Tate comparison maps in degrees zero,
one and two.  A scalar-conjugate collision would imply $a^r=1$
by the relative norm; the prime degree $r>p$ forces $a=1$.
When $k$ is infinite, take $O'=O$ and choose countably many
nonzero parameters in disjoint $\mathbb F_p^\times$-orbits.
The same simplicity and self-parity argument uses $k'=k$;
the scalar $-\eta$ distinguishes the chosen simple modules,
and each nonzero scalar orbit is free.
Mackey restriction after induction to $S_p$ thus detects each
chosen coordinate exactly once.  All other intersections contribute
free cyclic modules.  Finite composition length gives finite support
of the coordinate vector.  Together with the exact mesh relation,
this proves the split countable two-torsion assertion.
Its image is in the generic kernel because the generic lattice
Grothendieck group is torsion-free.  This proves the theorem.

\begin{lemma}\label{lem:tangent-socle-regularity-reduction}
Let $(A,\mathfrak m)$ be a commutative local algebra finite free
over a DVR $O$ with uniformizer $p$ and the same residue field.
Write $C=A/pA$, with maximal ideal $\mathfrak n$.
If $C$ is not a field and
$\operatorname{Soc}(C)\not\subset\mathfrak n^2$, then either $A$
is a DVR, or $p\notin\mathfrak m^2$ and a lift $\epsilon$ of
any socle class outside $\mathfrak n^2$ satisfies
\[
 \epsilon\in\mathfrak m\setminus(pA+\mathfrak m^2),
 \qquad (\epsilon/p)\mathfrak m\subset\mathfrak m.
\]
\end{lemma}

\begin{proof}
The socle class lies in $\mathfrak n$, since $C$ is local and
not a field.  A lift $\epsilon$ therefore lies in
$\mathfrak m\setminus(pA+\mathfrak m^2)$, and its socle
property says $\epsilon\mathfrak m\subset pA$.
If $\epsilon y=pa$ for some $y\in\mathfrak m$ and unit $a$,
then $\epsilon$ and $y$ are nonzerodivisors.
For every $z\in\mathfrak m$ write $\epsilon z=pb$.
Cancellation in $\epsilon z=\epsilon y a^{-1}b$ gives
$z=ya^{-1}b$.  Hence $\mathfrak m=yA$, so the one-dimensional
local ring $A$ is regular and is a DVR.

Otherwise every product $\epsilon y$ belongs to $p\mathfrak m$.
Thus $u=\epsilon/p$ preserves $\mathfrak m$, and consequently
also $\mathfrak m^2$.  If $p\in\mathfrak m^2$, it would follow
that $\epsilon=up\in\mathfrak m^2$, contradicting the chosen
tangent class.  This proves the second alternative.
\end{proof}

\begin{corollary}\label{cor:linear-special-fibre-socle}
Under the coefficient and residue-field hypotheses of the theorem,
assume $A$ is singular, put $C=A/pA$ and let $\mathfrak n$
be its maximal ideal.  If
\[
 \operatorname{Soc}(C)\not\subset\mathfrak n^2,
 \qquad \operatorname{Soc}(C)=\{c\in C:\mathfrak n c=0\},
\]
and $C$ is not a field, then the theorem's obstruction applies.
\end{corollary}

\begin{proof}
The preceding lemma gives $p\notin\mathfrak m^2$ and the precise
endomorphism condition of Theorem~\ref{thm:tangent-socle-orders}.
\end{proof}

\begin{corollary}\label{cor:degenerate-quartic-special-fibre}
Let $O$ be a characteristic-zero DVR with uniformizer an odd prime
$p$ and residue field $k$. Let $A$ be a commutative local $O$-algebra,
finite free of rank four, with residue field $k$ and special-fibre
Hilbert function $(1,2,1)$. If the
multiplication form
\[
 (\mathfrak n/\mathfrak n^2)\times
 (\mathfrak n/\mathfrak n^2)\longrightarrow\mathfrak n^2
\]
is degenerate, then polynomial generation fails, with the preceding
split countable two-torsion in degree $p$.
\end{corollary}

\begin{proof}
Choose a nonzero vector in the radical of that bilinear form.
Its lift to $\mathfrak n$ is killed by $\mathfrak n$, since
$\mathfrak n^3=0$, and lies outside $\mathfrak n^2$.
Apply the socle corollary.
\end{proof}

\begin{proposition}\label{prop:odd-isotropic-direction}
The conclusion of Theorem~\ref{thm:tangent-socle-orders} holds under
the following weaker hypothesis in place of preservation of
$\mathfrak m$ by $\epsilon/p$:
\[
 \epsilon\in\mathfrak m\setminus(pA+\mathfrak m^2),\qquad
 w=\epsilon^2/p\in\mathfrak m,\qquad
 w^{p-1}\in p\mathfrak m.
\]
The assumptions on $O,A,k$ and $p\notin\mathfrak m^2$ are unchanged.
\end{proposition}

\begin{proof}
Only the integral polynomial witness used preservation of
$\mathfrak m$.  Under the displayed hypotheses set $\alpha=1+cw$
and instead write its other coefficient as
\[
 v=-c\left(1+\sum_{j=2}^{p-1}\frac{\binom pj}{p}
                   c^{j-1}w^{j-1}
                +c^{p-1}\frac{w^{p-1}}p\right).
\]
This belongs to $A'$, is congruent to $-c$ modulo its maximal
ideal, and satisfies $\alpha^p+\epsilon^2v=1$ by the binomial
formula.  Thus the same companion lattices and mesh are available.
All first-order matrices in that proof depend only on
$\alpha=1+cw$, on $\epsilon$, and on $v\equiv-c$.
They apply unchanged, and give the same simple self-parity modules,
independent coordinates, and exact two-torsion classes.
\end{proof}

\subsection{The dyadic tangent-square criterion}

The following argument uses only first-order coefficient quotients.
It is independent of a presentation of the normalization or an overring.

\begin{theorem}\label{thm:dyadic-tangent-square}
Let $O$ be a characteristic-zero DVR with uniformizer $2$ and
residue field $k$.  Let $(A,\mathfrak m)$ be a commutative local
$O$-algebra, finite free over $O$, with residue field $k$.
Suppose $2\notin\mathfrak m^2$ and there is an element
\[
 \epsilon\in\mathfrak m\setminus(2A+\mathfrak m^2)
 \quad\hbox{with}\quad \epsilon^2\in2\mathfrak m.
\]
Then the degree-two generic lattice kernel contains a split countable
direct sum of copies of $\mathbb Z/2$.  Its retraction, defined on
the whole degree-two lattice Grothendieck group, annihilates all
Young permutation classes.
\end{theorem}

\noindent\emph{Proof idea.} Use the coefficient direction together with the ordinary Tate boundary.
The connecting map reverses parity, so multiplicities of parity-fixed
simple objects become additive modulo two. The explicit involution is
chosen so that its residual operators generate one such simple object.

\begin{proof}
Choose a cotangent basis $2,x_1=\epsilon,x_2,\ldots,x_e$.
The quotient $A/\mathfrak m^2$ is
$O/4O\oplus\bigoplus_i kx_i$, with $x_ix_j=2x_i=0$.
Projection to $O/4O$ and the separate maps to
$k[t]/t^2$ give coefficient Bockstein maps $\beta,\delta_i$.
The projection onto $O/4O$ may be chosen to kill $\epsilon$;
we retain its general first-order coefficient in the formulas.

For an arbitrary $A[C_2]$-lattice with generator $T$, the two
residual Tate differentials coincide: both are $D=\bar T-I$.
Thus both parities are the same vector space
\[
 H=\ker D/\operatorname{im}D.
\]
The multiplication-by-two homotopy identifies the two parities.
Under this identification put $C=\beta^0$ and $Q_i=\delta_i^0$.
The identities for that homotopy give
\[
 \beta^1=C+I,\qquad \delta_i^1=Q_i.
\]
Use the free associative algebra
$\mathcal V=k\langle C,Q_1,\ldots,Q_e\rangle$, with automorphism
$\tau(C)=C+1$ and $\tau(Q_i)=Q_i$.
No additional multiplication-table relation is imposed.

The connecting map of any coefficient-split exact lattice sequence
is $\tau$-semilinear: it commutes with each $Q_i$, and interchanges
$C$ with $C+I$.  This follows by taking the two coefficient
boundaries of the upper-triangular Tate differential, whose sum
vanishes on cohomology.  If $K$ is the kernel of the first map of
the resulting exact periodic cycle, its Grothendieck-group defect
is $[K]+[\tau K]$.  Consequently the composition multiplicity
modulo two of a simple $\mathcal V$-module $S\cong\tau S$ is an
additive lattice invariant.  If a $Q_i$ acts nontrivially on $S$,
this invariant vanishes on every lattice defined over $O$.

Put $w=\epsilon^2/2\in\mathfrak m$.  Let $O'/O$ be a finite
unramified extension, and choose $c\in O'$ whose residue $\eta$
generates $k'/k$.  In $A'=A\otimes_OO'$ define
\[
 T=\begin{pmatrix}
 1-c\epsilon&-2\\
 -c\epsilon+c^2w&-1+c\epsilon
 \end{pmatrix}.
\]
This matrix squares to $I$.  For example, inside $A'[1/2]$ set
$a=c\epsilon/2$; then $T=I-2E(a)$ for the idempotent
\[
 E(a)=\begin{pmatrix}a&1\\a-a^2&1-a\end{pmatrix}.
\]
The entries of $T$ are in $A'$ by the displayed hypothesis, and the
injection $A'\longrightarrow A'[1/2]$ proves the integral identity.
Moreover
\[
 J_{\mathrm{int}}=\begin{pmatrix}1&0\\1-c\epsilon&-1\end{pmatrix}
 \quad\hbox{satisfies}\quad
 J_{\mathrm{int}}T=-TJ_{\mathrm{int}},\qquad J_{\mathrm{int}}^2=I.
\]
Thus the rank-two lattice $M_\eta$ is isomorphic to its sign twist.
The coefficient-split sequence
$0\to M_\eta\to A'[C_2]\otimes_{A'}M_\eta\to
M_\eta\otimes\mathrm{sgn}\to0$ gives
\[
 2\bigl([M_\eta]-[A'[C_2]]\bigr)=0.
\]
After restriction to $A$, the regular term has multiplicity
$[O':O]$.

Write the first-order coefficients of $\epsilon,w$ along $2$
as $e_0,w_0$, and along $x_i$ as $e_i,w_i$.  Thus $e_1=1$,
$e_i=0$ for $i>1$, and $e_0$ may be zero.  All coefficients
belong to $k$.  Since $T\equiv I\pmod{\mathfrak m A'}$,
the residual Tate space is $H=(k')^2$.  Taking the coefficient
of $2$ in $T-I$ and of $x_i$ gives
\[
 C=\begin{pmatrix}
 \eta e_0&1\\\eta e_0+\eta^2w_0&1+\eta e_0
 \end{pmatrix},\qquad
 Q_i=\eta e_i I+(\eta e_i+\eta^2w_i)N,
 \quad N=\begin{pmatrix}0&0\\1&0\end{pmatrix}.
\]
When $k$ is finite, take $[k':k]=r$ to be an odd prime greater than one.
Then $Q_1^2=\eta^2I$ generates $k'$ over $k$, because squaring
is an automorphism of each finite field.  Also
$\eta+\eta^2w_1\ne0$: otherwise $\eta\in k$.
Hence the image algebra contains $k'$ and $N$.
The upper-right entry of $C$ is one, so $C,N$ generate
$M_2(k')$.  Explicitly $NC-C_{11}N=E_{22}$,
$CN-C_{22}N=E_{11}$, and $E_{11}CE_{22}=E_{12}$.
It follows that $H$ is simple as a $\mathcal V$-module over $k$.

The matrix $J=I+N$ commutes with every $Q_i$ and satisfies
$JCJ^{-1}=C+I$: here $\operatorname{tr}C=1$ and $C_{12}=1$.
It therefore exhibits $H\cong\tau H$.
The corresponding composition multiplicity modulo two takes
the value one on $M_\eta$ and zero on the regular lattice.

For finite $k$, use unramified extensions of distinct odd prime degrees $r$.
The resulting simple modules have distinct dimensions $2r$ over
$k$, so their coordinates are independent.
If $k$ is infinite, use $O'=O$ and distinct nonzero parameters
$\eta\in k$ with $\eta+\eta^2w_1\ne0$.
Only finitely many values are excluded.  The image algebra is
again $M_2(k)$, and the distinct scalars $Q_1^2=\eta^2I$
distinguish the resulting simple modules.  The same intertwiner
proves self-complementarity.
Every finite-dimensional
module has only finitely many composition factors, giving a map
to a direct sum, not merely to a product.  The exact two-torsion
classes just constructed give its section.  All Young permutation
lattices in degree two are constant, so the retraction kills them.
Finally the generic lattice group is torsion-free, so these
two-torsion classes lie in its kernel.
\end{proof}

\begin{corollary}\label{cor:dyadic-linear-socle}
Under the same coefficient hypotheses, suppose $A$ is singular
and write $C=A/2A$ with maximal ideal $\mathfrak n$.
If $C$ is not a field and
$\operatorname{Soc}(C)\not\subset\mathfrak n^2$, the theorem applies.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:tangent-socle-regularity-reduction} gives
$2\notin\mathfrak m^2$ and a lift $\epsilon$ with
$\epsilon\mathfrak m\subset2\mathfrak m$.
In particular $\epsilon^2\in2\mathfrak m$.
\end{proof}

\subsection{Rank-four orders with a visible coefficient direction}

This section applies the first-order criteria of
Theorems~\ref{thm:tangent-socle-orders} and
\ref{thm:dyadic-tangent-square} to rank-four special fibres.
Together with the first-conductor and curvilinear theorems, these
criteria settle the visible-prime cases used in the complete
classification of Theorem~\ref{thm:all-quartic-local}.

\begin{lemma}\label{lem:degenerate-quartic-unramified}
Let $(A,\mathfrak m)$ be a local algebra finite free over a DVR
$O$ with uniformizer $p$ and the same residue field $k$.
Suppose $C=A/pA$ has Hilbert function $(1,2,1)$ and that its
multiplication form
\[
 B:(\mathfrak n/\mathfrak n^2)^2\longrightarrow\mathfrak n^2
\]
is degenerate, where $\mathfrak n$ is the maximal ideal of $C$.
Then $p\notin\mathfrak m^2$.
\end{lemma}

\noindent\emph{Proof idea.} If the residue prime disappeared from the cotangent space, a socle
direction in the special fibre would force a principal maximal ideal.
Comparing its embedding dimension gives the contradiction needed to make
the tangent construction available.

\begin{proof}
Suppose $p\in\mathfrak m^2$.  The two-dimensional cotangent
space of $C$ is then also the cotangent space of $A$.
Choose lifts $x,y$ of a basis such that $\bar x$ is in the
radical of $B$.  Its nonzero rank-one form has
$\bar y^2\ne0$, spanning $\mathfrak n^2$; and
$\mathfrak m=(x,y)$ by Nakayama.  Write
$x^2=pr$ and $xy=ps$ in $A$.

If $r$ is a unit, $x$ is a nonzerodivisor and cancellation in
$xy=x^2(s/r)$ gives $y=x(s/r)$.
If $s$ is a unit, $x$ is again a nonzerodivisor and cancellation
in $x^2=(xy)(r/s)$ gives $x=y(r/s)$.
Either conclusion would make $\mathfrak m$ principal, contradicting
its two-dimensional cotangent space.  Thus $r,s\in\mathfrak m$.
Since $p\in(x^2,xy,y^2)$, it follows that
\[
 p(1-t)=ay^2\qquad(t\in\mathfrak m, a\in A).
\]
Reduction modulo $p$ and $\bar y^2\ne0$ force $a\in\mathfrak m$.
Consequently $p\in\mathfrak m^3$.
But $\mathfrak n^3=0$, so
$\mathfrak m^3\subset pA$, and therefore $\mathfrak m^3=pA$.

For completeness, a regular principal power of the maximal ideal
forces the maximal ideal itself to be principal here.  The
fractional ideal $I=\mathfrak m^2/p\subset A[1/p]$ satisfies
$\mathfrak m I=A$.  In an expression $1=\sum_i a_i b_i$ with
$a_i\in\mathfrak m,b_i\in I$, one product $a_i b_i$ is a unit.
Fix that pair $a,b$.  Then $a$ is a nonzerodivisor, and for every
$z\in\mathfrak m$ one has $bz\in A$ and
$z/a=(bz)/(ba)\in A$.  Hence $\mathfrak m=aA$, the required
contradiction.
\end{proof}

\begin{example}\label{ex:quartic-unramified-field-order}
For $p=2$ or $p=3$, let
\[
 B=\mathbb Z_p[z]/(z^4-z-1),\qquad
 A=\mathbb Z_p\oplus p\mathbb Z_pz\oplus p\mathbb Z_pz^2
                         \oplus p^2\mathbb Z_pz^3.
\]
The polynomial is irreducible modulo $p$, so $B$ is the
unramified quartic DVR.  Here is a finite irreducibility check.
Modulo two there are no roots, and reduction modulo the sole
irreducible quadratic $z^2+z+1$ gives one.
Modulo three there are no roots; the remainders modulo the three
irreducible quadratics $z^2+1,z^2+z-1,z^2-z-1$ are respectively
$-z,1-z,1-z$.  Thus neither quartic has a proper factor.

Put $x=pz$ and $y=pz^2$.  Then $xy=p^2z^3$, and
\[
 A\simeq\mathbb Z_p[x,y]/(x^2-py,\ y^2-px-p^2).
\]
The relations reduce every polynomial to a linear combination
of $1,x,y,xy$; their images in $B$ are linearly independent,
which verifies the presentation and coefficient freeness.
Its special fibre is $k[x,y]/(x^2,y^2)$.
Thus the Hilbert function is $(1,2,1)$, the socle is
$k\cdot xy\subset\mathfrak n^2$, and $p\notin\mathfrak m^2$.
The last assertion also follows from the relation presentation:
both defining equations lie in $(p,x,y)^2$.

This order is outside the first-conductor form over $\mathbb Z_p$.
Indeed $xy\in\mathfrak m^2$ but $xy\notin p\mathfrak m$,
as is seen in the displayed coefficient basis; whereas a
first-conductor order has $\mathfrak m^2\subset p\mathfrak m$.
It is also outside the tangent-socle case.

Nevertheless choose $\epsilon=x$ and $w=y$.
Then $\epsilon^2=pw$ and $w^2=p(x+p)\in p\mathfrak m$.
For every odd $p$ the same presentation consequently satisfies
$w^{p-1}\in p\mathfrak m$, so the weaker odd criterion applies.
For $p=2$ the dyadic criterion applies directly, with explicit
involution
\[
 T=\begin{pmatrix}
 1-cx&-2\\-cx+c^2y&-1+cx
 \end{pmatrix}.
\]
The parameter extensions from that theorem supply split countable
two-torsion.  Notice that $\epsilon/p=z$ does not preserve
$\mathfrak m$: its product with $y$ is $pz^3\notin A$.
Thus the isotropic criterion is strictly stronger than the
endomorphism-of-the-maximal-ideal criterion, even for orders
whose generic algebra is a field.
\end{example}

\begin{theorem}\label{thm:quartic-visible-p}
Let $O$ be a complete characteristic-zero DVR with uniformizer $p$
and finite residue field $k$. Let $(A,\mathfrak m)$ be a commutative
local $O$-algebra, finite free of rank at most four, with
$O/pO\to A/\mathfrak m$ an isomorphism, and suppose
$p\notin\mathfrak m^2$.
Then polynomial generation by Young permutation lattices holds
if and only if $A$ is regular.
For every singular such $A$, there is a whole-group,
Young-killing detector of a nonzero generic-kernel class.
In the remaining special-fibre case of Hilbert function $(1,2,1)$,
the generic kernel contains split countable two-torsion in degree $p$.
The same negative conclusion for Hilbert function $(1,2,1)$ with
a degenerate multiplication form needs no assumption
$p\notin\mathfrak m^2$.
\end{theorem}

\noindent\emph{Proof idea.} The special-fibre length leaves only a binary multiplication form after
the curvilinear and square-zero cases. An isotropic direction gives the
detector. When a quadratic extension is needed, restrict an explicitly
simple module encoding the parameter field; transferring an abstract
two-torsion class would risk losing the obstruction.

\begin{proof}
Put $n=\operatorname{rank}_O A=\dim_k(A/pA)\le4$.
The cases $n\le3$ have a curvilinear or square-zero-radical special
fibre and are covered by the preceding classification.
For $n=4$, the only additional case is Hilbert function $(1,2,1)$.
Indeed if the cotangent dimension is two, its radical square
has dimension one, and its cube is zero by Nakayama; cotangent
dimension three gives radical square zero.

In the new case let $B$ be the symmetric multiplication form on
the two-dimensional cotangent space, valued in its one-dimensional
radical square.  If $B$ is degenerate, a radical vector gives a
socle class outside $\mathfrak n^2$.  The preceding lemma makes
$p$ visible in the cotangent space automatically.  The odd or
dyadic tangent-socle theorem applies.

Suppose $B$ is nondegenerate.  If $p=2$, the square form is
$aX^2+cY^2$ in a suitable basis, since the cross term is zero.
Over the finite, hence perfect, field $k$ it has a nonzero zero
(including when it is the zero form).
Lift such an isotropic direction to
$\epsilon\in\mathfrak m\setminus(pA+\mathfrak m^2)$.
Then $\epsilon^2\in pA\cap\mathfrak m^2=p\mathfrak m$,
and Theorem~\ref{thm:dyadic-tangent-square} applies.

For odd $p$, a nondegenerate binary quadratic form becomes
isotropic over an extension $k_s/k$ of degree $s\in\{1,2\}$.
Make the corresponding unramified coefficient extension $O_s/O$.
Normalize one coordinate of an isotropic vector to one, and lift
it to $\epsilon\in\mathfrak m_s$.  Its class is still transverse
to $p$, and $w=\epsilon^2/p\in\mathfrak m_s$.
For $p\ge5$, $\mathfrak n_s^3=0$ gives
$w^{p-1}\in pA_s\cap\mathfrak m_s^2=p\mathfrak m_s$.

When $p=3$, write $e$ for the tangent vector of $\epsilon$ and
$v$ for that of $w$.  Replacing $\epsilon$ by $\epsilon+pa$
changes the tangent vector of $w$ to $v+2ae$.
Its square under $B$ is
$B(v,v)+4aB(v,e)$ because $B(e,e)=0$.
If $B(v,e)\ne0$, choose $a\in k_s$ making this zero.
If $B(v,e)=0$, nondegeneracy in dimension two implies
$v\in k_s e$, so the square is already zero.
After lifting $a$ to $O_s$, we have $w^2\in p\mathfrak m_s$.
Thus in every odd characteristic the weaker criterion of
Proposition~\ref{prop:odd-isotropic-direction} holds over $A_s$.

It remains to detect the classes after restriction from $A_s$
to $A$; transfer of two-torsion through a quadratic extension
would not justify this step.  We instead inspect the restricted
first-order modules themselves.  Take distinct sufficiently large
odd primes $r>p$, and the unramified extensions $O_r/O$ of
degree $sr$ containing $O_s$.  Choose
$\eta\in k_r$ generating the entire extension $k_r/k$ and
satisfying $\operatorname{Tr}_{k_r/k}(\eta)=1$.
Such elements exist: the trace-one fibre has size $q^{sr-1}$;
for $s=1$ its non-generators lie in $k$, and for $s=2$ they
lie in the union of the proper maximal subfields of degrees
$r$ and $2$, of total size at most $q^r+q^2$.
For sufficiently large $r$ the trace fibre is larger than these
sets.  Lift $\eta$ to a unit parameter $c\in O_r$.

Form the companion witness over $A_r$ and restrict it to $A$.
On $U=\operatorname{im}h$, choose the original tangent boundary
$\delta_1$ corresponding to the coordinate normalized to one.
The explicit formulas give $\delta_1^2=-\eta I$ on $U$.
This scalar generates the whole field $k_r$ over $k$; thus the
restricted graded module remains simple by the same argument
$U\subset H=U\oplus\beta U$.
All first-order coefficients of $\epsilon,w$ now lie in $k_s$.
The displayed formulas for $\beta^2$ and
$\beta\delta_i+\delta_i\beta$ are still scalars over $k_r$,
so the same $k_r$-linear parity intertwiner works.

Under a generator twist indexed by $a\in\mathbb F_p^\times$,
the distinguished scalar becomes $-a\eta$.
If this twisted simple module were isomorphic to the original
one, $a\eta$ and $\eta$ would be conjugate over $k$.
Their traces would then agree, and the trace-one condition
forces $a=1$.  Distinct chosen $r$ give distinct dimensions.
The Mackey restriction calculation therefore isolates each
coordinate once after induction to $S_p$.
The exact mesh relation survives coefficient restriction and
induction, giving the claimed split countable two-torsion.
The regular cases are positive by the regular-local theorem.
\end{proof}

\section{Free abelian obstructions from scalar factorizations}
\label{sec:odd-scalar-factorization}

Two independent tangent directions whose product is a scalar multiple
of $p^2$ give Tate simple objects with distinct parity shifts.
Their signed multiplicities detect infinite-order classes.

\begin{theorem}\label{thm:odd-scalar-factorization}
Let $O$ be a characteristic-zero DVR with uniformizer an odd prime
$p$, and let $(A,\mathfrak m)$ be a commutative local algebra finite
free over $O$. Assume that $O/pO\to A/\mathfrak m$ is an isomorphism,
and denote this common residue field by $k$. Suppose there are
$x,y\in\mathfrak m$ and $\alpha\in O$ such that
\[
 p,x,y\text{ are linearly independent in }\mathfrak m/\mathfrak m^2,
 \qquad xy=\alpha p^2.
\]
For $G=C_p$ and $S_p$, the generic kernel $K_A(G)$ contains
$\bigoplus_{j\ge1}\Z$ as a direct summand of $K_0\Lat_A(G)$.
The retraction for $S_p$ annihilates the Young span.
The residue field is arbitrary, $\alpha$ may vanish, and
completeness is unnecessary.
\end{theorem}

\noindent\emph{Proof idea.} The scalar relation clears the denominators in an integral cyclotomic
conjugation. The resulting simple graded Tate module is not isomorphic to its
parity shift, so signed multiplicities give integer coordinates. Scalar orbits then separate the normalizer twists.

\begin{proof}
Extend $p,x,y$ to a cotangent basis. The coefficient-quotient
construction of Section~\ref{sec:visible-tate-operators} gives,
on the two-periodic residual Tate module of every lattice, odd
operators $s,\beta_0,\beta_x,\beta_y,\ldots$ satisfying
\[
 s^2=0,\qquad s\beta_0+\beta_0s=1,
 \qquad s\beta_i+\beta_is=0\quad(i\ne0).
\]
Here $\beta_0$ is the $p$-direction and the other boundaries come
from the corresponding dual-number coefficient quotients.
Explicitly, for a generator $g$, put $\delta=g-1$,
$N=1+g+\cdots+g^{p-1}$, and
$D(g)=(N-p)/\delta$, a polynomial. The homotopy has components
$s^0=1$, $s^1=-D(g)$ before passing to Tate homology.
Its square induces zero since $p$ is odd; its coefficient
identities give the displayed anticommutators.

Use the finite-dimensional graded modules over the algebra with
these generators and only these relations. Write $\Pi$ for the
parity shift, negating the action of every odd generator.
All connecting maps anticommute with the operators, by the
coefficient-split block calculation already proved there.
Thus the Grothendieck defect of an admissible sequence is
$[K]+[\Pi K]$. If $S\not\cong\Pi S$, the signed multiplicity
\[
 \psi_S(L)=m_S(H(L))-m_{\Pi S}(H(L))
\]
is consequently integer-valued and additive on the whole exact
lattice category.

We construct the required simple Tate modules by integral matrices.
Let
\[
 W=O[u]/\bigl(\Phi_p(1+u)\bigr),\qquad C=1+u,
\]
in the basis $1,u,\ldots,u^{p-2}$. Let $i:O\to W$ send $1$ to
$u^{p-2}$ and let $h:W\to O$ take the constant coefficient.
Then $hi=0$, while $hu$ and $ui$ are divisible by $p$.
Indeed $hu$ has sole nonzero entry $-p$ in its last position, and
\[
 ui=u^{p-1}=-p-\sum_{j=2}^{p-1}\binom pj u^{j-1}.
\]
Let $T\in\operatorname{GL}_n(O)$ lift multiplication by a nonzero
element $\lambda$ of a finite extension $\ell/k$, where
$\ell=k(\lambda)$ and $n=[\ell:k]$. Tensor $W,i,h,C$ with $O^n$;
the parameter matrices commute with these tensor factors.
In $A[1/p]$ put $b=(x/p)I_n$, $c=(y/p)T$, and
\[
 P=\begin{pmatrix}I&bh\\ci&I\end{pmatrix},\qquad
 P^{-1}=\begin{pmatrix}I&-bh\\-ci&I+cibh\end{pmatrix}.
\]
The inverse follows directly from $hi=0$. Conjugating
$g_0=\operatorname{diag}(I,C)$ gives
\begin{equation}\label{eq:odd-factorization-witness}
 g_T=Pg_0P^{-1}=
 \begin{pmatrix}
 I+pbc&bhu-pbcbh\\
 -cui&C+cuibh
 \end{pmatrix}.
\end{equation}
Every entry belongs to $A$: use $bc=\alpha T$,
$pbcb=\alpha xT$, and the divisibility of $hu,ui$ by $p$.
The corresponding norm matrix is
\[
 N(g_T)=\begin{pmatrix}pI&-pbh\\pci&-pcibh\end{pmatrix}.
\]
As $A\to A[1/p]$ is injective, $g_T^p=I$ already over $A$.
It defines an $A$-free lattice $L_T$ of rank $np$.
After inverting $p$, the coprime factors $Z-1$ and $\Phi_p(Z)$
identify $g_0$ with $n$ regular cyclic representations. Thus
\[
 \xi_T=[L_T]-n[A[C_p]]\in K_A(C_p).
\]

Modulo $\mathfrak m$, the action is $\operatorname{diag}(I,C)$.
Use the trivial vector and $-u^{p-2}$ as the even Tate basis,
and the trivial vector and the augmentation head $1$ as the
odd basis. Each parity is $\ell^2$. The homotopy matrices are
\[
 s^0=\operatorname{diag}(1,0),\qquad
 s^1=\operatorname{diag}(0,1).
\]
Writing $\bar\alpha$ for the residue of $\alpha$, the boundaries are
\[
 \begin{array}{c|ccc}
 &\beta_0&\beta_x&\beta_y\\ \hline
 0\longrightarrow1&
 \operatorname{diag}(\bar\alpha\lambda,1)&E_{12}&\lambda E_{21}\\
 1\longrightarrow0&
 \operatorname{diag}(1,\bar\alpha\lambda)&-E_{12}&-\lambda E_{21}.
 \end{array}
\]
All other first-order operators vanish. These formulas follow by
applying $g_T-I$ and the displayed norm to the stated representatives:
$hu$ has last coefficient $-p$, the augmentation head of $ui/p$
is $-1$, and $hi=0$ removes the extra upper term on the even
augmentation representative. The diagonal terms are respectively
$pbc=p\alpha T$ and $-pcibh$, giving the two $\bar\alpha\lambda$
entries after division by $p$.

Call this graded module $S_\lambda$ over $k$.
The even word $\beta_x\beta_y+\beta_y\beta_x$ acts by
$-\lambda$ on both parities, so its algebra contains the scalar
field $\ell$. The products $s\beta_0$ and $\beta_0s$ give the
two coordinate projections in each parity. The nonzero arrows
$s,\beta_0,\beta_x,\beta_y$ connect all four $\ell$-lines.
Every nonzero graded submodule therefore contains all four,
proving simplicity over $k$.

There is no isomorphism $S_\lambda\cong\Pi S_\mu$ for any
nonzero parameters $\lambda,\mu$. To see this without an
assumption about their scalar fields, regard all matrix entries
as $k$-linear maps. An odd intertwiner anticommuting with $s$
must have components
\[
 F^0=\begin{pmatrix}a&b\\c&0\end{pmatrix},\qquad
 F^1=\begin{pmatrix}0&-b\\-c&d\end{pmatrix}.
\]
Anticommutation with $\beta_x$ then forces $c=0$ and $d=a$.
The resulting $F^0$ is not invertible. This proves the assertion.
All constant lattices have $\beta_x=\beta_y=0$; their composition
factors cannot be $S_\lambda$ or $\Pi S_\lambda$, since the
displayed even word is nonzero on these simples. Hence the
signed detector kills trivial and regular cyclic lattices and
has value $1$ on $\xi_T$.

For the concrete generator twist $g\mapsto g^a$,
$a\in\F_p^\times$, Tate comparison multiplies every
$\beta_i^0$ by $a$, leaves $\beta_i^1$ unchanged, and multiplies
$s^1$ by $a^{-1}$. These identities also follow from
$g^a-1=(1+g+\cdots+g^{a-1})(g-1)$ and $N(g^a)=N(g)$.
Changing the two parity bases by
$J^0=\operatorname{diag}(a,1)$ and $J^1=aI$ gives exactly
$S_{a\lambda}$.

If $k$ is finite, choose extensions of distinct prime degrees
$n_j>p-1$ and nonzero elements $\lambda_j$ of full degree.
If $a\lambda_j$ is Frobenius-conjugate to $\lambda_j$,
the relative norm gives $a^{n_j}=1$, so $a=1$.
Different degrees remain disjoint. If $k$ is infinite, take
$n_j=1$ and scalars in distinct nonzero $\F_p^\times$-orbits.
Thus the signed coordinates $\psi_j$ satisfy the Kronecker
relations on the chosen cyclic witnesses and on their
normalizer twists.

Induce $\xi_j$ to $S_p$. In Mackey restriction, all double
cosets outside the normalizer have trivial intersection with
$C_p$ and contribute zero, since $\xi_j$ has coefficient rank
zero. The normalizer contributes the scalar twists just separated.
Consequently
\[
 \psi_i\bigl(\Res_{C_p}^{S_p}\Ind_{C_p}^{S_p}\xi_j\bigr)
 =\delta_{ij}.
\]
Every Tate module has finite composition length, so the
simultaneous coordinates land in $\bigoplus_j\Z$ on every
lattice. Sending its basis to the cyclic witnesses, or to their
inductions, supplies a section. Each section lies in the generic
kernel. A Young permutation lattice restricts to trivial and
regular cyclic orbit modules, which all coordinates annihilate.
This proves every assertion.
\end{proof}

\begin{example}\label{ex:quartic-free-abelian-order}
For every odd prime $p$, let $\pi^4=p$ and put
$A=\Z_p[\pi^3,\pi^5]$. An integral basis is
$1,x=\pi^3,y=\pi^5,z=\pi^6$; its products satisfy
\[
 x^2=z,\quad xy=p^2,\quad xz=py,\quad
 y^2=pz,\quad yz=p^2x,\quad z^2=p^3.
\]
Thus $A$ is a local quartic order with maximal ideal $(p,x,y)$.
The three displayed generators are independent modulo its square:
their valuations in the DVR $\Z_p[\pi]$ are $4,3,5$, whereas
every element of $\mathfrak m^2$ has valuation at least six.
Its special fibre has Hilbert function $(1,2,1)$ and rank-one
multiplication form. The theorem gives a split countable free
abelian subgroup of its degree-$p$ generic lattice kernel.
The generic algebra is a field by Eisenstein's criterion.
\end{example}

\section{Ramified quadratic presentations of odd quartic rings}
\label{sec:quartic-ramified-reduction}

The ramified quartic case reduces to a quadratic algebra over a
ramified coefficient DVR. The valuation of its constant term then
chooses between the binomial and stable-module detectors.

\begin{proposition}\label{prop:odd-quartic-ramified-reduction}
Let $O$ be a complete DVR of characteristic zero with uniformizer
an odd prime $p$ and finite residue field $k$.
Let $(A,\mathfrak m)$ be local, finite free of rank four over $O$,
with residue field $k$, and suppose
$p\in\mathfrak m^2$ and $C=A/pA$ has Hilbert function $(1,2,1)$.
Then $p\notin\mathfrak m^3$.
After an unramified extension of $O$ of degree at most two,
there is a ramified quadratic DVR $R\subset A$ such that
\[
 R=O[\pi],\quad \pi^2=a_0p\quad(a_0\in O^\times),
 \qquad A=R[t]/(t^2-d),
\]
where either $d=0$ or $v_\pi(d)\ge2$.
If $d=0$ or $v_\pi(d)\ge3$ occurs, the construction can already
be made over the original $O$, without a residue extension.
Consequently Proposition~\ref{prop:odd-deep-quadratic} gives a
whole-group generic obstruction over $A$ itself in both cases.
The case $v_\pi(d)=2$, including its descent forms, is handled
by Proposition~\ref{prop:odd-quartic-node-descent}.
\end{proposition}

\noindent\emph{Proof idea.} The length-four multiplication form first forces a quadratic
coefficient direction. Completing its square gives a ramified quadratic
DVR, after which the remaining constant term separates the node from
the deeper hypersurface cases. The descent assertion records exactly
when a residue extension is necessary.

\begin{proof}
The special-fibre cube is zero, so $\mathfrak m^3\subset pA$.
If $p\in\mathfrak m^3$, equality follows.
Then $\mathfrak m(\mathfrak m^2/p)=A$ as fractional ideals.
A sum $\sum_i a_i b_i=1$ with $a_i\in\mathfrak m$ and
$b_i\in\mathfrak m^2/p$ therefore has a unit term $ab$.
Then $a$ is regular, and for $x\in\mathfrak m$ the element
$bx$ lies in $A$; thus $x=a(bx)/(ab)$.
It follows that $\mathfrak m=(a)$ is principal.  But $p\in\mathfrak m^2$ identifies the cotangent
spaces of $A$ and $C$, of dimension two.  This contradiction
proves $p\notin\mathfrak m^3$.
It also gives
\[
 pA\cap\mathfrak m^3=p\mathfrak m.
\]

The multiplication form on
$V=\mathfrak n/\mathfrak n^2$ is nondegenerate: the degenerate
case is excluded by Lemma~\ref{lem:tangent-socle-regularity-reduction}.
After at most a quadratic extension of the finite field, choose
its two isotropic lines and lifts $x,y$ of generators.
They generate $\mathfrak m$, and
$x^2=pa$, $y^2=pb$ for some $a,b\in A$.
Since $p\in(x^2,xy,y^2)$, write
\[
 p=p(ra+sb)+cxy.
\]
The image of $xy$ spans $\mathfrak n^2$; reduction modulo $p$
therefore forces $c\in\mathfrak m$.
If both $a,b$ were in $\mathfrak m$, the equality would force
$p\in\mathfrak m^3$, which has just been excluded.
Interchange $x,y$ so that $a$ is a unit.

Choose a constant lift $a_0\in O^\times$ of the residue of $a$.
The unit $a/a_0$ lies in $1+\mathfrak m$, so completeness and
invertibility of two give a square root $s\in1+\mathfrak m$.
Set $\pi=x/s$; then $\pi^2=a_0p$.
The resulting map from the Eisenstein quadratic DVR
$O[\pi]/(\pi^2-a_0p)$ into $A$ is injective: a nonzero ideal
of this DVR contains a power of $p$, whereas $A$ is $p$-torsion-free.
Its uniformizer $\pi$ is regular on $A$.
Thus $A$ is torsion-free and finite over $R$, hence free of rank two.

The chosen $y$ gives an $R$-basis $1,y$.
Indeed $A/\pi A$ is a local algebra of length two with maximal
ideal generated by the image of $y$, and that image cannot vanish
without making $\mathfrak m$ principal.
Write $b=b_0+b_1y$ in that basis.  Then
\[
 y^2-pb_1y-pb_0=0.
\]
Centering the trace by $t=y-pb_1/2$ gives $t^2=d\in R$.
This change preserves the second isotropic tangent line, since
its correction is in $pR\subset\mathfrak m^2$.
If $d\ne0$ has valuation one, the quadratic is Eisenstein and
$A$ is a DVR, contradicting its two-dimensional cotangent space.
Hence $d=0$ or $v_\pi(d)\ge2$.

To descend the cases of valuation at least three, assign to an
isotropic tangent line the property that $\epsilon^2/p$ is a unit.
This property is well-defined independently of its lift:
two lifts differ by $\mathfrak m^2$, so their square difference
lies in $pA\cap\mathfrak m^3=p\mathfrak m$.
It is preserved by the residue-field Galois group.
In the presentation just obtained, the $\pi$ line has this property;
the $t$ line has it if and only if $v_\pi(d)=2$.
Thus for $d=0$ or valuation at least three, precisely one of the
two isotropic lines has the property.  It is Galois-invariant and
therefore defined over $k$.  A nondegenerate binary form with one
rational isotropic line has both lines rational.
The entire construction can therefore be repeated over $O$ itself.
The resulting DVR has $v_\pi(p)=2$, so both $d=0$ and
$v_\pi(d)\ge3$ meet the hypotheses of
Proposition~\ref{prop:odd-deep-quadratic} directly over $R$.
No even-degree transfer is involved.
\end{proof}

\section{The odd deep quadratic case}\label{sec:odd-deep-quadratic}

Here lattices are finite free over their coefficient ring, and admissible
sequences split over that ring.  The Young span in degree \(p\) is the
subgroup generated by \(A[S_p/S_\lambda]\), for partitions \(\lambda\)
of \(p\).  We write
\[
 D_{\mathrm{sg}}(C)
   =D^b(\operatorname{coh}C)/\operatorname{Perf}(C)
\]
for the singularity category, and use \(\mathrm{ic}\) for idempotent
completion.

\begin{proposition}\label{prop:odd-deep-quadratic}
Let \(R\) be a complete characteristic-zero DVR with uniformizer \(\pi\),
finite residue field of odd characteristic \(p\), and \(v_\pi(p)=2\).
Suppose that \(d=0\) or \(v_\pi(d)\ge3\), and put
\[
 A=R[t]/(t^2-d).
\]
There is a class \(\xi\in K_0(\Lat_A(S_p))\) which vanishes after
inverting \(\pi\) and has exact order two both in this group and
modulo its whole Young span.  In fact a homomorphism defined on the
entire exact lattice Grothendieck group annihilates that span and
has nonzero value on \(\xi\).
\end{proposition}

We first give the support construction used to define this homomorphism.

\begin{lemma}\label{lem:odd-deep-disc}
Let \(S_0\) be a complete Noetherian local hypersurface and
\(B_0=S_0[[w]]\).  Let \(\mathcal T_w\subset D_{\mathrm{sg}}(B_0)\)
consist of objects perfect after inverting \(w\).  There is a triangle
functor
\[
 \mathcal E:\mathcal T_w^{\mathrm{ic}}
                  \longrightarrow D_{\mathrm{sg}}(S_0)^{\mathrm{ic}}
\]
which sends an \(S_0\)-module \(N\), considered as a \(B_0\)-module
annihilated by \(w\), to that same module \(N\).
\end{lemma}

\noindent\emph{Proof idea.} Orlov's supported factorization lemmas identify the quotient before
completion, and a Koszul construction makes it dense in the supported
singularity subcategory. Restriction of scalars then descends because
supported perfect complexes remain perfect over the base.

\begin{proof}
Consider the supported quotient
\[
 \mathcal C_w=
 D^b_{V(w)}(\operatorname{coh}B_0)/
                         \operatorname{Perf}_{V(w)}(B_0).
\]
Its natural functor to \(D_{\mathrm{sg}}(B_0)\) is fully faithful.
Indeed, a bounded coherent complex with supported cohomology has a
bounded model of coherent \(w\)-power-torsion modules; choose \(N\)
such that \(w^N\) kills all its terms.  A morphism from a bounded
finite-projective complex \(P^\bullet\) to this model is represented
by a chain map and factors through \(P^\bullet/w^NP^\bullet\).
Since \(w\) is regular on \(B_0\), this last complex is represented
by \(P^\bullet\) tensored with the two-term Koszul complex on \(w^N\).
It is perfect and supported.  This verifies the Verdier-quotient
factorization criterion.  The supported model and criterion used
here are \cite[Lemmas 2.1, 2.5, and 2.6, preprint pp.~3--5]{Orlov2011}.

The image is dense in \(\mathcal T_w\).  The usual local-hypersurface
description represents each object, up to shift, by a finite maximal
Cohen--Macaulay module \(L\), with morphisms given by stable module
maps \cite[equation (1.1), p.~2, and Appendix B]{BurkeWalker2012}.
The stable endomorphism module
\[
 \underline{\operatorname{End}}_{B_0}(L)
 =\operatorname{End}_{B_0}(L)/
   \operatorname{im}\bigl(\operatorname{Hom}_{B_0}(L,B_0)
                                      \otimes_{B_0}L\bigr)
\]
is finite and commutes with localization.  If \(L\) is perfect after
inverting \(w\), its stable identity becomes zero there, so
\(w^N\operatorname{id}_L=0\) stably for some \(N\).
The cone of \(w^N:L\to L\) has supported cohomology and becomes
\(L\oplus L[1]\) in the singularity category.  Hence every object of
\(\mathcal T_w\) is a direct summand of one in the image, and
\(\mathcal C_w^{\mathrm{ic}}\simeq\mathcal T_w^{\mathrm{ic}}\).

Restriction of scalars sends a coherent \(w\)-power-torsion module to
a finite \(S_0\)-module.  It therefore gives a triangle functor from
the supported bounded coherent category to
\(D^b(\operatorname{coh}S_0)\).  A supported perfect \(B_0\)-complex
has finite flat amplitude over \(S_0\), since \(B_0\) is \(S_0\)-flat;
its restricted cohomology is bounded and finite.  It is consequently
perfect over the Noetherian ring \(S_0\).  Thus restriction descends
to \(\mathcal C_w\to D_{\mathrm{sg}}(S_0)\).  Extend to idempotent
completions and use the preceding equivalence.  On modules killed
by \(w\), the resulting functor is the asserted restriction of scalars.
\end{proof}

\noindent\emph{Proof idea.} The strategy in Section~\ref{sec:proof-overview} separates the order-two
relation from its detection. A finite polynomial construction gives the
relation; Burke--Walker identifies the parameter pencil, and the
supported restriction above preserves the nonprincipal divisor class.
The final parameter choice isolates one normalizer conjugate after descent.

\begin{proof}[Proof of Proposition~\ref{prop:odd-deep-quadratic}]
Put \(P=C_p=\langle\sigma\rangle\), \(X=\sigma-1\), and
\(g(X)=(1+X)^p-1\).  We choose a finite unramified extension \(R'/R\)
and elements \(q\in\pi R'\), \(c\in R'^\times\) with \(g(q)=cd\).
For \(d=0\), take \(R'=R\), \(q=0\), \(c=1\).
For \(d\ne0\), write \(\nu=v_\pi(d)\), \(h=\nu-2\).  Then
\(h\ge1\) and \(ph\ge\nu\), so
\[
 P_0(U)=\frac{g(\pi^hU)}d\in R[U].
\]
Its linear coefficient \(p\pi^h/d\) is a unit.  For \(2\le a<p\)
the coefficient of \(U^a\) has valuation \((a-1)h\ge1\), and the
coefficient of \(U^p\) has valuation \(ph-\nu\ge0\).  Consequently
\(\overline{P_0}=uU\) or \(uU+vU^p\), with \(u\ne0\).
Choose a prime \(r>p\), the unramified extension \(R'/R\) of degree
\(r\), and a lift \(\vartheta\) of a generator of its residue
extension \(k'/k\).  Set
\[
 q=\pi^h\vartheta,\qquad c=P_0(\vartheta).
\]
The element \(\bar c\) is nonzero and generates \(k'/k\): otherwise,
since \(r\) is prime, \(\bar c\in k\), giving a polynomial of degree
at most \(p<r\) over \(k\) satisfied by \(\bar\vartheta\).
Moreover
\begin{equation}\label{eq:odd-deep-orbit}
 a\bar c=\gamma(\bar c),\quad
 a\in\mathbb F_p^\times,\quad\gamma\in\operatorname{Gal}(k'/k)
 \quad\Longrightarrow\quad a=1,\ \gamma=1.
\end{equation}
Taking the norm gives \(a^r=1\); since \((r,p-1)=1\), this implies
\(a=1\), and the generator property then gives \(\gamma=1\).

\paragraph{An explicit order-two relation.}
Let \(A'=R'[t]/(t^2-d)\), \(F=t^2-d\), and
\(h_q(X)=(g(X)-g(q))/(X-q)\).  For \(i=0,1,2\), let \(M_i\)
be the cokernel over \(A'[X]\) of
\[
 \Phi_i=\begin{pmatrix}X-q&t^i\\-ct^{2-i}&h_q(X)\end{pmatrix}.
\]
Its relations on generators \(e,f\) are
\((X-q)e=ct^{2-i}f\) and \(t^ie+h_q(X)f=0\).
They give a free \(A'\)-basis
\[
 e,\ f,\ Xf,\ldots,X^{p-2}f:
\]
the first prescribes \(Xe\), and the second prescribes
\(X^{p-1}f\), since \(h_q\) is monic of degree \(p-1\).
Conversely these prescriptions define an \(X\)-operator on the
displayed free module satisfying both relations; the two resulting
maps between it and the cokernel are inverse.
As \(\det\Phi_i=g+cF=g\) over \(A'\), the adjugate gives
\(g(X)M_i=0\), defining the \(P\)-action.  Eliminating \(e\) for
\(i=0\) and \(f\) for \(i=2\) gives
\(M_0\simeq M_2\simeq A'[P]\).

The adjacent maps
\(\alpha_i=\operatorname{diag}(t,I_{p-1}):M_i\to M_{i+1}\) and
\(\beta_i=\operatorname{diag}(1,tI_{p-1}):M_{i+1}\to M_i\)
are equivariant by substitution in the two relations.  They give
\[
 0\longrightarrow M_1
 \xrightarrow{(\beta_0,\alpha_1)}M_0\oplus M_2
 \xrightarrow{(\alpha_0,-\beta_1)}M_1\longrightarrow0.
\]
In coordinates \((r,v)\) for the first basis vector and the others,
the maps are
\[
 (r,v)\longmapsto((r,tv),(tr,v)),\qquad
 ((r_0,v_0),(r_2,v_2))\longmapsto(tr_0-r_2,v_0-tv_2).
\]
The kernel and image agree.  A coefficient right inverse to the
second map is \((r,v)\mapsto((0,v),(-r,0))\), and a left inverse
to the first is \(((r_0,v_0),(r_2,v_2))\mapsto(r_0,v_2)\).
Thus, for \(x=[M_1]-[A'[P]]\), one has \(2x=0\).
This class is generically zero.  If \(d\ne0\), then \(t\) is
invertible after inverting \(\pi\), and eliminating \(e\) gives an
actual regular cyclic module.  If \(d=0\), reduction modulo \(t\)
over \(K'=\operatorname{Frac}(R')\) is
\(K'[X]/(X)\oplus K'[X]/(h_0)\simeq K'[P]\), since \(h_0(0)=p\)
is a unit.  A lift of a cyclic generator gives a map from
\((K'[t]/t^2)[P]\) to \(M_1[1/\pi]\) which is an isomorphism
modulo \(t\); its determinant is a unit, so it is an isomorphism.

\paragraph{A divisor class that survives idempotent completion.}
Set
\[
 S=S_c=R'[[X,t]]/(g(X)+cF),\qquad I=(X-q,t)\subset S.
\]
This is a normal two-dimensional local domain.  Indeed, over
\(R'[[X]]_{(X-q)}\) its monic quadratic equation in \(t\) is
Eisenstein: the constant term is
\((X-q)h_q(X)/c\), and \(h_q(q)=g'(q)\ne0\).
As \(S\) is free over \(R'[[X]]\) on \(1,t\), it is a domain.
Its special fibre \(k'[[X,t]]/(X^p+\bar c t^2)\) is a domain:
a root in an algebraic closure of \(k'((X))\) has \(X\)-valuation
\(p/2\), so there is no linear factor.  The hypersurface satisfies
\(S_2\).  Its unique height-one prime over \(\pi\) is the principal
prime \((\pi)\), and away from \(\pi\) the derivative
\(g'(X)=p(1+X)^{p-1}\) is a unit.  Its height-one localizations are
therefore regular, proving normality.

With \(B=R'[[X-q]]\), one has \(I=B(X-q)\oplus Bt\).
Thus \(I\) has depth two and is a rank-one reflexive ideal.
Its generators are minimal: reduction modulo \((\pi,X-q)\)
detects \(t\) in \(k'[[t]]/(t^2)\), and reduction modulo
\((\pi,t,(X-q)^2)\) detects \(X-q\) in \(k'[X-q]/(X-q)^2\).
Equivalently their classes are independent in \(I/\mathfrak m_S I\).
The only height-one prime containing \(X-q\) is
\(\mathfrak p=(X-q,t)\).  There \(h_q\) is a unit, \(t\) is a
uniformizer, and \(X-q=-ct^2/h_q\).  Hence
\[
 \operatorname{div}(X-q)=2\mathfrak p.
\]
The divisor class of \(I\) has exact order two: twice it is
principal, whereas \(I\) itself is reflexive and nonprincipal.
These normality and reflexivity criteria and the ideal-class
correspondence are \cite[Tags 031S, 0AVB, and 0EBM]{Stacks}.

The first divisor class gives an additive map
\(c_1:G_0(S)\to\operatorname{Cl}(S)\), defined by determinants
of torsion-free lattices and torsion lengths at the height-one
DVRs.  Additivity follows by localizing an exact sequence at those
DVRs; a change of generic basis changes the divisor by a principal
one.  It sends \(I\) to its ideal class and free modules to zero.
Since \(S\) is local, it kills perfect complexes and descends to
\(K_0D_{\mathrm{sg}}(S)\).  The inclusion into the idempotent
completion is injective on \(K_0\), by the dense-subcategory theorem
\cite[Corollary 2.3, p.~6]{Thomason1997}.  Consequently
\begin{equation}\label{eq:odd-deep-nonzero}
 [I]\ne0\quad\hbox{in }K_0(D_{\mathrm{sg}}(S)^{\mathrm{ic}}).
\end{equation}
This uses injectivity on the existing class, and does not require
extending \(c_1\) to new idempotent objects.

\paragraph{The detector on every lattice.}
Let \(Q=R'[[t,X]]\) and \(C=Q/(F,g)=A'[P]\).
The sequence \(F,g\) is regular: \(F\) is monic, \(A'\) is
\(R'\)-free, and the lowest nonzero \(X\)-coefficient \(p\) of
\(g\) is regular on \(A'\).  Distinguished-polynomial division
gives the displayed identification with the group ring.
Form
\[
 Y=\operatorname{Proj}Q[T_F,T_g]/(FT_F+gT_g),
 \qquad
 \beta:\mathbb P^1_C\hookrightarrow Y,\quad
 \varpi:\mathbb P^1_C\to\operatorname{Spec}C.
\]
The generic-hypersurface equivalence and its inverse are
\begin{equation}\label{eq:odd-deep-equivalence}
 \mathcal F=\beta_*\varpi^*:D_{\mathrm{sg}}(C)
       \ \simeq\ D_{\mathrm{sg}}(Y),\qquad
 \mathcal G=R\varpi_*\beta^\flat,\quad
 \beta^\flat=L\beta^*(-1)[-1].
\end{equation}
Here the precise input is \cite[Theorem 2.10, p.~8; the paragraph
after Corollary 2.11, p.~9; and the formula preceding (4.3),
p.~19]{BurkeWalker2012}.  Its hypotheses are a regular Noetherian
ambient ring of finite dimension and a regular sequence; no
equicharacteristic hypothesis is imposed.

For every coefficient-free \(P\)-lattice \(M\), the twisted cyclic
resolution has free \(C\)-terms \(C\otimes_{A'}M\), and gives
\[
 \operatorname{Ext}^j_C(M,M)
   =H^j(P,\operatorname{End}_{A'}M),\qquad j>0.
\]
These groups are two-periodic, killed by \(p\), and of bounded finite
\(R'\)-length.  Their even and odd tails are finite graded modules
over \(C[\chi_F,\chi_g]\)
\cite[Remark 3.19, p.~17]{BurkeWalker2012}.
After omitting finitely many degrees, they are modules over
the Artinian coefficient ring \(C/pC\).
Reduction modulo its radical gives finite graded
\(k'[\chi_F,\chi_g]\)-modules with bounded Hilbert function.
Their projective support is therefore zero-dimensional and finite;
the nilpotent radical does not change underlying support.
The stable-Ext comparison identifies this with the nonperfect
support of \(\mathcal F(M)\) in \(\mathbb P^1_{k'}\)
\cite[Corollaries 3.18 and 3.20, pp.~17--18; end of Section 8.1,
pp.~33--34]{BurkeWalker2012}.
Indeed the stable self-End stalk detects exactly whether its
identity is zero in the local singularity category.

On the chart \(T_g=1\), set \(z=T_F/T_g\).  Completion at
\((\pi,t,X,z-c)\), with \(w=z-c\), gives
\[
 R'[[X,t,w]]/(g(X)+(c+w)(t^2-d)).
\]
It is isomorphic to \(S_c[[w]]\), by a change that is the identity
at \(w=0\).  For \(d=0\), take \(X'=X\), \(t'=b(w)t\), where
\(b^2=(c+w)/c\), \(b(0)=1\).  For \(d\ne0\), put
\[
 \lambda(w)=\frac{1+cd}{1+(c+w)d}.
\]
The unit linear coefficient of \(P_0\) gives a unique formal
solution \(U\in wR'[[w]]\) to
\[
 P_0(U)=\frac{\lambda-1}{d}
       =-\frac{w}{1+(c+w)d}.
\]
Then \(a=1+\pi^hU\) satisfies \(a^p=\lambda\).
As \(2\) is a unit, there is \(b\in1+wR'[[w]]\) with
\(b^2=\lambda(c+w)/c\).  The invertible substitutions
\(X'=a(1+X)-1\), \(t'=bt\) satisfy
\[
 g(X')+c(t'^2-d)
     =\lambda\bigl(g(X)+(c+w)(t^2-d)\bigr).
\]

The completed image of every \(M\) is perfect off its closed point:
its original nonperfect support was finite, and perfection is
preserved under flat completion.  In particular it is perfect
after inverting \(w\).  Completion, this coordinate change, and
Lemma~\ref{lem:odd-deep-disc} therefore define a homomorphism
\[
 \rho_c:K_0(\Lat_{A'}(P))
                \longrightarrow K_0(D_{\mathrm{sg}}(S_c)^{\mathrm{ic}}).
\]
It is defined on the whole exact category.  In fact
\(\varpi^*\) and \(\beta_*\) are exact, and all subsequent functors
are triangle functors, so every admissible exact sequence gives
an additive relation.

\paragraph{Its value and support on the explicit lattice.}
Over \(S_c\), the row \((ct,X-q)\) identifies
\(\operatorname{coker}\Phi_1\) with \(I\).
Here is the kernel check.  In \(Q\), multiplication of this row
by the two columns gives \(0\) and \(g+cF\).  Lift a relation to
\(Q\) and subtract an appropriate multiple of the second column.
The remaining relation on the regular sequence \(ct,X-q\) is
a multiple of \((X-q,-ct)\), the first column.  This proves the
full presentation.  Moreover \(F=-g/c\ne0\) in the domain \(S_c\),
so \(F\) is regular on \(I\), and \(I/FI=M_1\).

The section \(i_c:\operatorname{Spec}S_c\hookrightarrow Y\)
given by \(T_F=cT_g\) is globally closed and lies in the chosen
chart.  There \(\beta\) is cut out by \(F\).
Formula~\eqref{eq:odd-deep-equivalence} consequently gives
\[
 \mathcal G(i_{c*}I)\simeq M_1[-1],\qquad
 \mathcal F(M_1)\simeq i_{c*}I[1].
\]
There is no higher Tor because \(F\) is regular on \(I\);
\(\mathcal O(-1)\) is trivial on the section, and \(\varpi\)
restricts to an isomorphism on its intersection with
\(\mathbb P^1_C\).  The finite nonperfect support of
\(\mathcal F(M_1)\) is thus contained in the single residual
point \(z=\bar c\).  After completion the displayed object is
\(I[1]\), annihilated by \(w\); the supported restriction of
scalars gives
\begin{equation}\label{eq:odd-deep-values}
 \rho_c([M_1])=-[I],\qquad \rho_c([A'[P]])=0.
\end{equation}
The regular module is already zero in \(D_{\mathrm{sg}}(C)\).
The trivial lattice \(A'=C/(X)\) also has value zero:
near the selected point \(z\) is a unit, so its image is
\(\mathcal O_Y/(F,X)=\mathcal O_Y/(X)\).
The element \(X\) is regular there, since reduction of the
ambient equation modulo \(X\) is the nonzero regular element
\(z(t^2-d)\).  Thus this quotient has a length-one free
resolution.  The functor in Lemma~\ref{lem:odd-deep-disc} retains
the class \(I[1]\); derived pullback to \(w=0\) would instead
produce the cancelling pair \(I[1]\oplus I[2]\).

\paragraph{Coefficient restriction and the normalizer.}
For \(a\in\{1,\ldots,p-1\}\), let
\(\alpha_a(\sigma)=\sigma^a\), and put
\[
 \varphi_a(X)=(1+X)^a-1,\qquad
 U_a(X)=\sum_{j=0}^{a-1}(1+X)^{pj}.
\]
Then \(g(\varphi_a(X))=U_a(X)g(X)\), and \(U_a\) is a unit
with residue \(a\).  The automorphism of the hypersurface chart
\((X,z)\mapsto(\varphi_a(X),U_a(X)z)\) multiplies its equation
by \(U_a\) and respects \(\beta,\varpi\).
Naturality therefore sends support under the pullback
\(\alpha_a^*\) from \(z=\bar c\) to \(z=a^{-1}\bar c\).

For \(d=0\), set \(\eta=x\) and \(D=\rho_1\).
For \(d\ne0\), set
\[
 \eta=\operatorname{Res}_{A'/A}x,\qquad
 D=\rho_c\circ(A'\otimes_A-).
\]
These coefficient functors are exact on lattices.  After extending
back to \(A'\), restriction splits into the unramified Galois
conjugates, because \(R'\otimes_RR'\simeq\prod_\gamma R'\).
The conjugate witness has support at \(\gamma(\bar c)\).
A term twisted by \(\alpha_a^*\) can survive the selected
completion only if \(a^{-1}\gamma(\bar c)=\bar c\).
By \eqref{eq:odd-deep-orbit}, exactly the identity conjugate and
the identity twist survive.  For \(d=0\), the points \(a^{-1}\)
are already distinct.  In either case,
\[
 D(\alpha_a^*\eta)=
 \begin{cases}-[I],&a=1,\\0,&a\ne1.\end{cases}
\]
Also \(2\eta=0\), its virtual coefficient rank is zero, and it
is generically zero.

Finally set
\[
 \xi=\operatorname{Ind}_P^{S_p}\eta,\qquad
 \Theta=D\circ\operatorname{Res}_P^{S_p}.
\]
In Mackey's formula, double cosets outside the normalizer have
trivial intersection with \(P\), and their terms vanish because
\(\eta\) has virtual coefficient rank zero.  The normalizer
quotient is \(\mathbb F_p^\times\), and gives each twist once.
Consequently
\[
 \Theta(\xi)=\sum_{a\in\mathbb F_p^\times}
                         D(\alpha_a^*\eta)=-[I]\ne0.
\]
Induction preserves \(2\eta=0\) and generic vanishing.
For the Young subgroup of type \((p)\), restriction gives the
trivial cyclic lattice, which \(D\) kills.  For every other
partition of \(p\), the Young subgroup has order prime to \(p\);
its coset set is free under \(P\), so restriction gives a sum
of regular cyclic lattices, also killed by \(D\).
Thus \(\Theta\) annihilates the entire Young span and detects
\(\xi\).  Together with \(2\xi=0\), this proves all assertions.
\end{proof}

\section{A stable-category detector for ramified nodes}

\label{sec:ramified-nodes-stable}
The invariant below uses stable cyclic modules to measure the lengths
of their nonprojective Jordan blocks modulo $p$. This supplies a
generic-kernel obstruction for the shallow ramified node.

\begin{theorem}\label{thm:ramified-quadratic-node}
Let $R$ be a complete DVR of characteristic zero and odd residue
characteristic $p$, with finite residue field $k$ and
$v_\pi(p)\ge2$.  Let $u\in R^\times$ and
\[
 A=R[t]/(t^2-\pi^2u).
\]
Then the degree-$p$ generic kernel has a direct summand isomorphic
to $\bigoplus_{j\ge1}\mathbb Z/p$.
There is a whole-group retraction annihilating every Young
permutation class.  This includes both the split and the nonsplit
quadratic nodes.
\end{theorem}

\subsection{The stable-operator lemma}

Fix a generator of $P=C_p$, put $B=k[P]=k[X]/X^p$, and write
$\mathcal S=\operatorname{stmod}(B)$ for the stable category of
finite-dimensional modules.  It is idempotent complete.
Write $J_i=k[X]/X^i$ for the Jordan block of length $i$,
where $0\le i\le p$, $J_0=0$ and $J_p=B$ is projective.
After a residue-field extension the same notation denotes
$k'[X]/X^i$.
Fix the hypersurface periodicity isomorphism
$\kappa:1\simeq[2]$ coming from the exact bimodule sequence
\[
 0\longrightarrow B\xrightarrow{\iota} B\otimes_kB
 \xrightarrow{X\otimes1-1\otimes X}B\otimes_kB
 \xrightarrow{\mu}B\longrightarrow0,
 \qquad
 \iota(1)=\sum_{j=0}^{p-1}X^j\otimes X^{p-1-j}.
\]
It is exact by the elementary kernel calculation in
$k[X,Y]/(X^p,Y^p)$, and it splits as a sequence of right
$B$-modules.  Tensoring with any left module therefore gives
a natural two-periodic stable resolution, with projective middle
terms.  On $J_i$ this is the usual period given by alternating
$X^i$ and $X^{p-i}$, with their product normalized to $X^p$.
For an explicit comparison on $J_i$ with basis $e_j=X^je$
($0\le j<i$), map degree zero of the bimodule-tensored resolution
to the minimal resolution by $1\otimes e_j\mapsto X^j$.
In degree one send $1\otimes e_{i-1}$ to one and every other
$1\otimes e_j$ to zero.
The differential comparison is immediate, and applying this
degree-one map to $\iota(e_j)$ gives $X^{p-i+j}$.
This is the usual inclusion of $J_i$ as the second syzygy,
with normalization factor exactly one.
The function
\[
 \ell(V)=\dim_k(V)\pmod p
\]
is well-defined on stable isomorphism classes and additive on
triangles.  Projective $B$-modules have dimension divisible by $p$,
and every stable triangle is induced, up to isomorphism, by a short
exact sequence.  Thus $\ell$ is a homomorphism on $K_0\mathcal S$.

For an $A$-free lattice $L$, write $V=L/(\pi,t)L$.
The two coefficient quotients $A/(t,\pi^2)$ and $A/\pi A$
are the two dual-number rings over $k$.  Their coefficient sequences
give Yoneda maps
\[
 \beta,\delta:V\longrightarrow V[1]
\]
in $\mathcal S$.  Here $\beta$ belongs to the $\pi$ direction
and $\delta$ to the $t$ direction.
The assumption $v_\pi(p)\ge2$ is essential: the joint quotient is
\[
 A/\pi^2A\cong k[\pi,t]/(\pi^2,t^2).
\]
The finite residue field embeds in this quotient through the
unramified coefficient DVR modulo $p$.

The boundary maps are natural and anticommute with connecting maps
of reduced admissible lattice sequences.  They also satisfy
\[
 \beta\delta+\delta\beta=0
 \quad\text{in stable morphisms.}
\]
This last assertion is an identity of Yoneda operations, not merely
an identity on Tate cohomology.  To verify it, lift a complete free
cyclic resolution through the joint coefficient quotient and write
its differential as
$d_0+\pi d_\pi+t d_t+\pi t d_{\pi t}$.
The coefficient of $\pi t$ in its square is
\[
 d_\pi d_t+d_t d_\pi+d_0d_{\pi t}+d_{\pi t}d_0=0.
\]
It is the chain homotopy asserting the displayed relation.
The same upper-triangular calculation on an admissible exact triple
proves anticommutation with its connecting morphism.
One can equivalently form the two-by-two diagram of the coefficient
extensions of a module free over the joint dual-number ring.

Normalize $z=\kappa^{-1}\delta^2$ as an even stable endomorphism.
Take a nonzero primary Fitting summand for $z$, so that $\delta$
is invertible there.  The anticommutation identity implies that
$\beta$ preserves this summand, and that
\[
 C=\delta^{-1}\beta
\]
is an even endomorphism commuting with $z$.
Both even operators commute with every map in the exact triangle
of an admissible sequence, including its connecting morphism.
For scalars $\lambda\ne0$ and $r$ in the residue field, one may
therefore first take the $z=\lambda$ primary summand, and then the
$C=r$ primary summand, obtaining a triangle summand functor on the
image of the lattice category.

Here is the precise Fitting justification.  Stable endomorphism
spaces are finite-dimensional over $k$, so each endomorphism satisfies
a polynomial.  On the three terms of a triangle choose one common
annihilating polynomial.  Bezout polynomials for its coprime primary
factors give commuting idempotents on the entire triangle.
Idempotent completeness splits it into direct-summand triangles
\cite[Lemma~1.6 and proof~1.7, pp.~821--822]{BalmerSchlichting2001}.
Perform this procedure twice, using the commutation of $C$ and $z$.
Applying $\ell$ gives an invariant
\[
 \mu_{\lambda,r}(L)\in\mathbb Z/p
\]
additive on all admissible lattice sequences.
On any lattice extended from $R$, $\delta=0$, so every such
invariant vanishes.  In particular it vanishes on the constant
cyclic lattices needed for Young detection.

\subsection{The integral family and its exact mesh}

Pass to a finite unramified extension $R'/R$ containing a square
root $r_0$ of $u$.  Such an extension has degree at most two.
Choose the unit parameter $c$ in the unramified coefficient DVR
inside $R'$, so it has no $\pi$-linear term modulo $\pi^2$.
Set
\[
 s_c(X)^2=u-\frac{g(X)-X^p}{c\pi^2},\qquad
 s_c(0)=r_0,\qquad g(X)=(1+X)^p-1.
\]
The right side belongs to $R'[X]$ because $p\in\pi^2R$.
There is a unique root $s_c(X)\in R'[[X]]$ with this constant
term, by recursion using the unit $2r_0$.
It can be evaluated in $\Lambda=R'[P]$, where $X$ is topologically
nilpotent.  For $0\le i\le p$ put
\[
 D_i=\begin{pmatrix}
 \pi s_c(X)&X^i\\
 -X^{p-i}/c&-\pi s_c(X)
 \end{pmatrix}.
\]
On $E_i=\Lambda^2$, let $P$ act by its regular $\Lambda$ action
and let $t$ act by $D_i$.
The identity
\[
 D_i^2=\pi^2u-g(X)/c=\pi^2u\quad\text{in }\Lambda
\]
defines an $A'=A\otimes_RR'$ action.
Modulo $(\pi,t)$ its quotient is
\[
 V_i=J_i\oplus J_{p-i},\qquad J_a=k'[X]/X^a,
\]
of dimension $p$, with $J_0=0$ and $J_p$ projective.
Nakayama gives a surjection $(A')^p\to E_i$.
Both modules are $R'$-free of rank $2p$, so this is an isomorphism.

The matrices $\operatorname{diag}(X,1)$ and
$\operatorname{diag}(1,X)$ intertwine adjacent $D_i$ in the
two directions.  Their usual mesh is split over $\Lambda$:
coordinatewise it has the identity entries in the pairs $(1,X)$
and $(X,1)$.
It is an exact sequence of $A'[P]$-modules, and its quotient is
$A'$-free, so it is also coefficient-split.
The endpoint matrices have a unit off-diagonal entry, making
$E_0$ and $E_p$ free rank one over $A'[P]$.
Thus, for $x_i=[E_i]-[A'[P]]$,
\[
 x_i=i x_1,\qquad px_1=0.
\]
The generic module is regular: on each generic factor of
$\Lambda$, the $t$-operator has characteristic polynomial
$T^2-\pi^2u$, with each root once after splitting, so it gives
rank one over the corresponding generic factor of $A'[P]$.
Therefore every $x_i$ is generically zero.

\subsection{Exact stable-operator calculation}

Write $\eta=\bar c$ and $s(X)=\bar s_c(X)$.
Modulo $\pi$, the $t$-operator is
\[
 \bar D_i=\begin{pmatrix}0&X^i\\-X^{p-i}/\eta&0\end{pmatrix}
 \quad\text{on }B'^2,\qquad B'=k'[X]/X^p.
\]
Its kernel equals its image and its cokernel is
$V_i=J_i e_1\oplus J_{p-i}e_2$.
The coefficient $t$-extension has projective middle term $B'^2$.
The corresponding stable map $\Omega V_i\to V_i$ sends
\[
 X^i e_1\longmapsto e_2,
 \qquad X^{p-i}e_2\longmapsto-\eta e_1.
\]
Composing twice, with the standard periodic generators of
$\Omega^2V_i$, gives exactly
\[
 z=\kappa^{-1}\delta^2=-\eta I.
\]
This fixes the periodicity convention, rather than inferring the
scalar only from its action on Tate cohomology.

Modulo $\pi^2$, the $t$-matrix is
$\bar D_i+\pi S$, where
\[
 S=\operatorname{diag}(s(X),-s(X)).
\]
The $\pi$-extension is the cokernel of this matrix.
Lifting a relation $\bar D_iv$ gives $\bar D_iv=-\pi Sv$, so its connecting
map sends $\bar D_iv$ to $-Sv$ modulo $\operatorname{im}\bar D_i$.
Since $\bar D_iS=-S\bar D_i$, this is precisely $\beta=\delta S$ as a
stable Yoneda map.  Hence
\[
 C=\delta^{-1}\beta=S\quad\text{on }V_i.
\]
The two primary eigenvalues of $C$ are $\bar r_0$ and
$-\bar r_0$, which are distinct because $p$ is odd.
The $+\bar r_0$ primary summand is $J_i$, since $s(X)-\bar r_0$
is nilpotent; the negative one is $J_{p-i}$.
Consequently
\[
 \mu_{-\eta,\bar r_0}(E_i)=i\pmod p.
\]
In particular the exact mesh class $x_1$ has exact order $p$.

\subsection{Parameters, nonsplit descent, and symmetric groups}

Let $s\in\{1,2\}$ be the degree needed to adjoin a residue square
root of $u$.  Take distinct sufficiently large primes $r_j>p$
and unramified extensions $R_j/R$ of degree $d_j=sr_j$ containing
that root.  Choose $\eta_j$ to be a generator of the multiplicative
group of the residue field $k_j$, and let $c_j$ be a lift in the
unramified coefficient subring.  These parameters have full degree
over $k$ and have free scalar-conjugacy orbits.
Indeed if $a\eta_j=\eta_j^{q^b}$ with $a\in k^\times$ and
$0<b<d_j$, then
$q^{d_j}-1$ divides $(q-1)(q^b-1)$, which is strictly smaller;
here $q=|k|$.  If $b=0$, then $a=1$.

Construct $x_{j,1}$ over $A_j$ and restrict to $A$.
For its $j$th coordinate, extend an arbitrary $A$-lattice back to
$A_j$ and use $\mu_{-\eta_j,\bar r_0}$.
Extension after restriction is the sum of all unramified Galois
conjugates.  Their $z$-eigenvalues are $-\sigma(\eta_j)$;
only the identity conjugate survives the chosen eigenvalue.
This isolates one block even when $\sigma$ changes the sign of
$\sqrt u$.  No multiplication-by-two transfer argument is used.
Different parameter degrees give zero off-diagonal coordinates.
Only finitely many coordinates occur for one lattice, because a
finite-dimensional stable endomorphism satisfies a polynomial.

Under a cyclic generator change $X\mapsto(1+X)^a-1$, the
hypersurface relation transforms by
$((1+X)^a-1)^p=aX^p\pmod{X^{2p}}$ in characteristic $p$.
Here $\alpha_a^*$ denotes the concrete generator twist $T\mapsto T^a$;
with this convention $\alpha_a^*\kappa=a\kappa$.
Geometric pullback uses the inverse twist, as in the monogenic
construction; the two conventions have the same free scalar orbits.
Consequently the newly normalized $z$-eigenvalue is $a$ times
the original one.  The degree-zero ratio
$C$ is unchanged by this normalization.
The free scalar-orbit condition makes the identity twist the only
one surviving Mackey restriction after induction to $S_p$.
All double cosets outside the normalizer contribute virtual
coefficient rank zero, or equivalently regular cyclic modules.
Every degree-$p$ Young lattice restricts as a trivial module or
a sum of regular cyclic modules; both have zero invariant.
Thus the induced classes and the displayed coordinate invariants
give a section and retraction of $\bigoplus_j\mathbb Z/p$.
This proves the theorem.

\subsection{Descent of the odd quartic nodal case}

\label{sec:quartic-node-descent}
Finite-field parameters separate conjugate tangent directions.
This makes it possible to descend the nodal generic obstruction
even when the two isotropic lines are exchanged by Galois.

\begin{lemma}\label{lem:primitive-finite-field-scalar-separation}
Let $k=\mathbb F_q$, let $k_s/k$ be a finite extension, and let
$r>2$ be prime.  Put $d=sr$ and choose a multiplicative generator
$\eta$ of $\mathbb F_{q^d}^\times$.
If $b\in k_s^\times$ and
$\eta^{q^j}=b\eta$ for $0\le j<d$, then $j=0$ and $b=1$.
\end{lemma}

\begin{proof}
For $j>0$, put $g=\gcd(d,j)\le d/2$.
The asserted equality would imply
\[
 \frac{q^d-1}{q^g-1}\ \bigm|\ q^s-1.
\]
But its left side is greater than or equal to $q^{d-g}$,
hence at least $q^{d/2}>q^s-1$, since $r>2$.
This is impossible.  The case $j=0$ is immediate.
\end{proof}

\begin{proposition}\label{prop:odd-quartic-node-descent}
Let $O$ be a complete unramified DVR of odd residue characteristic
$p$ and finite residue field $k$.
Let $(A,\mathfrak m)$ be local, finite free of rank four over $O$,
with residue field $k$, $p\in\mathfrak m^2$, and special-fibre
Hilbert function $(1,2,1)$ with nondegenerate multiplication form.
Suppose its ramified quadratic presentation after an unramified
extension has the remaining valuation $v_\pi(d)=2$.
Then the degree-$p$
generic kernel over the original $A$ has a split countable direct
sum of copies of $\mathbb Z/p$, with a Young-killing retraction.
This includes the case in which the original special-fibre
multiplication form is anisotropic.
\end{proposition}

\noindent\emph{Proof idea.} Construct the node witness after the necessary unramified extension,
then use a primitive finite-field scalar to isolate its identity conjugate.
This keeps the detector equal to one after restriction of scalars, instead
of multiplying it by the extension degree.

\begin{proof}
Proposition~\ref{prop:odd-quartic-ramified-reduction} gives an unramified extension
$O_1/O$ of degree at most two and a presentation
\[
 A_1=R_1[t]/(t^2-\pi^2u),\qquad
 R_1=O_1[\pi],\quad \pi^2=a_0p,
\]
with $a_0,u$ units.  Enlarge the unramified extension once more
if necessary to contain a square root $r_0$ of $u$.
Write $O_s/O$ for the resulting fixed extension, of degree
$s\in\{1,2,4\}$, and $A_s,R_s$ for the corresponding rings.
Only $\bar r_0$ needs to be adjoined to the residue field;
Hensel's lemma supplies the unit root in $R_s$.

The tangent classes of $\pi$ and $t$ are the two isotropic lines
of the special-fibre multiplication form over $k_s$.
The residue-field Galois group permutes these two lines.
Therefore, under any Galois conjugation, the coefficient boundary
$\delta$ belonging to the $t$ direction is carried, up to a
nonzero scalar in $k_s$, either to $\delta$ or to the coefficient
boundary $\beta$ belonging to the $\pi$ direction.
This assertion uses only first jets: a map to $k_s[\epsilon]/\epsilon^2$
is determined by its linear functional on $\mathfrak m/\mathfrak m^2$;
higher terms of the chosen coordinates do not affect it.

Take distinct sufficiently large primes $r_j>p$, let $O_j/O$
be unramified of degree $d_j=sr_j$, and take the stable-node
witness over $A_j=A\otimes_OO_j$ with parameter $c_j$ lifting
a multiplicative generator $\eta_j$ of $k_j^\times$.
Use $E_{j,1}$, so the selected stable Jordan block has dimension one.
Restrict its exact $p$-torsion difference $x_j'$ to $A$.

For the $j$th whole-category invariant on $A$, first extend to
$A_j$, then use the stable-operator coordinate
\[
 z=\kappa^{-1}\delta^2=-\eta_j,
 \qquad C=\delta^{-1}\beta=\bar r_0
\]
in the primary sense of Theorem~\ref{thm:ramified-quadratic-node}.
Its value on the identity conjugate of the witness is one.
We show that every other conjugate is excluded already by the
$z$ coordinate, even when it exchanges the two tangent lines.

On the explicit witness, $\delta^2$ has scalar $-\eta_j$.
The stable calculation gives $\beta=\delta S$ with
$S=\operatorname{diag}(s(X),-s(X))$.
Since $S$ anticommutes with $\delta$, it follows that
\[
 \kappa^{-1}\beta^2=-zS^2.
\]
The difference $S^2-\bar u$ is nilpotent, being a polynomial in
the nilpotent group variable $X$ with zero constant term.
Thus the sole primary scalar of $\kappa^{-1}\beta^2$ is
$\bar u\eta_j$.

Consequently on any Galois conjugate the $z$ operator has a sole
primary scalar of the form
$b\,\eta_j^{q^a}$ with $b\in k_s^\times$.
The same is true after a normalizer twist, since it only introduces
another scalar in $\mathbb F_p^\times$.
Lemma~\ref{lem:primitive-finite-field-scalar-separation} shows that
this scalar can equal the selected $-\eta_j$ only for the
identity Galois conjugate; then the normalizer scalar must also
be the identity.
The possible change of the sign of $\sqrt u$ is therefore harmless:
that conjugate has already been removed by the first projection.

The standard unramified Galois base-change decomposition says that
extension after restriction of the witness is the direct sum of all
these conjugates.  Exactly one is detected.
Different indices are excluded by their distinct relative degrees
over $k_s$.  Multiplication by a nonzero element of $k_s$ does not
change those degrees.
An arbitrary $A$-lattice, after the single fixed extension to $A_s$,
has a finite-dimensional stable endomorphism $z$, so only finitely
many of the chosen parameter polynomials can occur.
Thus the coordinates take values in a direct sum.

Induction to $S_p$ and Mackey restriction now work exactly as in
Theorem~\ref{thm:ramified-quadratic-node}.  The normalizer has a single surviving
twist, and the remaining double cosets factor through virtual
coefficient rank zero.  The resulting invariant is one on its
own induced class and zero on all others, while killing Young
permutation classes.
Exact $p$-torsion and generic vanishing survive restriction and
induction.  The coordinates supply the asserted retraction.
No even-degree transfer factor is used.
\end{proof}

\begin{corollary}\label{cor:all-odd-quartic-local}
Let $O$ be a complete DVR with uniformizer an odd prime $p$ and
finite residue field $k$. A nonzero commutative local $O$-algebra $A$,
finite free of rank at most four and with residue field $k$, has
polynomial generation if and only if it is regular.
Every singular case has a homomorphism on the whole group
$K_0\Lat_A(S_p)$ which annihilates the Young span and is
nonzero on the generic kernel $K_A(S_p)$.
\end{corollary}

\noindent\emph{Proof idea.} The preceding theorems already treat all relative-length possibilities.
Only the special-fibre Hilbert function selects the construction; the
absolute residue degree plays no role.

\begin{proof}
Put $n=\operatorname{rank}_O A=\dim_k(A/pA)\le4$.
If $n\le3$, the special fibre is either
curvilinear or has square-zero radical. Theorem~\ref{thm:curvilinear-special-fibre}
and Corollary~\ref{cor:squarezero-special-fibre-classification}
therefore give the conclusion, with their stated coefficient DVR $O$.
In rank four the
special fibre has one of the Hilbert functions
$(1,3)$, $(1,2,1)$, or $(1,1,1,1)$.
The first case is Corollary~\ref{cor:squarezero-special-fibre-classification};
the last is Theorem~\ref{thm:curvilinear-special-fibre}.
In Hilbert function $(1,2,1)$ with $p\notin\mathfrak m^2$,
use Theorem~\ref{thm:quartic-visible-p}, whose proof permits the
same finite residue field. When $p\in\mathfrak m^2$, a degenerate
multiplication form would contradict
Lemma~\ref{lem:tangent-socle-regularity-reduction}.
Proposition~\ref{prop:odd-quartic-ramified-reduction} covers the
quadratic presentations with $d=0$ and valuation at least three
over the original ring, and Proposition~\ref{prop:odd-quartic-node-descent}
covers valuation two. Each singular case has the stated generic
obstruction. A regular ring is positive by Theorem~\ref{thm:regular}.
\end{proof}

\section{Dyadic nodes with ramified branches}

Two coefficient Tate boundaries turn residual homology into a module
over a free algebra. Exact Tate cycles make every simple multiplicity
additive modulo two. The explicit node involution realizes a simple
module, and finite-field parameters separate its conjugates on descent.

\begin{theorem}\label{thm:dyadic-ramified-node}
Let $O$ be a complete unramified dyadic DVR with finite residue
field $k$, and let $A$ be a complete local algebra finite free
over $O$, with residue field $k$.
Suppose that after a finite unramified extension $O_s/O$ one has
\[
 A_s=A\otimes_OO_s\cong B_1\times_{k_s}B_2,
\]
where the $B_i$ are complete DVRs with residue field $k_s$ and
$v_{\pi_i}(2)\ge2$.
Then the degree-two generic kernel contains a split countable
direct sum of copies of $\mathbb Z/2$, with a whole-group
retraction annihilating all Young permutation lattices.
The two DVR branches need not be isomorphic over $O_s$.
\end{theorem}

\subsection{The whole-category parity invariant}

First work over a split node $B_1\times_kB_2$ and write
\[
 x=(\pi_1,0),\qquad y=(0,\pi_2).
\]
The maximal ideal is the product of the two branch maximal ideals.
Thus $x,y$ are a cotangent basis, $xy=0$, and
$2\in\mathfrak m^2$.
The two maps $A\to k[\epsilon]/\epsilon^2$ selecting $x$ and
$y$ give coefficient Tate boundaries $D_x,D_y$.

For an arbitrary involution $T$ on an $A$-free module, the two
residual Tate differentials both equal $D=\bar T-I$.
Identify the two parities with
$H=\ker D/\operatorname{im}D$.
The first-order coefficient boundaries are the same in both
parities, since the norm and difference differ by $2I$, which
maps to zero in these dual-number quotients.
Their naturality and anticommutation with exact-sequence connecting
maps follow from the upper-triangular differential calculation.
In characteristic two this means commutation.
Here is that calculation explicitly.  Over either coefficient
dual-number quotient write a coefficient-split exact sequence as
\[
 T_E=\begin{pmatrix}T_L&B\\0&T_N\end{pmatrix},\qquad
 T_i=I+d_i+\epsilon Q_i,
 \qquad B=B_0+\epsilon B_1.
\]
The constant coefficient of $T_E^2=I$ makes $B_0$ the connecting
map on the residual homology.  The coefficient of $\epsilon$
in its upper-right block is
\[
 Q_LB_0+B_0Q_N=d_LB_1+B_1d_N.
\]
Thus the two induced coefficient boundaries commute with this
connecting map.  For an arbitrary equivariant morphism
$F=F_0+\epsilon F_1$, the same calculation gives
$Q_NF_0-F_0Q_L=d_NF_1-F_1d_L$, proving naturality.
These identities apply separately to both cotangent directions,
without requiring any relation between their operators.

Consequently every $H$ is a finite-dimensional module over the
free algebra $\mathcal F=k\langle D_x,D_y\rangle$, and every
admissible sequence gives an exact three-cycle of such modules.
If $K$ is the kernel of its first map, its Grothendieck defect is
$2[K]$.  The composition multiplicity modulo two of any chosen
simple finite-dimensional $\mathcal F$-module is therefore
additive on the whole lattice category.
No commutation relation between $D_x$ and $D_y$ is imposed.

\subsection{An explicit integral involution}

After any further unramified extension, choose a unit parameter
$c$ in the common unramified coefficient DVR.  Set
\[
 T=\begin{pmatrix}1&cx\\y&-1\end{pmatrix}.
\]
It squares to $I$, because $xy=0$.
On the first branch it is
$T_1=\left(\begin{smallmatrix}1&c\pi_1\\0&-1\end{smallmatrix}\right)$,
and on the second it is
$T_2=\left(\begin{smallmatrix}1&0\\\pi_2&-1\end{smallmatrix}\right)$.
Both have generic regular type for $C_2$.

The sign intertwiners
\[
 J_1=\begin{pmatrix}-1&0\\2/(c\pi_1)&1\end{pmatrix},
 \qquad
 J_2=\begin{pmatrix}1&-2/\pi_2\\0&-1\end{pmatrix}
\]
are integral, square to $I$, and satisfy $J_iT_i=-T_iJ_i$.
Since each ramification index is at least two, both reduce to
the identity over $k$.  Their pair therefore gives an invertible
matrix over $A$ conjugating $T$ to $-T$.
The standard coefficient-split sign sequence then gives
\[
 2\bigl([M_c]-[A[C_2]]\bigr)=0.
\]
This class is generically zero on both branches.

For the witness $\bar T=I$, so $H=(k')^2$, and the coefficient
operators are
\[
 D_x=\eta E_{12},\qquad D_y=E_{21},\qquad
 \eta=\bar c.
\]
Their anticommutator is
\[
 Z=D_xD_y+D_yD_x=\eta I.
\]
If $\eta$ generates $k'/k$, the image algebra contains $k'$ and
then all of $M_2(k')$.  Hence this is a simple $\mathcal F$-module
over $k$.  Its composition multiplicity is one, whereas a regular
cyclic lattice has zero Tate cohomology.
This detects the exact two-torsion class.
All constant lattices have $D_x=D_y=0$, so these coordinates
annihilate the Young span.

\subsection{Unramified descent and infinitely many coordinates}

Return to the possibly nonsplit $A$ of the theorem. Faithful
flatness of $O_s/O$ shows that $2\in\mathfrak m_A^2$ and that
$W=\mathfrak m_A/\mathfrak m_A^2$ has dimension two over $k$.
Fix a $k$-basis $e_1,e_2$ of $W$. The preceding dual-number
construction applied to its two coordinate maps gives operators
$Q_1,Q_2$ on the Tate homology of every $A$-lattice, and gives
exact three-cycles over $k\langle Q_1,Q_2\rangle$.

In $W\otimes_k k_s$, write the branch tangent vectors as
\[
 \bar x=p_{11}e_1+p_{21}e_2,\qquad
 \bar y=p_{12}e_1+p_{22}e_2,\qquad
 \Delta=\det(p_{ij})\ne0.
\]
Choose distinct degrees $d_j\ge2$ divisible by $[k_s:k]$,
finite fields $k_j/k$ of these degrees, and elements
$\alpha_j\in k_j^\times$ generating $k_j$ over $k$.
The corresponding unramified coefficient extensions $O_j/O$
contain $O_s$. Choose unit lifts $c_j$ with residue
$\bar c_j=\alpha_j/\Delta$, and form the displayed witness over
$A_j=A\otimes_OO_j$. Restrict its coefficient module to $A$.

On its residual homology, the $k$-space underlying $k_j^2$,
the base tangent operators are
\[
 Q_1=\begin{pmatrix}0&\bar c_jp_{11}\\p_{12}&0\end{pmatrix},
 \qquad
 Q_2=\begin{pmatrix}0&\bar c_jp_{21}\\p_{22}&0\end{pmatrix}.
\]
Their anticommutator is $\alpha_j I$. The operator algebra
therefore contains the scalar field $k_j$. Inverting the tangent
matrix over this field recovers $\bar c_jE_{12}$ and $E_{21}$;
these generate $M_2(k_j)$. Thus the whole residual homology is
one simple module over the free algebra over $k$.
This proves multiplicity one over the original residue field,
including when $d_j$ is even. Distinct degrees give nonisomorphic
simples, since the distinguished operator $Q_1Q_2+Q_2Q_1$ has
minimal polynomials of distinct degrees.

Let $\chi_j$ be the composition multiplicity of this simple,
modulo two, on an arbitrary lattice. Put
\[
 \xi_j=[\operatorname{Res}_{A_j/A}M_{c_j}]-d_j[A[C_2]].
\]
The preceding sign and generic calculations give $2\xi_j=0$
and generic vanishing. The simple calculation gives
$\chi_i(\xi_j)=\delta_{ij}$. Every residual Tate module has
finite composition length, so only finitely many of these
pairwise distinct simples occur. Hence the simultaneous
homomorphism lands in $\bigoplus_j\mathbb Z/2$ and retracts
$e_j\mapsto\xi_j$. Its coordinates annihilate the two Young
classes. Since $C_2=S_2$, the theorem follows.

\subsection{Application to ordinary quartic nodes}

\begin{corollary}\label{cor:dyadic-ordinary-quartic-node}
Let $O$ be a complete DVR with uniformizer $2$ and finite residue field $k$.
Let $A$ be a singular commutative local algebra, finite free of rank four
over $O$, with residue field $k$ and special-fibre Hilbert function $(1,2,1)$.
Suppose $2\in\mathfrak m^2$ and the unique quadratic relation
in its associated graded ring is geometrically a product of two
distinct linear forms.
Then the preceding generic-kernel obstruction applies.
\end{corollary}

\noindent\emph{Proof idea.} The quadratic initial relation realizes the order as a hypersurface
with two geometric tangent branches. Each branch is sufficiently ramified
for the node detector, whose descent permits the finite extension needed
to separate the tangent lines.

\begin{proof}
The coefficient ring is one-dimensional Cohen--Macaulay and has
embedding dimension two.  A minimal complete regular presentation
therefore writes $A=T/(F)$, with $T$ regular local of dimension two.
For clarity, one obtains $T$ by eliminating a relation
$2-P(X,Y)$ from the Cohen ring $O[[X,Y]]$; the remaining
height-one ideal $I$ is principal. Here are the details of this
last implication. The regular local ring $T$ is factorial
\cite[Lemma 15.123.2, Tag 0AG0]{Stacks}. Divide a finite set of
generators of $I$ by their greatest common divisor $F$, writing
$I=FJ$. The ideal $J$ is contained in no height-one prime.
If $J$ were proper, $T/J$ would have finite length and
multiplication by $F$ would embed it as $(F)/I\subset T/I$.
A one-dimensional Cohen--Macaulay local ring has no nonzero
finite-length submodule: a nonzerodivisor parameter acts
injectively on it, whereas a power of that parameter annihilates
any finite-length module. Thus $J=T$ and $I=(F)$.
We justify that $F$ has order two.  Since the special-fibre cube
vanishes, $\mathfrak m^3\subset2A$.  If $2$ belonged to
$\mathfrak m^3$, equality would hold, and the fractional ideal
$\mathfrak m^2/2$ would satisfy
\[
 \mathfrak m(\mathfrak m^2/2)=A.
\]
In a local ring, one product in a finite expression for $1$ would
be a unit.  If $a\in\mathfrak m$ and $b\in\mathfrak m^2/2$
have $ab$ a unit, every $z\in\mathfrak m$ satisfies
$z=a((ab)^{-1}bz)$, with the parenthesized factor in $A$.
This makes $\mathfrak m$ principal, contrary to its cotangent
dimension two.  Thus $2\notin\mathfrak m^3$, and
\[
 2A\cap\mathfrak m^3=2\mathfrak m.
\]
The special fibre has a one-dimensional radical square, so the
exact sequence induced by reduction modulo $2$ gives
$\dim_k\mathfrak m^2/\mathfrak m^3=1+1=2$.
The corresponding dimension for the regular two-variable ring
$T$ is three.  Its principal defining ideal therefore has a
nonzero quadratic initial term, as claimed.

After an unramified extension of degree at most two, its initial
quadratic splits as two distinct linear forms.
Lift these to regular parameters $f_1,g_1$ of $T$.
One can factor $F=fg$ with $f,g$ lifting these two parameters.
Indeed, if the factorization is correct through order $N$, its
next error is removed by corrections to $f$ and $g$ because
their linear parts generate the maximal ideal; the products of
the corrections have higher order.  Completeness gives the
limiting factorization.  This argument does not divide by two.

Since $f,g$ are regular parameters,
\[
 T/(fg)\cong T/(f)\times_{k'}T/(g).
\]
The branches are complete DVRs of characteristic zero because
$2$ is a nonzerodivisor on $A$.
Its image on each branch belongs to the square of that branch's
maximal ideal, so both ramification indices are at least two.
Their coefficient ranks sum to four, as follows from
$0\to A\to T/(f)\oplus T/(g)\to k'\to0$.
Thus both ramification indices are exactly two.
The theorem applies.
\end{proof}

\subsection{Trace obstructions for dyadic quartic cusps}
\label{sec:dyadic-quartic-cusp}

A repeated tangent line requires more information than the first-order
composition multiplicities used for ordinary nodes: ordinary dimension
parity loses the witness. A secondary trace recovers it after selection
of a primary summand. The coefficient deformation contributes a further
trace correction, and the higher coefficient identities prove that the
corrected expression is additive on every admissible exact sequence.

\begin{theorem}\label{thm:dyadic-ordinary-cusp-deformations}
Let $O$ be a complete DVR with uniformizer $2$ and finite residue
field $k$.  Suppose $A$ is local and free over $O$ with basis
$1,x,y,z$, where $z=xy$, $\mathfrak m=(x,y)$, and
\begin{align*}
 x^2&=\lambda z+2(b_0+b_1x+b_2y+b_3z),\\
 y^2&=2(a_0+a_1x+a_2y+a_3z),
\end{align*}
with $a_0\in2O$ and $b_0,a_1\in O^\times$.
Then the degree-two generic kernel contains a split countable
direct sum of $\mathbb Z/2$, with a whole-group retraction
annihilating the Young classes.
\end{theorem}
\subsection{The ordinary cusp condition}

Let $A$ be a complete dyadic rank-four ring with
residue field $k$, special-fibre Hilbert function $(1,2,1)$,
$2\in\mathfrak m^2$, and a double tangent line in its unique
quadratic associated-graded relation.
The argument of Corollary~\ref{cor:dyadic-ordinary-quartic-node} gives
\[
 \mathfrak m^3\subset2A,\qquad
 2\notin\mathfrak m^3,\qquad
 2A\cap\mathfrak m^3=2\mathfrak m,
 \qquad \dim_k\mathfrak m^2/\mathfrak m^3=2.
\]
Since $k$ is perfect, choose a tangent generator $y$ whose square
is that double-line relation.  Thus $y^2\in\mathfrak m^3$.
Choose a complementary tangent generator $x$.
The special-fibre multiplication form is nondegenerate: otherwise
Lemma~\ref{lem:degenerate-quartic-unramified} would make $2$
nonzero in the cotangent space. Hence
$xy$ spans its radical square.  Nakayama then gives an $O$-basis
$1,x,y,xy$ and relations of the displayed form.
The containment $y^2\in\mathfrak m^3$ forces $a_0\in2O$.
If $b_0$ were even, both $y^2$ and $x^2-\bar\lambda xy$
would vanish in $\mathfrak m^2/\mathfrak m^3$, contradicting
its dimension two.  Hence $b_0$ is a unit.

The unit condition on $a_1$ is precisely
\[
 y^2/2\notin ky+\mathfrak m^2.
\]
This does not depend on the lift of the tangent generator $y$.
Indeed $\mathfrak m^2=2A+Axy$; if $h\in\mathfrak m^2$, then
$yh\in\mathfrak m^3$ and $h^2/2\in\mathfrak m^2$.
For the latter assertion it suffices to check
$(xy)^2/2=x^2(y^2/2)\in\mathfrak m^3$ and $4A/2\subset\mathfrak m^2$.
Thus replacing $y$ by $y+h$ leaves the tangent class of $y^2/2$
unchanged.  We call this the ordinary cusp condition. Its vanishing is a
different case to which the theorem makes no assertion.

\subsection{A trace identity on residual homology}

Every coefficient-free $C_2$-lattice splits as a group-free
summand and a lattice whose involution is the identity modulo
$\mathfrak m_A$. To see this, decompose the residual module over
$k[C_2]$ into trivial and regular blocks. Lift a generator of a
regular block to obtain a map $A[C_2]\to L$. Its residual
injectivity gives a unit coefficient minor, so its coefficient
cokernel is free. The inclusion splits equivariantly, since a
group-free module is injective for coefficient-split sequences.
Repeating removes every regular block. We call the remainder
minimal.

Put $B_0=b_0+b_1x+b_2y+b_3xy$, which is a unit.
The relation $x(x-\lambda y)=2B_0$ puts
$2$ in the maximal-ideal square. The two tangent maps therefore
induce natural operators $Q,R$ on
$\ker(\bar T-I)/\operatorname{im}(\bar T-I)$ by the node
construction. On a minimal summand these are exactly the
first-order coefficient matrices. Thus a trace depending only
on this pair is independent of the chosen minimal decomposition.

All matrices in the following lemma are over a field of
characteristic two. Brackets denote commutators, equivalently
anticommutators. The lemma supplies the calculation used in the
general coefficient deformation below.

For a pair $(Q,R)$ with $Q^2=0$, $QR=RQ$, $R$ invertible, and
$\ker Q=\operatorname{im}Q$, choose a $Q$-basis and write
\[
 Q=\begin{pmatrix}0&I\\0&0\end{pmatrix},\qquad
 R=\begin{pmatrix}r&s\\0&r\end{pmatrix}.
\]
Define
\[
 \mu(Q,R)=n+\operatorname{tr}(rs)\in k,
\]
where $n$ is the block size.  This is independent of the chosen
free basis over $k[Q]/Q^2$: a basis change replaces $s$, after
simultaneous conjugation, by $s+[r,t]$, whose contribution to
$\operatorname{tr}(rs)$ is zero.

\begin{lemma}\label{lem:dyadic-cusp-secondary-trace}
For $i=1,3$, let $(V_i,Q_i,R_i,C_i,S_i)$ satisfy
\begin{align*}
 Q_i^2=0,\quad [Q_i,R_i]&=0,\\
 [Q_i,C_i]&=Q_i+R_i^2,\\
 [C_i,R_i]&=R_i+[Q_i,S_i],
\end{align*}
and suppose $R_i$ is invertible.
Let $f:V_3\to V_1$ intertwine $Q,R$, and let $u,v:V_3\to V_1$
satisfy
\begin{align}
 Q_1u+uQ_3&=f+C_1f+fC_3,\label{eq:trace-extension-one}\\
 Q_1v+vQ_3+R_1u+uR_3&=S_1f+fS_3.\label{eq:trace-extension-two}
\end{align}
On $W=V_1\oplus V_3$ set
\[
 d=\begin{pmatrix}0&f\\0&0\end{pmatrix},\quad
 Q_W=\begin{pmatrix}Q_1&u\\0&Q_3\end{pmatrix},\quad
 R_W=\begin{pmatrix}R_1&v\\0&R_3\end{pmatrix}.
\]
The induced operators $Q_H,R_H$ on $H=\ker d/\operatorname{im}d$
commute, $Q_H^2=0$, $R_H$ is invertible, and $Q_H$ is acyclic.
Moreover
\[
 \mu(Q_H,R_H)=\mu(Q_1,R_1)+\mu(Q_3,R_3).
\]
\end{lemma}

\noindent\emph{Proof idea.} Normalize the coefficient homotopies without changing the induced
operators on residual homology. Smith form over the dual numbers then
separates the identity, nilpotent and zero blocks of the connecting map;
the extension identities make their secondary-trace contributions cancel.

\begin{proof}
The relations make each $Q_i$ acyclic: $R_i^2$ is zero on
$Q_i$-homology and is invertible.
The two displayed extension equations say
\[
 Q_W^2=dC+Cd+d,\qquad
 [Q_W,R_W]=dS+Sd,
\]
where $C=C_1\oplus C_3$ and $S=S_1\oplus S_3$.
They prove the square-zero and commutation assertions on $H$.

We may put $C_i,S_i$ in the following forms, without changing
$Q_i,R_i$ or the induced pair on $H$ up to isomorphism:
\begin{equation}\label{eq:trace-endpoint-canonical}
 C_i=\begin{pmatrix}0&0\\r_i^2&I+r_is_i+s_ir_i\end{pmatrix},
 \qquad
 S_i=\begin{pmatrix}0&0\\r_i+s_ir_i^2&s_ir_is_i+s_i^2r_i\end{pmatrix}.
\end{equation}
The first normalization is
\[
 C_i\mapsto C_i+[Q_i,F_i],\quad
 S_i\mapsto S_i+[R_i,F_i],\quad
 u\mapsto u+F_1f+fF_3,
\]
with $v$ unchanged.  The second is
\[
 S_i\mapsto S_i+[Q_i,G_i],\qquad
 v\mapsto v+G_1f+fG_3,
\]
with $C_i,u$ unchanged.  Choose the lower-left and sum of the diagonal blocks of $F_i$
to kill the two upper blocks of $C_i$, and then do the same with
$G_i$ for $S_i$. The endpoint identities force the remaining
blocks to have precisely the forms \eqref{eq:trace-endpoint-canonical}. Direct substitution
preserves both extension identities and the endpoint relations.  The change
of $Q_W$, respectively $R_W$, is a $d$-commutator with the
block diagonal matrix $F_1\oplus F_3$, respectively
$G_1\oplus G_3$, so its induced operator on $H$ is unchanged.

Since $f$ is linear over $k[Q]/Q^2$, use Smith form over this
dual-number ring.  Its diagonal entries are $1,Q,0$.
Let the numbers of identity and $Q$ blocks be $a,e$; let the
remaining free ranks in $V_1,V_3$ be $z_1,z_3$.
In the corresponding $Q$-bases,
\[
 f=\begin{pmatrix}A&B\\0&A\end{pmatrix},
\]
where $A$ is identity on the first block and zero elsewhere,
and $B$ is identity on the second block and zero elsewhere.
Use block order $(a,e,z_i)$ in the matrices $r_i,s_i$.
The equation $R_1f=fR_3$ gives
\[
 r_1=\begin{pmatrix}r_0&\alpha&\beta\\0&r&\gamma\\0&0&r_{z1}\end{pmatrix},
 \quad
 r_3=\begin{pmatrix}r_0&0&0\\\delta&r&0\\\zeta&\varepsilon&r_{z3}\end{pmatrix},
\]
\begin{equation}\label{eq:trace-smith-rs}
 s_1=\begin{pmatrix}s_0&*&*\\\delta&s_{1e}&*\\0&h&s_{z1}\end{pmatrix},
 \quad
 s_3=\begin{pmatrix}s_0&\alpha&0\\*&s_{3e}&j\\*&*&s_{z3}\end{pmatrix}.
\end{equation}
All four diagonal $r$ blocks are invertible.  The right side
of the desired identity is therefore
\begin{align}
 z_1+z_3
 &+\operatorname{tr}\bigl(r(s_{1e}+s_{3e})\bigr)
  +\operatorname{tr}(\gamma h)+\operatorname{tr}(\varepsilon j)\notag\\
 &+\operatorname{tr}(r_{z1}s_{z1})
  +\operatorname{tr}(r_{z3}s_{z3}).\label{eq:trace-target}
\end{align}
The $a$ blocks and the mixed $\alpha,\delta$ terms cancel.

Write $u=(u_{ij})$ and $v=(v_{ij})$ in their two-by-two
$Q$ block form.  Equation \eqref{eq:trace-extension-one} gives
\begin{equation}\label{eq:trace-u-blocks}
 u_{21}=A+Br_3^2,\qquad
 u_{11}+u_{22}=B(r_3s_3+s_3r_3).
\end{equation}
Set
\[
 U=(u_{11})_{z1,e},\quad V=(u_{11})_{z1,z3},\quad
 W_0=(u_{11})_{e,z3},\quad L=(u_{22})_{e,z3}.
\]
Thus $L=W_0+rj+jr_{z3}$.
The two blocks of \eqref{eq:trace-extension-two} needed below are
\begin{align}
 (v_{21})_{z1,e}
 &=r_{z1}U+Ur+V\varepsilon+hr^2,\label{eq:v-ze}\\
 (v_{21})_{e,e}
 &=r+(s_{1e}+s_{3e})r^2+[r,(u_{11})_{e,e}]
   +\gamma U+W_0\varepsilon\notag\\
 &\hspace{1.5em}+j\varepsilon r+jr_{z3}\varepsilon.
 \label{eq:v-ee}
\end{align}

The identity blocks of $f$ contribute no homology.  In its
$Q$ blocks the surviving vectors are the lower vectors from
$V_1$ and the upper vectors from $V_3$; in its zero blocks all
vectors survive.  A free $Q_H$-basis of lower vectors is
\[
 (\text{lower }z_1\text{ vectors of }V_1),\qquad
 (\text{upper }e\text{ vectors of }V_3),\qquad
 (\text{lower }z_3\text{ vectors of }V_3).
\]
Their images under $Q_H$ are independent and give the upper
vectors: on the middle block the leading coefficient is the
invertible matrix $r^2$ by \eqref{eq:trace-u-blocks}.
This also proves that $Q_H$ is acyclic, of free rank $e+z_1+z_3$.

Write $R_H=\left(\begin{smallmatrix}\rho&\sigma\\0&\rho\end{smallmatrix}\right)$
in this basis.  The following entries suffice to compute its
trace invariant:
\[
 \rho=\begin{pmatrix}
 r_{z1}&\rho_{12}&*\\0&r&j\\0&0&r_{z3}
 \end{pmatrix},\qquad
 \rho_{12}=(v_{21})_{z1,e}+V\varepsilon,
\]
\begin{align*}
 \sigma_{11}&=s_{z1}+Ur^{-2}\gamma,
 &\sigma_{21}&=r^{-2}\gamma,
 &\sigma_{31}&=0,\\
 \sigma_{22}&=r^{-2}\bigl((v_{21})_{e,e}+L\varepsilon\bigr),
 &\sigma_{32}&=\varepsilon,
 &\sigma_{33}&=s_{z3}.
\end{align*}
These formulas follow by writing the old upper vectors as the
$Q_H$ images of the displayed lower basis; no choice of a
splitting of $\ker d\to H$ enters the resulting trace.
Consequently
\begin{align*}
 \operatorname{tr}(\rho\sigma)
 ={}&\operatorname{tr}(r_{z1}s_{z1})
 +\operatorname{tr}\bigl((r_{z1}U+\rho_{12})r^{-2}\gamma\bigr)\\
 &+\operatorname{tr}\bigl(r^{-1}(v_{21})_{e,e}\bigr)
 +\operatorname{tr}(r^{-1}L\varepsilon)
 +\operatorname{tr}(j\varepsilon)
 +\operatorname{tr}(r_{z3}s_{z3}).
\end{align*}
Insert \eqref{eq:v-ze}, \eqref{eq:v-ee} and
$L=W_0+rj+jr_{z3}$.
The $U,W_0$ terms and the mixed $jr_{z3}\varepsilon$ terms
cancel by cyclicity of trace.  The commutator term has trace
zero after multiplication by $r^{-1}$.
The result is
\begin{align*}
 \operatorname{tr}(\rho\sigma)
 ={}& e+\operatorname{tr}\bigl(r(s_{1e}+s_{3e})\bigr)
 +\operatorname{tr}(\gamma h)+\operatorname{tr}(\varepsilon j)\\
 &+\operatorname{tr}(r_{z1}s_{z1})
 +\operatorname{tr}(r_{z3}s_{z3}).
\end{align*}
Adding the free rank $e+z_1+z_3$ gives
\eqref{eq:trace-target}, as required.
\end{proof}

\subsection{Primary projections in the lattice application}

The lemma may be applied to any chosen nonzero primary factor
of the first-order operator $R$, not only to its entire
invertible part.
For an exact sequence with minimal endpoints, the residual
complex and the first-order matrices are $d,Q_W,R_W$ above.
Let $P$ be the primary idempotent polynomial in $R_W$.
It commutes with $d$, and is upper triangular with diagonal
primary idempotents $P_1,P_3$.
The diagonal $Q_i$ commute with $P_i$.
Replace $Q_W,C,S$ on $PW$ by $PQ_WP,PCP,PSP$.
The quadratic relation is preserved, because
\[
 P Q_W(1-P)Q_WP=0.
\]
Indeed $(1-P)Q_WP$ is strictly upper triangular and lands in
the complementary primary part of the subspace $V_1$;
$Q_1$ preserves that complementary part, which $P_1$ kills.
The commutator relation with $R_W$ is preserved because $P$
commutes with both $R_W$ and $d$.
Thus both extension identities, with the projected endpoint
homotopies, hold on $PW$.
Its homology is precisely the selected primary component of
the residual Tate homology of the middle lattice.
The lemma proves additivity of the selected $k$-valued trace.

Removing projective residual summands from either endpoint of
an admissible exact sequence causes no problem: a group-regular
lattice is both projective and injective in the coefficient-split
exact category.  Its summand splits from the exact sequence.
The remaining endpoints are minimal and the preceding argument
applies.  This verifies the operation on the whole lattice
category, rather than just on the displayed witnesses.

\subsection{All multiplication coefficients used by the detector}

Rescale $x$ by a constant unit so that $\bar b_0=1$; this is
possible because $k$ is perfect.  Put
\[
 \kappa=\bar\lambda,\qquad a=\bar a_1\ne0,
 \qquad b=\bar a_2.
\]
Modulo $4A$, the two further products needed below are
\begin{align*}
 xz&=2b_0y+2(b_1+\kappa^2a_1+\kappa a_2)z,\\
 yz&=2(\kappa a_1+a_2)z,\qquad z^2=0.
\end{align*}
In these congruences a residue constant may be replaced by any
lift; the resulting ambiguity is divisible by four.
For example
$xz=\lambda xy^2+2(b_0+b_1x+b_2y+b_3z)y$;
after extracting the factor two, use the special-fibre rules
$x^2=\kappa xy$, $y^2=xz=yz=z^2=0$.
Also $z^2=2x^2(y^2/2)$ is zero modulo four, because $a_0$ is even.

Write a minimal involution as
\[
 T=I+2C+xQ+yR+zS.
\]
Its constant coefficient equation modulo four gives $Q^2=0$
on residual homology.  Its $x$ and $y$ coefficient equations,
divided by two, and its $z$ coefficient equation modulo two give
\begin{align}
 Q^2=0,\qquad [Q,R]&=0,\label{eq:deformed-first}\\
 [C,Q]&=Q+aR^2,\label{eq:deformed-cq}\\
 [C,R]&=R+bR^2+[Q,S].\label{eq:deformed-cr}
\end{align}
Terms involving $b_1,b_2$ multiply $Q^2$ and vanish.
Terms involving $a_3,b_3,xz,yz,z^2$ are either in the $z$
coefficient or divisible by four, so do not alter these identities.
In particular no constant-coefficient normalization beyond
$\bar b_0=1$ is being assumed.

For a coefficient-split extension of minimal endpoints, write
its upper-right block as $f+xu+yv+zw$ with coefficients over $O$.
The constant equation divided by two and the $z$ equation modulo
two are exactly
\begin{align}
 Q_1u+uQ_3&=f+C_1f+fC_3,\label{eq:deformed-ext1}\\
 Q_1v+vQ_3+R_1u+uR_3
  +\kappa(Q_1u+uQ_3)&=S_1f+fS_3.\label{eq:deformed-ext2}
\end{align}
The first-order $x,y$ equations say that $f$ intertwines $Q,R$.
The extra term in \eqref{eq:deformed-ext2} is essential; it
comes from the coefficient $\lambda xy$ in $x^2$.

Choose $\rho\in k^\times$ with $\rho^2=a$ and set
\[
 \widetilde R=\rho R+(b/\rho)Q,\qquad
 \widetilde S=\rho S,\qquad K=\rho\kappa.
\]
The endpoint identities become precisely
\[
 [C,Q]=Q+\widetilde R^2,
 \qquad [C,\widetilde R]=\widetilde R+[Q,\widetilde S].
\]
For the extension set $\widetilde v=\rho v+(b/\rho)u$.
Its second identity becomes
\[
 [Q,\widetilde v]+[\widetilde R,u]
 =\widetilde S_1f+f\widetilde S_3+K[Q,u].
 \tag{*}
\]
The first extension identity is unchanged.

\subsection{The corrected trace and its whole-category additivity}

On any nonzero primary component of $\widetilde R$, the
$Q$-complex is acyclic by $[C,Q]=Q+\widetilde R^2$.
In a free $Q$-basis write
\[
 \widetilde R=\begin{pmatrix}r&s\\0&r\end{pmatrix}.
\]
Define the corrected trace
\[
 \mu_K=n+\operatorname{tr}(rs)+K\operatorname{tr}(r).
 \tag{**}
\]
Both trace terms are invariant under a change of $Q$-basis.

Here is the exact modification of Lemma~\ref{lem:dyadic-cusp-secondary-trace}.  Keep all its notation for the Smith blocks
$1,Q,0$ of the connecting map.
Its first homotopy normalization must also retain the new term:
\[
 \begin{split}
 C_i&\longmapsto C_i+[Q_i,F_i],\\
 \widetilde S_i&\longmapsto\widetilde S_i+
 [\widetilde R_i,F_i]+K[Q_i,F_i],\\
 u&\longmapsto u+F_1f+fF_3.
 \end{split}
\]
Leave $\widetilde v$ unchanged.  The extra two terms
$K[Q_i,F_i]$ cancel the variation of $K[Q,u]$ in (*).
The endpoint relations are preserved since
$[Q_i,[Q_i,F_i]]=[Q_i^2,F_i]=0$.
The second normalization remains
$\widetilde S_i\mapsto\widetilde S_i+[Q_i,G_i]$ and
$\widetilde v\mapsto\widetilde v+G_1f+fG_3$.
Both induced homology operators are unchanged.
Thus the endpoint canonical forms and all Smith-block notation
of that lemma still apply.

The extra term $K[Q,u]$ in (*) adds $Ku_{21}$ to $v_{21}$.
The two entries used by that proof change by
\[
 (v_{21})_{z1,e}\longmapsto(v_{21})_{z1,e},\qquad
 (v_{21})_{e,e}\longmapsto(v_{21})_{e,e}+Kr^2.
\]
All other changes occur in entries absent from the trace
calculation.  Consequently the uncorrected trace acquires
exactly the defect $K\operatorname{tr}(r)$ on the middle
$Q$-Smith block.
On the other hand the diagonal blocks of the induced $r_H$
are $r_{z1},r,r_{z3}$, whereas the two endpoint traces have
diagonal blocks $r_0,r,r_{z1}$ and $r_0,r,r_{z3}$.
Thus
\[
 \operatorname{tr}(r_H)
 -\operatorname{tr}(r_1)-\operatorname{tr}(r_3)
 =\operatorname{tr}(r).
\]
The added term in (**) cancels the defect.  This proves additivity.

Primary localization works as before, with its extra term
retained.  On the residual middle complex,
\[
 [Q_W,\widetilde R_W]=[d,\widetilde S]+KQ_W^2,
 \qquad Q_W^2=[d,C]+d.
\]
For a primary idempotent $P$ polynomial in $\widetilde R_W$,
the diagonal $Q_i$ commute with the endpoint primary idempotents.
Therefore $PQ_W(1-P)Q_WP=0$, exactly as in that proof.
Projection preserves both identities and the extra $KQ_W^2$.
This proves additivity of every selected-primary trace.
Endpoint projective summands split from an arbitrary admissible
sequence, reducing it to the minimal-endpoint calculation.
Hence (**) is a homomorphism on the whole exact lattice Grothendieck group.

\subsection{Integral witnesses for every coefficient deformation}

Set
\[
 B_0=b_0+b_1x+b_2y+b_3z\in A^\times,
 \qquad w=y^2/2\in\mathfrak m.
\]
The relation $x(x-\lambda y)=2B_0$ shows that $x$ is regular
and
\[
 v=2/x=(x-\lambda y)/B_0\in\mathfrak m.
\]
After an unramified coefficient extension choose any constant
unit $c$, and put
\[
 T_c=\begin{pmatrix}
 1+cy&x\\-v(cy+c^2w)&-1-cy
 \end{pmatrix},\qquad
 J_c=\begin{pmatrix}1&0\\-v(1+cy)&-1\end{pmatrix}.
\]
All entries are integral.  Direct multiplication gives
$T_c^2=J_c^2=I$ and $J_cT_c=-T_cJ_c$.
The class $[M_c]-[A[C_2]]$ is killed by two.
Moreover $x$ is a unit after inverting two, so the generic
involution has one copy of each character and this class is
generically zero, even if the generic coefficient algebra
has nilpotents.

The lower-left entry of $T_c$ lies in $\mathfrak m^2$.
Writing $\eta=\bar c$, its first-order operators are therefore
\[
 Q=E_{12},\qquad R=\eta I,
 \qquad \widetilde R=\rho\eta I+(b/\rho)E_{12}.
\]
Over an extension field $k_j/k$ the corrected trace is
$1+(b+a\kappa)\eta$.
For descent choose distinct odd prime degrees $r_j>2$ and
nonzero full-degree elements $\eta_j\in k_j$ with
$\operatorname{Tr}_{k_j/k}(\eta_j)=0$.
Such elements exist: for prime degree the only proper intermediate field over $k$
is $k$, and the trace-zero subspace meets $k$ only in zero.
Upon restricting the witness, its selected-primary trace over
$k$ equals
\[
 r_j+(b+a\kappa)\operatorname{Tr}_{k_j/k}(\eta_j)=1.
\]
Use the primary polynomial of $\rho\eta_j$ for that coordinate.
Distinct degrees have zero cross-values, and each fixed lattice
has only finitely many primary factors.
Compose the $k$-valued traces with a fixed additive map
$k\to\mathbb F_2$ taking $1$ to $1$.
The trivial lattice has $Q=R=0$, while a regular lattice has
zero Tate homology, so all coordinates kill the Young span.
The integral two-torsion witnesses and these coordinates give
the required split countable summand. This proves
Theorem~\ref{thm:dyadic-ordinary-cusp-deformations}.

\subsection{The basic reduced cusp and its arithmetic order}

\begin{corollary}\label{thm:dyadic-quartic-cusp}
Let $O$ be a complete characteristic-zero DVR with uniformizer
$2$ and finite residue field $k$, and put
\[
 A=O[x,y]/(x^2-2,\ y^2-2x).
\]
This is a singular local order of coefficient rank four.
Its degree-two generic lattice kernel contains a countable direct
sum of $\mathbb Z/2$ which splits in the whole exact lattice
group, with a retraction annihilating both Young classes.
\end{corollary}
\begin{proof}
The Eisenstein ring $B=O[q]/(q^4-2)$ is a DVR, and $A$ identifies
with $O[q^2,q^3]\subset B$. The elements $1,x,y,xy$ form an
$O$-basis, and $\mathfrak m_A=q^2B=(x,y)$ has square $q^4B$.
Thus $A$ has dimension one and embedding dimension two.
The preceding theorem applies with $\lambda=0$, $b_0=a_1=1$,
and all other displayed coefficients zero.
\end{proof}

In this smallest example the witnesses take the especially simple
form
\[
 T_c=\begin{pmatrix}1+cy&x\\-2c^2-cxy&-1-cy\end{pmatrix},
 \qquad J_c=\begin{pmatrix}1&0\\-x-cxy&-1\end{pmatrix}.
\]
The relations $x^2=2$, $y^2=2x$ give
$T_c^2=J_c^2=I$ and $J_cT_c=-T_cJ_c$.
The two first-order operators are $Q=E_{12}$ and $R=\bar cI$.
The trace is $1$ before coefficient restriction and remains $1$
after restriction through an odd degree. The sign sequence gives
the exact order-two relation, while the trace proves nonvanishing.

\begin{corollary}\label{cor:global-dyadic-quartic-cusp}
The number-field order
$\mathbb Z[2^{1/2},2^{3/4}]\subset\mathbb Q(2^{1/4})$
does not have polynomial generation by the trivial symmetric-group
classes.
\end{corollary}
\begin{proof}
Its completion at two is the preceding cusp for $O=\mathbb Z_2$.
The generic-kernel class and whole-group detector satisfy
Theorem~\ref{thm:global-obstruction-transfer}.
\end{proof}

The ordinary cusp condition is essential to this trace argument.
If $\bar a_1=0$, the identity $[C,Q]=Q$ need not make $Q$
acyclic on nonzero $R$-primary components. The displayed trace
then has no definition by the same construction. The higher-tangency
quartic cases are treated by the polynomial-homology construction
of Corollary~\ref{thm:dyadic-higher-tangency-orders}, proved below.

\section{Polynomial homology for higher dyadic tangency}

For the remaining quartic coefficient orders, polynomial homology
carries an integral differential operator. After localization, the
connection shift $D\mapsto D+1$ becomes isomorphic to the original module
by multiplication by $Q$. Simple multiplicities therefore
give an additive parity invariant on the entire lattice category, while
a companion-matrix witness realizes the selected simple parameter module.

\begin{theorem}[The quartic polynomial-homology construction]\label{thm:dyadic-even-rank-adapted-orders}
Let $O$ be a complete characteristic-zero discrete valuation ring with
uniformizer $2$ and finite residue field $k$.  Put $e=2$, and let $A$ be
a commutative local $O$-algebra with $O$-basis
\[
 1,x,\ldots,x^{e-1},y,xy,\ldots,x^{e-1}y
\]
and maximal ideal $(x,y)$.  Suppose $U\in A^\times$ and
$\Lambda,H,C\in O[X]$ satisfy
\[
 \deg\Lambda\le e-2,\qquad \deg H,\deg C<e,
\]
and
\begin{align}
 x^e&=\Lambda(x)xy+2U,\label{eq:polyquartic-xrelation}\\
 y^2&=2H(x)y+4C(x).\label{eq:polyquartic-yrelation}
\end{align}
Then the coefficient-free, coefficient-split exact $S_2=C_2$ lattice
Grothendieck group has a direct summand
$\bigoplus_{j\ge1}\Z/2$ whose section lies in the generic kernel.  The
retraction is defined on the entire exact group and annihilates the
trivial and regular Young classes.  The generic target uses finite
coefficient-projective modules over $A[1/2]$.
\end{theorem}

Define $\mathcal C(A)$ to have objects $(M,\sigma)$, where $M$ is finite free
over $A$ and $\sigma^2=1$.  Morphisms are equivariant $A$-linear maps.
The admissible exact sequences are exactly the equivariant sequences that
split as sequences of $A$-modules.  Write
\[
 \mathcal G(A)=K_0(\mathcal C(A)).
\]
The Young classes in question are the trivial lattice $[A]$ and the
regular lattice $[A[C_2]]$.

Put $A_K=A[1/2]$.  The generic target is the exact category $\mathcal P(A_K,C_2)$
of representations on finite projective $A_K$-modules.  For any such
representation, the complementary idempotents
\[
 e_+=(1+\sigma)/2,\qquad e_-=(1-\sigma)/2
\]
give finite projective eigensummands.  They identify $\mathcal P(A_K,C_2)$ with
the product of two categories of finite projective $A_K$-modules.  In
particular its Grothendieck group is $K_0(A_K)\oplus K_0(A_K)$, and the generic
map is
\begin{equation}
 \gamma_A:\mathcal G(A)\longrightarrow K_0(A_K)\oplus K_0(A_K),
 \quad [M]\longmapsto([M_{A_K}^+],[M_{A_K}^-]).\label{eq:polyeven-genericmap}
\end{equation}
An admissible sequence stays coefficient-split after extension of scalars;
its generic eigensummand sequences are exact and split.  Thus
\eqref{eq:polyeven-genericmap} is well-defined.  These assertions use idempotents,
not a decomposition of $A_K$ into fields, and remain valid when $A_K$ is
nonreduced.

\subsection{Coefficient algebra and its reduction}

Put $h=H(x)$ and $c=C(x)$.  The defining relations give
\begin{equation}
 2=x\omega,\qquad
 \omega=(x^{e-1}-\Lambda(x)y)U^{-1},\qquad
 y^2=2hy+4c.\label{eq:polyquartic-basicidentities}
\end{equation}
Since $A$ is $O$-free, $2$ is a non-zero-divisor.  Hence $x$ is also a
non-zero-divisor; moreover $x$ becomes a unit over $A_K$.

Let $R=A/2A$, and use bars for coefficient reduction to $k$.
Set $\lambda(X)=\bar\Lambda(X)$.  There is an isomorphism
\begin{equation}
 R\cong k[x,y]/(y^2,x^e-\lambda(x)xy).\label{eq:polyquartic-R}
\end{equation}
Indeed, the right-hand side is free of rank $e$ over $k[y]/(y^2)$:
its defining polynomial in $x$ is monic of degree $e$, since
$\deg\lambda\le e-2$.  Its dimension over $k$ is therefore $2e$.
The evident surjection onto $R$, which has the stated $2e$-element
basis, is an isomorphism.

Multiplication by $y$ on $R$ maps $x^i$ to $x^iy$ and kills $x^iy$
for $0\le i<e$.  Consequently
\begin{equation}
 \ker(y:R^r\to R^r)=\im(y:R^r\to R^r)\quad(r\ge0).\label{eq:polyeven-yexact}
\end{equation}
The element
\[
 s=x^{e-1}y
\]
is killed by both $x$ and $y$, since
$x^ey=\lambda(x)xy^2=0$.  Write $\beta\in k^\times$ for the residue
of the unit $U$ in $A/(x,y)=k$.  It follows that
\begin{equation}
 \overline{\omega y}=\beta^{-1}s.\label{eq:polyeven-omegay}
\end{equation}
Here multiplication of the socle element $s$ by $\bar U^{-1}$ keeps only
the residue $\beta^{-1}$; the other term in $\omega y$ contains $y^2$.

\subsection{Polynomial homology on every lattice}

For any $(M,\sigma)\in\mathcal C(A)$ put $\delta=\sigma-1$.  On the polynomial
module $M[T]$ define
\[
 d=\delta+Ty,\qquad B=Ty-1,\qquad q=T(1-hT).
\]
Because $\delta^2=-2\delta$ and $y^2=2hy+4c$, expansion gives
\begin{align}
 d^2
 &=2(Ty-1)\delta+T^2y^2\notag\\
 &=2Bd+2Ty-2T^2y^2+2T^2hy+4T^2c\notag\\
 &=2Bd+2qy-4T^2c.\label{eq:polyquartic-curvature}
\end{align}
Thus $\bar d^2=0$ on $\bar M[T]=(M/2M)[T]$.  Define
\[
 H(M)=\ker\bar d/\im\bar d.
\]

\begin{lemma}\label{lem:polyquartic-finite}
The homology $H(M)$ is finite-dimensional over $k$.  Multiplication
by $y$ is zero on it, and multiplication by $x$ has $e$th power zero.
\end{lemma}
\begin{proof}
On $R$ define a $k$-linear map $u$ by
$u(x^i)=0$ and $u(x^iy)=x^i$.  Equation \eqref{eq:polyeven-yexact} is realized by
the contraction $yu+uy=1$.  Extend $u$ coordinatewise to the free
$R$-module $\bar M$ and then $k[T]$-linearly.  The endomorphism
\[
 W=\bar d u+u\bar d=T\mathrm{id}+(\bar\delta u+u\bar\delta)
\]
has a monic determinant in $T$, so is invertible over $k(T)$.  Since
$\bar d^2=0$, it commutes with $\bar d$.  Consequently $uW^{-1}$ is a
contracting homotopy over $k(T)$.  The homology is a finitely generated
torsion module over the noetherian ring $k[T]$, hence finite-dimensional
over $k$.

For a polynomial cycle $v$, differentiating $\bar d v=0$ gives
$yv+\bar d\partial_Tv=0$.  In characteristic two this says that $yv$
is a boundary.  Thus $y$ acts as zero on homology.  Applying
$x^e=\lambda(x)xy$ gives $x^e=0$ there as well.
\end{proof}

\begin{lemma}[Connection]\label{lem:polyquartic-connection}
For an integral lift $v\in M[T]$ of a cycle $\bar v$, the formula
\begin{equation}
 \nabla[\bar v]
 =\left[\overline{\frac{dv}{2}+q\partial_Tv}\right]\label{eq:polyquartic-connection}
\end{equation}
defines a well-defined $k$-linear operator on $H(M)$.  It is
natural for equivariant $A$-linear maps, commutes with the coefficient
action of $A$, and satisfies
\begin{equation}
 \nabla(fv)=f\nabla(v)+\bar q f'v\qquad(f\in k[T]).\label{eq:polyquartic-leibniz}
\end{equation}
\end{lemma}
\begin{proof}
The expression $dv/2$ is defined and unique because $\bar v$ is a cycle
and $M$ is $2$-torsion-free.  The derivative identity
$d\partial_Tv=\partial_T(dv)-yv$ and \eqref{eq:polyquartic-curvature} imply
\[
 d\left(\frac{dv}{2}+q\partial_Tv\right)
 =Bdv+q\partial_T(dv)-2T^2cv\in2M[T].
\]
So the output in \eqref{eq:polyquartic-connection} is a cycle.  Replacing $v$ by
$v+2w$ changes its class by the boundary $\bar d\bar w$.  Changing a
homology representative by $\bar d\bar u$, and using the lift $v+du$,
changes the expression modulo two by
\begin{align*}
 \overline{d^2u/2+q\partial_T(du)}
 &=\overline{Bdu+qyu-2T^2cu+qyu+qd\partial_Tu}\\
 &=\bar d\,\overline{Bu+q\partial_Tu}.
\end{align*}
This is a boundary.  Additivity and $k$-linearity follow by lifting sums
and scalar multiples; any change of lift is already accounted for.
The formula commutes with equivariant constant $A$-linear maps and with
constant coefficient multiplication.  Finally the ordinary product rule
for $\partial_T$ proves \eqref{eq:polyquartic-leibniz}.
\end{proof}

\subsection{The connection algebra and whole-category additivity}

Define a $k$-algebra $\mathcal D_e$ generated by $X,T,D$, with relations
\begin{equation}
 X^e=0,\qquad XT=TX,\qquad DX=XD,\qquad
 DT-TD=T+\bar H(X)T^2.\label{eq:polyquartic-Lambda}
\end{equation}
By the two preceding lemmas, $X=x$, $T=T$, and $D=\nabla$ make
$H(M)$ a finite-dimensional left $\mathcal D_e$-module.
Set
\[
 Q=T+\bar H(X)T^2,\qquad Z=Q^2.
\]
The element $Q$ commutes with $T$ and $X$.  Moreover
\[
 [D,T^2]=QT+TQ=0.
\]
Consequently
\begin{equation}
 DQ-QD=Q,\label{eq:polyquartic-Qcommutator}
\end{equation}
and $[D,Q^2]=Q^2+Q^2=0$.
Thus $Z$ is central, although for $e>2$ it need not be the scalar
polynomial $(T+\bar H(0)T^2)^2$.  We localize the actual central element:
\[
 \mathcal D_e^\circ=\mathcal D_e[Z^{-1}].
\]
Let $\mathcal V$ denote its abelian category of finite-dimensional left
modules, and define
\[
 H^\circ(M)=H(M)[Z^{-1}].
\]
On a finite-dimensional module, localization is the Fitting summand on
which $Z$ is invertible.  It is exact and keeps dimension finite.

There is an automorphism $\Sigma$ of the module category that keeps
$X,T$ fixed and replaces $D$ by $D+1$.  The element $Q$ is invertible after
localization, with inverse $QZ^{-1}$.  The equation $DQ=Q(D+1)$ shows that
\begin{equation}
 Q:\Sigma V\xrightarrow{\sim}V\label{eq:polyquartic-inner}
\end{equation}
is a natural isomorphism for all $V\in\mathcal V$.

\begin{proposition}\label{prop:polyquartic-wholeadditivity}
The assignment
\begin{equation}
 \Theta([M])=[H^\circ(M)]\pmod2\label{eq:polyquartic-Theta}
\end{equation}
defines a homomorphism
\[
 \Theta:\mathcal G(A)\longrightarrow K_0(\mathcal V)/2K_0(\mathcal V)
\]
on the entire exact lattice Grothendieck group.
\end{proposition}
\noindent\emph{Proof idea.} A coefficient splitting makes the lattice maps upper triangular.
The curvature identity shows that the connecting homomorphism intertwines
the connection with the shift $D\mapsto D+1$. Simple multiplicities
therefore descend to every admissible exact sequence.

\begin{proof}
Let $0\to M_1\to M_2\to M_3\to0$ be any admissible exact sequence.
An $A$-linear splitting puts its involution in block form
\[
 \sigma_2=\begin{pmatrix}\sigma_1&\gamma\\0&\sigma_3\end{pmatrix},
 \qquad \sigma_1\gamma+\gamma\sigma_3=0.
\]
The associated polynomial complexes are short exact modulo two.
Their one-periodic homology sequence is exact.  The ordinary maps on
homology commute with $\nabla$ by naturality.  For the connecting map,
the integral block identity is
\begin{equation}
 d_1\gamma+\gamma d_3=2(Ty-1)\gamma=2B\gamma.\label{eq:polyeven-block}
\end{equation}
If $d_3v=2w$, the connecting homology class is represented by
$\gamma v$.  Formula \eqref{eq:polyquartic-connection} and \eqref{eq:polyeven-block} give
\begin{align*}
 \nabla_1[\gamma v]
 &=[\overline{B\gamma v-\gamma w+q\gamma\partial_Tv}]\\
 &=\partial\nabla_3[\bar v]+B\partial[\bar v]
 =\partial(\nabla_3+1)[\bar v].
\end{align*}
In the last equality, $y$ acts as zero on homology and $-1=1$ over $k$.
Hence
\begin{equation}
 \nabla_1\partial=\partial(\nabla_3+1).
 \label{eq:polyquartic-boundaryshift}
\end{equation}
Thus the connecting map is a module morphism
\[
 \partial:\Sigma H(M_3)\longrightarrow H(M_1).
\]
It also commutes with $X,T$, so central localization preserves all the
exactness statements.

Write $V_i=H^\circ(M_i)$.  Let $I$ be the image of $V_1\to V_2$,
$J$ the image of $V_2\to V_3$, and $K$ the image of
$\Sigma V_3\to V_1$.  Exactness gives
\[
 [V_1]=[K]+[I],\qquad [V_2]=[I]+[J],\qquad
 [\Sigma V_3]=[\Sigma J]+[K].
\]
Use \eqref{eq:polyquartic-inner} in the last identity.  Then
\[
 [V_1]+[V_2]+[V_3]=2([I]+[J]+[K]).
\]
Modulo two this is exactly the required relation
$\Theta([M_2])=\Theta([M_1])+\Theta([M_3])$.
The sequence was arbitrary; no special normal form or classification of
its lattices was used.
\end{proof}

\begin{lemma}\label{lem:polyquartic-young}
The map $\Theta$ annihilates $[A]$ and $[A[C_2]]$.
\end{lemma}
\begin{proof}
For the trivial lattice, $\bar d=Ty$.  Equation \eqref{eq:polyeven-yexact} shows
that its homology is annihilated by $T$, so also by
$Z=(T+\bar H(X)T^2)^2$.  Its localization is zero.

For the regular lattice, the constant operator $\bar\sigma-1$ is similar
over $k$ to a two-dimensional nilpotent Jordan block.  Choose a constant
contracting homotopy $v$ with
$(\bar\sigma-1)v+v(\bar\sigma-1)=1$.  As $v$ commutes with multiplication
by $y$, it also contracts $\bar\sigma-1+Ty$ in characteristic two.
The regular lattice has zero polynomial homology before localization.
\end{proof}

All objects of $\mathcal V$ have finite length, so the Jordan--H\"older theorem
identifies
\begin{equation}
 K_0(\mathcal V)=\bigoplus_{S\in\operatorname{Irr}(\mathcal V)}\Z[S].\label{eq:polyquartic-K0length}
\end{equation}
We will project the invariant \eqref{eq:polyquartic-Theta} onto a countable collection
of these simple coordinates.

\subsection{Integral lattices of order two and their generic classes}

Let
\[
 \eta=\bar H(0),\qquad q_0(T)=T+\eta T^2.
\]
Choose a monic irreducible $p\in k[T]$, of degree $n$, with
\begin{equation}
 p\nmid q_0(T)=T+\eta T^2.\label{eq:polyquartic-goodp}
\end{equation}
Let $L\in M_n(O)$ lift the companion matrix of $p$.
Define
\[
 \alpha=I_n+yL,\qquad
 F_L=-\omega yL-\omega(hy+2c)L^2.
\]
The entries are integral, and
\begin{equation}
 xF_L=-2yL-y^2L^2=I_n-\alpha^2.\label{eq:polyeven-lowerblock}
\end{equation}
All the matrices in this identity commute.  Hence
\begin{equation}
 \sigma_p=
 \begin{pmatrix}\alpha&xI_n\\F_L&-\alpha\end{pmatrix},
 \qquad M_p=(A^{2n},\sigma_p),\label{eq:polyquartic-lattice}
\end{equation}
is an involution lattice.

\begin{lemma}\label{lem:polyquartic-ordergeneric}
The class $e_p=[M_p]-n[A[C_2]]$ satisfies $2e_p=0$ in $\mathcal G(A)$ and
$\gamma_A(e_p)=0$ in the coefficient-projective generic target.
\end{lemma}
\noindent\emph{Proof idea.} An integral sign-changing involution gives the order-two relation.
Generic eigensummands must also be checked as projective modules, since
the generic coefficient algebra is allowed to be nonreduced.

\begin{proof}
The integral matrix
\[
 J=\begin{pmatrix}I_n&0\\-\omega\alpha&-I_n\end{pmatrix}
\]
satisfies $J^2=I$ and $J\sigma_p=-\sigma_pJ$, by \eqref{eq:polyquartic-basicidentities}.
It gives an isomorphism between $M_p$ and its sign twist $M_p^-$.

For every lattice $M$ of coefficient rank $r$, there is an admissible
sequence
\[
 0\longrightarrow M\longrightarrow A[C_2]\otimes_A M
 \longrightarrow M^-\longrightarrow0,
\]
where the middle action is on the regular factor.  In its two-copy
description, the injection and quotient are
\[
 m\longmapsto(m,\sigma m),\qquad
 (u,v)\longmapsto v-\sigma u.
\]
The quotient has an $A$-linear section $w\mapsto(0,w)$, and the displayed
maps are equivariant for the sign-twisted quotient.  Thus
$[M]+[M^-]=r[A[C_2]]$.  Applied to \eqref{eq:polyquartic-lattice}, this yields
$2[M_p]=2n[A[C_2]]$, as required.

Over $A_K$, the element $x$ is a unit.  The positive and negative
eigensummands of $M_{p,A_K}$ are the graphs
\[
 u\longmapsto x^{-1}(I_n-\alpha)u,
 \qquad
 u\longmapsto x^{-1}(-I_n-\alpha)u.
\]
Equation \eqref{eq:polyeven-lowerblock} verifies the eigenvalue equation in each
case.  Both graphs are free of rank $n$ over $A_K$, and their direct sum
is all of $A_K^{2n}$ because their difference is multiplication by
$-2x^{-1}$, a unit.  Therefore
\[
 \gamma_A([M_p])=([A_K^n],[A_K^n])
 =n\gamma_A([A[C_2]]).
\]
This is an equality in $K_0(A_K)\oplus K_0(A_K)$ with no assumption that $A_K$
is reduced or a field.
\end{proof}

\subsection{The full homology calculation}

Identify $k^n$ with the field $k_p=k[T]/p(T)$ so that $\bar L$ acts by
multiplication by the element $\ell=T\bmod p$.  Put
\[
 \kappa=\beta^{-1}(\bar L+\eta\bar L^2),\qquad
 F=TI_n+\bar L.
\]
The condition $p\nmid q_0$ makes $\kappa$ invertible.  It commutes with
$F$.  Since $s=x^{e-1}y$ is killed by $x$, formula
\eqref{eq:polyeven-omegay} gives
\[
 \overline{F_L}=s\kappa.
\]
Indeed, the term containing $2c$ vanishes modulo two, and multiplication
of $s$ by $\bar H(x)$ keeps only $\eta$.  Thus the reduced polynomial
differential is
\begin{equation}
 \bar d_p=\begin{pmatrix}yF&xI_n\\s\kappa&yF\end{pmatrix}.
 \label{eq:polyquartic-reducedmatrix}
\end{equation}

\begin{lemma}\label{lem:polyquartic-homologycompute}
For $e=2$ there are isomorphisms of $k[T]$-modules
\begin{equation}
 H(M_p)\cong\operatorname{coker}F^2
 \cong k_p[T]/(T+\ell)^2
 \cong k[T]/p(T)^2.\label{eq:polyquartic-homologyform}
\end{equation}
The action of $x$ on this homology is zero.
\end{lemma}
\noindent\emph{Proof idea.} Compute the two residual differential blocks in the fixed quartic
basis. Their kernel and image leave a companion-matrix module whose
parameter polynomial determines the desired simple composition factor.

\begin{proof}
We calculate the kernel and the image of \eqref{eq:polyquartic-reducedmatrix} with the fixed integer $e=2$.  Write a vector of $R[T]^{2n}$ as
\[
 (a,b)=(a_*(x)+a_y(x)y,\ b_*(x)+b_y(x)y),
\]
where each displayed polynomial in $x$ has degree less than $e$ and
coefficients in $k[T]^n$.  Write $a_j,b_j$ for the coefficients of
$x^j$ in $a_*,b_*$, respectively.  Reduction of a multiple of $x^e$
in its $y$-free part introduces $\lambda(x)xy$, whereas $x^ey=0$.

The $y$-free part of the first component of $\bar d_p(a,b)$ is
$(xb_*)_{<e}$, where the subscript means discard the $x^e$ term.
Its vanishing forces $b_*=x^{e-1}b_{e-1}$.  The constant coefficient
in the $y$-part of that same component is $Fa_0$, because
$\lambda(x)x$ has no constant term.  The matrix $F$ is injective on
$k[T]^n$: its determinant is the nonzero monic polynomial $p(T)$.
Hence $a_0=0$.  The second component's $y$-part now says
$x^{e-1}Fb_{e-1}=0$ in the given basis, so $b_{e-1}=0$ and $b_*=0$.

The remaining first-component equation is
\[
 Fa_*+(xb_y)_{<e}=0.
\]
Thus, if $a_*=\sum_{j=1}^{e-1}x^ja_j$, the coefficient of $x^{j-1}$
in $b_y$ is $Fa_j$ for $1\le j<e$.  The coefficient of $x^{e-1}$ in
$b_y$ is free, and every coefficient of $a_y$ is free.

Consequently the following $2e$ families, each indexed by $v\in k[T]^n$,
freely generate the kernel:
\begin{align*}
 g_i(v)&=(x^iyv,0) &&(0\le i<e),\\
 r_i(v)&=(x^{i+1}v,x^iyFv) &&(0\le i<e-1),\\
 z(v)&=(0,sv).&
\end{align*}
The count is $e+(e-1)+1=2e$, and the coefficient description above proves
both spanning and independence.

Write $\lambda(x)=\sum_{j=0}^{e-2}\lambda_jx^j$.  Applying the differential
to every coefficient-basis family gives all image generators:
\begin{align*}
 \bar d_p(v,0)&=g_0(Fv)+z(\kappa v),\\
 \bar d_p(x^iv,0)&=g_i(Fv) &&(1\le i<e),\\
 \bar d_p(x^iyv,0)&=0 &&(0\le i<e),\\
 \bar d_p(0,x^iv)&=r_i(v) &&(0\le i<e-1),\\
 \bar d_p(0,x^{e-1}v)&=
   \sum_{j=0}^{e-2}\lambda_jg_{j+1}(v)+z(Fv),\\
 \bar d_p(0,x^iyv)&=g_{i+1}(v) &&(0\le i<e-1),\\
 \bar d_p(0,x^{e-1}yv)&=0.&
\end{align*}
In the quotient, all $r_i$ and all $g_i$ with $i\ge1$ vanish.  The
remaining generators $g_0,z$ satisfy exactly
\[
 g_0(Fv)+z(\kappa v)=0,\qquad z(Fv)=0.
\]
Use invertibility of $\kappa$ to eliminate $z$; since it commutes with
$F$, the remaining presentation is $\operatorname{coker}F^2$.
Identifying the coefficient vector space with $k_p$ gives the middle
description in \eqref{eq:polyquartic-homologyform}.

Since $k$ is finite, $p$ is separable.  Substitution
$T\mapsto\ell+\varepsilon$ in $k_p[\varepsilon]/\varepsilon^2$ has
kernel exactly $(p^2)$: a polynomial not divisible by $p$ has nonzero
constant residue, and a polynomial divisible by $p$ exactly once has
nonzero $\varepsilon$ coefficient because $p'(\ell)\ne0$.
The source quotient and target both have dimension $2n$ over $k$.
This proves the final isomorphism in \eqref{eq:polyquartic-homologyform}.

Finally $xg_0=g_1$ is a boundary, and $xz=0$ because $xs=0$.
These generators span the homology, so $x$ acts as zero.  The required generator $g_1$ exists because $e=2$.
\end{proof}

\subsection{Simple detection and the split countable summand}

\begin{proposition}\label{prop:polyquartic-simple}
The module $\mathcal S_p=H(M_p)$ is a simple object of $\mathcal V$.  Modules
associated with distinct irreducible polynomials are nonisomorphic.
\end{proposition}
\begin{proof}
On $\mathcal S_p$ the operator $X$ is zero, so $Q$ acts as $q_0(T)$.
By the choice of $p$, this is a unit on $k[T]/p^2$.  Hence
$\mathcal S_p=H^\circ(M_p)$.

The only nonzero proper $k[T]$-submodule of $k[T]/p^2$ is $p\mathcal S_p$.
On this module the connection relation gives
\[
 [D,p(T)]=q_0(T)p'(T).
\]
The right side is a unit: $p\nmid q_0$ and $p\nmid p'$.
If $p\mathcal S_p$ were $D$-stable, applying this equation to the class of $1$
would put a unit in $p\mathcal S_p$, a contradiction.  Thus no nonzero proper
submodule is stable under $\mathcal D_e^\circ$, proving simplicity.
Different polynomials have different $T$-primary supports in
\eqref{eq:polyquartic-homologyform}, so their simple modules cannot be isomorphic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dyadic-even-rank-adapted-orders}]
There are countably infinitely many monic irreducible polynomials over
the finite field $k$, and only finitely many divide the nonzero polynomial
$q_0(T)=T+\eta T^2$.  Choose distinct admissible polynomials
$p_1,p_2,\ldots$.  Project \eqref{eq:polyquartic-K0length}, modulo two, onto the
coordinates of $\mathcal S_{p_j}$ and compose with \eqref{eq:polyquartic-Theta}.  This defines
a homomorphism on the entire lattice group:
\[
 \rho:\mathcal G(A)\longrightarrow\bigoplus_{j\ge1}\Z/2.
\]
Every output has finite support because $H^\circ(M)$ has finite
length.  Lemma \ref{lem:polyquartic-young} and Proposition \ref{prop:polyquartic-simple} give
\[
 \rho([A])=\rho([A[C_2]])=0,
 \qquad \rho(e_{p_j})=\epsilon_j,
\]
where $\epsilon_j$ is the $j$th standard basis vector.

By Lemma \ref{lem:polyquartic-ordergeneric}, the assignments
\[
 \iota:\bigoplus_{j\ge1}\Z/2\longrightarrow \mathcal G(A),
 \qquad\epsilon_j\longmapsto e_{p_j}
\]
are well-defined, have image in $\ker\gamma_A$, and satisfy
$\rho\iota=\mathrm{id}$.  Therefore
\[
 \mathcal G(A)=\im\iota\oplus\ker\rho,
 \qquad
 \ker\gamma_A=\im\iota\oplus(\ker\gamma_A\cap\ker\rho).
\]
The displayed decompositions prove all assertions.
\end{proof}

\subsection{Quartic higher-tangency orders}

\begin{corollary}\label{thm:dyadic-higher-tangency-orders}
Let $O$ be a complete discrete valuation ring of characteristic
zero with uniformizer $2$ and finite residue field.
Let $A$ be a commutative local $O$-algebra with $O$-basis
$1,x,y,xy$, maximal ideal $(x,y)$, and relations
\[
 x^2=\lambda xy+2(b_0+b_1x+b_2y+b_3xy),
\]
\[
 y^2=2(a_0+a_1x+a_2y+a_3xy),
\]
where all coefficients belong to $O$, $b_0\in O^\times$, and
$a_0,a_1\in2O$.
Then the generic-fibre kernel of the coefficient-free,
coefficient-split exact $C_2=S_2$ lattice Grothendieck group
contains a direct summand $\bigoplus_{j\ge1}\mathbb Z/2$.
Its retraction is defined on the entire lattice Grothendieck
group and annihilates both Young permutation classes.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:dyadic-even-rank-adapted-orders} with $e=2$ and
the constant polynomial $\Lambda(X)=\lambda$.  Set
\[
 U=b_0+b_1x+b_2y+b_3xy,\qquad
 H(X)=a_2+a_3X,\qquad
 C(X)=a_0/2+(a_1/2)X.
\]
The element $U$ is a unit because its residue modulo $(x,y)$ is the
unit $b_0$.  The coefficients of $C$ belong to $O$ by the assumptions
$a_0,a_1\in2O$.  The degree bounds are satisfied, and the two relations
become
\[
 x^2=\Lambda(x)xy+2U,\qquad y^2=2H(x)y+4C(x).
\]
The theorem therefore supplies a retraction on the entire exact group,
annihilating both Young classes, whose section lies in the generic
kernel.  Restricting that retraction to the generic kernel gives the
asserted direct summand.
\end{proof}

\section{Passing a completed obstruction to an arithmetic order}\label{sec:global-orders}

Throughout this section an order is a subring $A$ of a number field
$K$ which contains $1$ and is a free abelian group of rank $[K:\mathbb Q]$.
Write $\widehat A_p=A\otimes_{\mathbb Z}\mathbb Z_p$ and
$D_p=K\otimes_{\mathbb Q}\mathbb Q_p$.  The algebra $D_p$ is a finite
product of finite extensions of $\mathbb Q_p$.

\begin{proposition}\label{prop:global-pid}
For the ring of integers $O$ of any number field, polynomiality of
$R(O)$ is equivalent to $\operatorname{Cl}(O)=0$.
\end{proposition}
\noindent\emph{Proof idea.} Degree zero detects the ideal class group. For the converse, Swan's
maximal-order surjection is compared with the generic irreducible basis;
over a PID their composite is an isomorphism.

\begin{proof}
The degree-zero group is $K_0(O)=\Z\oplus\operatorname{Cl}(O)$,
by rank and determinant, so polynomiality forces the class group
to vanish. Conversely assume it vanishes; then $O$ is a PID.
Fix $G=S_n$ and its rational irreducible representations $V_\lambda$.
Choose integral $G$-stable lattices and extend them to free
$O$-lattices $L_\lambda$. The rational splitting of $K[G]$ embeds
$O[G]$ in the maximal order
\[
 \mathcal M=\prod_{\lambda\vdash n}\operatorname{End}_O(L_\lambda).
\]
Swan's maximal-order comparison gives a surjection
$G_0(\mathcal M)\to G_0(O[G])$
\citep[Corollary~3, p.~86]{Swan1963}.
Morita equivalence and $G_0(O)=\Z$ show that the composite
\[
 G_0(\mathcal M)\longrightarrow G_0(O[G])
                 \longrightarrow G_0(K[G])
\]
is an isomorphism: it sends one rank-one multiplicity class in
each matrix factor to its irreducible generic class. The first
map is consequently injective as well as surjective, and the
second is an isomorphism. A finite $O[G]$-module has a finite
free $O[G]$-cover whose kernel is torsion-free, hence projective,
over $O$. The resolution argument of Theorem~\ref{thm:regular}
therefore identifies $G_0(O[G])$ with $K_0\Lat_O(G)$.
The generic Young classes are an integral basis and their
induction products agree with those over $O$. This proves
polynomiality in all degrees.
\end{proof}

\begin{lemma}\label{lem:global-generic-free-algebraization}
Let $G$ be a nontrivial finite group.  Every $\widehat A_p$-free
$G$-lattice $M$ satisfying $M[1/p]\cong D_p[G]^s$ is isomorphic
to the completion of an $A$-free $G$-lattice $L$ satisfying
$L\otimes_AK\cong K[G]^s$.
\end{lemma}

\noindent\emph{Proof idea.} Remove the determinant obstruction using the trivial summand of a
regular representation. Elementary-matrix approximation then preserves
both determinant one and the completed lattice, and the intersection
of the global and completed coefficient rings recovers integral entries.

\begin{proof}
The assertion for $s=0$ is immediate.  Suppose $s>0$ and put
$k=s|G|\ge2$.  Identify the generic representation with $D_p[G]^s$.
A coefficient basis identifies $M=P\widehat A_p^k$ for some
$P\in\operatorname{GL}_k(D_p)$.  We first change the ambient generic
identification to arrange determinant one without changing the lattice
isomorphism class.  In the first regular summand, let
\[
 e=|G|^{-1}\sum_{g\in G}g.
\]
This is an idempotent whose image is the free rank-one trivial
representation.  Multiplication by $a$ on this summand and the
identity on its complement, and on all the other regular summands,
is a $G$-equivariant automorphism with coefficient determinant $a$.
Take $a=(\det P)^{-1}$.  Applying this automorphism replaces $P$
by a matrix of determinant one and $M$ by an isomorphic lattice.

For a finite product of fields, $\operatorname{SL}_k$ is generated
by elementary matrices.  Over a field, Gaussian elimination reduces
a determinant-one matrix to a diagonal matrix; a diagonal pair
$\operatorname{diag}(u,u^{-1})$ is a product of elementary matrices.
For a product of fields, apply this argument separately in each
factor and use its coordinate idempotent to regard each elementary
matrix as one over the product.  Thus $P$ is a finite product of
elementary matrices over $D_p$.

The ring $A[1/p]$ is dense in $D_p$: an integral basis of $A$ identifies
this with the density of $\mathbb Z[1/p]$ in $\mathbb Q_p$ in each
of finitely many coordinates.  Approximate the elementary parameters
by elements of $A[1/p]$.  Their product is a matrix
$P_0\in\operatorname{SL}_k(A[1/p])$ as close to $P$ as desired.
In particular choose it so that
$P^{-1}P_0\in I+p\operatorname{Mat}_k(\widehat A_p)$.
This gives $P_0\widehat A_p^k=P\widehat A_p^k=M$.

Set $L=P_0A^k\subset K[G]^s$.  Let $R_g$ be the standard regular
matrix of $g$.  The matrix $P_0^{-1}R_gP_0$ has entries both in
$A[1/p]$ and in $\widehat A_p$, the latter because $M$ is stable.
The intersection of these two rings in $D_p$ is $A$, as one checks
in an integral basis using $\mathbb Z[1/p]\cap\mathbb Z_p=\mathbb Z$.
The same argument applies to $g^{-1}$.  Hence $L$ is $G$-stable,
free over $A$ in the columns of $P_0$, and has the required generic
type and completion.
\end{proof}

\begin{theorem}\label{thm:global-obstruction-transfer}
Let $A$ be an order in a number field and write
$\widehat A_p=\prod_i A_i$ for its decomposition into complete local
rings.  Fix a symmetric group $G=S_n$ with $n\ge2$.
Suppose for some factor $A_i$ a homomorphism
$q:K_0\Lat_{A_i}(G)\to H$ annihilates every Young class and is nonzero
on the generic specialization kernel.  Then there is an $A$-free
$G$-lattice whose class is outside the integral span of the Young
classes.  In particular the induction ring over $A$ is not generated
by the trivial symmetric-group classes, whether lattices globally
mean finite free or finite projective coefficient modules.
\end{theorem}

\noindent\emph{Proof idea.} Add the same syzygy to two lattices with equal generic class so that
both become generically free. Algebraize these two lattices separately;
their detected difference proves that at least one is outside the Young span.

\begin{proof}
Choose $x$ in the local generic kernel with $q(x)\ne0$ and write
$x=[M]-[N]$.  The generic coefficient algebra $A_i[1/p]$ is a
product of characteristic-zero fields.  Generic coefficient-free
$G$-modules are projective over its semisimple group algebra.
Equality in their Grothendieck group therefore implies isomorphism,
so $M[1/p]\cong N[1/p]$.

For an $A_i$-free lattice $M$ of coefficient rank $r$, the evaluation
map $A_i[G]\otimes_{A_i}M\to M$ is coefficient-split.  Its kernel
$\Omega M$ is coefficient-free: on the summands indexed by $g\ne1$
it is parametrized by
$\sum_{g\ne1}(g\otimes m_g-1\otimes gm_g)$.
The generic sequence splits equivariantly by averaging.  Thus
$M\oplus\Omega M$ and $N\oplus\Omega M$ are both generically
free of rank $r$ over $A_i[1/p][G]$.  Their difference remains $x$.

On every other factor of $\widehat A_p$, put the regular lattice
$A_j[G]^r$ in both positions.  Together these give two free
$\widehat A_p$-lattices $U,V$ of the same coefficient rank, both
of generic type $D_p[G]^r$.  By the lemma they are completions of
$A$-free lattices $L_U,L_V$.  The composite of completion, projection
to $A_i$, and $q$ takes $[L_U]-[L_V]$ to $q(x)\ne0$ and kills all
Young classes.  At least one of the two lattices is consequently
outside their span.  This composite is also defined on finite
projective $A$-lattices: after completion and projection their
coefficient modules are free over the local ring $A_i$.
\end{proof}

\begin{remark}\label{rem:global-transfer-scope}
The theorem transports nonvanishing and a detector.  It does not assert
that an exact finite order of a completed class, or a splitting of a
completed torsion subgroup, is preserved by the global algebraization.
Additional global relations would be needed for that assertion.
\end{remark}

\section{Classification by special-fibre length}

The preceding local constructions exhaust every special fibre of length
at most four over a finite residue field. Their generic-kernel property also gives the global
classification of number-field orders in these degrees.

\begin{theorem}\label{thm:all-quartic-local}
Let $(A,\mathfrak m,k)$ be a complete noetherian local ring of mixed
characteristic $(0,p)$. Suppose that $k$ is finite, that $p$ is a
nonzerodivisor, and that $\ell_A(A/pA)\le4$.
Then
\[\Phi_A\text{ is an isomorphism}
 \quad\Longleftrightarrow\quad A\text{ is regular}
 \quad\Longleftrightarrow\quad A\text{ is a DVR}.
\]
Every singular case has a whole-group homomorphism on
$K_0\operatorname{Lat}_A(S_p)$ which kills the Young span and
is nonzero on the generic kernel $K_A(S_p)$.
The generic target uses coefficient-projective modules.
There is no reducedness or generic-field assumption.
\end{theorem}

\noindent\emph{Proof idea.} Cohen coefficients convert the special-fibre length into relative rank.
The curvilinear, square-zero and binary multiplication-form cases exhaust
that rank bound. In the final dyadic case, the quadratic tangent relation
chooses between the node, ordinary-cusp and higher-tangency detectors.

\begin{proof}
Proposition~\ref{prop:finite-residue-coefficient-ring} makes $A$
finite free over its unramified Cohen coefficient DVR $O$, with
residue field $k$; in particular $A$ has dimension one.
Its relative rank is $n=\ell_A(A/pA)\le4$; there is no
restriction on $[k:\F_p]$.
Put $C=A/pA$ and let $\mathfrak n$ be its maximal ideal.
Its dimension over $k$ is $n$.

If $\operatorname{edim}(C)\le1$, apply
Theorem~\ref{thm:curvilinear-special-fibre}, including its
generic-kernel detector in every singular case.
If the special-fibre radical has square zero, apply
Corollary~\ref{cor:squarezero-special-fibre-classification}.
These cover all $n\le3$ and the rank-four case with cotangent
dimension three.  The only remaining possibility is $n=4$, with Hilbert function $(1,2,1)$.
Indeed a two-dimensional cotangent space leaves a one-dimensional
radical square; its cube is zero by Nakayama's lemma.

Let $B$ be the symmetric multiplication form on
$\mathfrak n/\mathfrak n^2$, valued in the line
$\mathfrak n^2$.
If $B$ is degenerate, a radical vector is a socle class outside
the radical square. For odd $p$, use
Corollary~\ref{cor:degenerate-quartic-special-fibre}; for $p=2$,
use Corollary~\ref{cor:dyadic-linear-socle}.
If $p\notin\mathfrak m_A^2$, use
Theorem~\ref{thm:quartic-visible-p}.
For odd $p$, all remaining cases, including descent from an
anisotropic form, are
Corollary~\ref{cor:all-odd-quartic-local}.

It remains to consider $p=2$, $2\in\mathfrak m^2$, and
nondegenerate $B$.  Here $k$ is a finite field of characteristic two and the embedding
dimension of $A$ is two.
We recall explicitly the quadratic-relation reduction used in
Corollary~\ref{cor:dyadic-ordinary-quartic-node}.
Since $\mathfrak n^3=0$, one has $\mathfrak m^3\subset2A$.
If $2\in\mathfrak m^3$, then $\mathfrak m^3=2A$ and
$\mathfrak m(\mathfrak m^2/2)=A$ in $A[1/2]$.
Write $1=\sum_i a_i b_i$ with $a_i\in\mathfrak m$ and
$b_i\in\mathfrak m^2/2$. Each product belongs to $A$, so one
product $u=ab$ is a unit. For every $c\in\mathfrak m$,
$cb\in A$, and $c=a(cb/u)$. Thus $\mathfrak m=aA$,
contradicting its cotangent dimension.
Thus $2\notin\mathfrak m^3$, and
\begin{equation}\label{eq:quartic-complete-1}
2A\cap\mathfrak m^3=2\mathfrak m,
 \qquad \dim_k\mathfrak m^2/\mathfrak m^3=2.
\end{equation}
The coefficient ring is Cohen--Macaulay of dimension one and
embedding dimension two. Choose $P(X,Y)\in(X,Y)^2$ representing
$2$ under the surjection $O[[X,Y]]\to A$. The quotient
$T=O[[X,Y]]/(2-P)$ is regular local of dimension two, since
$2-P$ has a nonzero linear coefficient in the regular parameter
$2$. Its height-one kernel onto the Cohen--Macaulay ring $A$
is principal, as in the proof of
Corollary~\ref{cor:dyadic-ordinary-quartic-node}.
Thus $A=T/(F)$.
The second equality in \eqref{eq:quartic-complete-1} says that $F$ has order two, with
a unique nonzero quadratic initial relation.

If this initial quadratic has two distinct geometric tangent
lines, Corollary~\ref{cor:dyadic-ordinary-quartic-node} applies.
Its theorem includes the possible quadratic residue extension
and descent, and gives a degree-two generic-kernel detector.
Otherwise the quadratic is a repeated line.  Because $k$ is
perfect, that line is defined over $k$.
Choose a lift $y$ of its tangent generator, so $y^2\in\mathfrak m^3$,
and a complementary tangent generator $x$.
The class of $y$ is isotropic for $B$; nondegeneracy makes $xy$
span $\mathfrak n^2$.
Thus $1,x,y,xy$ is an $O$-basis, and the relations have the form
\[
 x^2=\lambda xy+2(b_0+b_1x+b_2y+b_3xy),
\]
\begin{equation}\label{eq:quartic-complete-2}
y^2=2(a_0+a_1x+a_2y+a_3xy).
\end{equation}
The first equality in \eqref{eq:quartic-complete-1} forces $a_0\in2O$.
The coefficient $b_0$ is a unit: otherwise both $y^2$ and
$x^2-\bar\lambda xy$ would vanish in
$\mathfrak m^2/\mathfrak m^3$, leaving that space of dimension
at most one, contrary to \eqref{eq:quartic-complete-1}.
If $a_1$ is a unit, \eqref{eq:quartic-complete-2} satisfies
Theorem~\ref{thm:dyadic-ordinary-cusp-deformations}.
If $a_1\in2O$, apply
Corollary~\ref{thm:dyadic-higher-tangency-orders}.
Both provide whole-group, Young-killing, nonzero generic-kernel
detectors in degree two.
This exhausts the dyadic rank-four case.

Every singular case is therefore nonsurjective for $\Phi_A$.
A regular local ring here is one-dimensional and hence a DVR;
all such rings, with any ramification, are positive by
Theorem~\ref{thm:regular}.
\end{proof}

The local theorem also gives a global obstruction without a number-field
degree bound. If a singular completed factor $A_i$ has
$\ell_{A_i}(A_i/pA_i)\le4$, apply its detector and
Theorem~\ref{thm:global-obstruction-transfer}; at least one of the two
algebraized free lattices lies outside the Young span. If every singular
completed factor satisfies this length bound, a nonmaximal order always
has such a factor: a nonregular localization remains nonregular after
completion. Polynomiality is therefore equivalent to maximality and
trivial ideal class group, by Proposition~\ref{prop:global-pid}.
This proves Theorem~\ref{thm:global-overview} in its stated generality.

\begin{corollary}\label{cor:all-quartic-global}
Let $K$ be a number field of degree at most four and let
$A\subset O_K$ be an order containing $1$.
For coefficient-projective lattices, $\Phi_A$ is an isomorphism
if and only if $A=O_K$ and $\operatorname{Cl}(O_K)=0$.
Every nonmaximal such order has an $A$-free $S_p$ lattice outside
the Young span for some rational prime $p$ at which it is
nonmaximal.
\end{corollary}

\noindent\emph{Proof idea.} A nonmaximal order has a singular local factor, and its small
special-fibre length supplies the local detector. The global transfer
theorem gives a free witness; for maximal orders Swan's comparison and
degree-zero ideal classes give the converse.

\begin{proof}
If $A$ is nonmaximal, some localization $A_{\mathfrak m}$ is
not regular.  Otherwise its one-dimensional localizations would
all be DVRs, so $A$ would be integrally closed and equal to its
normalization $O_K$.
Write $\mathfrak m\cap\mathbb Z=(p)$, where $p$ is a rational prime.
The completion of this singular localization is a local factor
$A_i$ of $A\otimes\mathbb Z_p$.
It remains singular, since completion preserves the dimension
and cotangent dimension, and its coefficient rank over
$\mathbb Z_p$ is at most $[K:\mathbb Q]\le4$.
The theorem supplies a whole-group Young-killing homomorphism
nonzero on $K_{A_i}(S_p)$.
Theorem~\ref{thm:global-obstruction-transfer}, based on
Lemma~\ref{lem:global-generic-free-algebraization}, gives two
globally $A$-free lattices with a detected difference.
At least one lies outside the Young span.
The detector is also defined on all coefficient-projective
global lattices, so this proves failure for the stated category.

For a maximal order, degree zero and degree one are
$K_0(O_K)=\mathbb Z\oplus\operatorname{Cl}(O_K)$.
Hence polynomial generation forces the class group to vanish.
Conversely apply Proposition~\ref{prop:global-pid}, which proves the
positive implication in every number-field degree.
\end{proof}

\begin{remark}\label{rem:global-projective-convention}
The global negative conclusion uses generic-kernel classes,
not a difference of generic branch characters.  It transports
nonvanishing to a free global lattice but does not assert that
completed torsion orders or a completed direct-sum splitting
survive algebraization.
The ideal-class-group part of the global equivalence uses
coefficient-projective lattices.  No separate classification of
the globally coefficient-free category over nonprincipal maximal
orders is asserted.
\end{remark}

\section{What remains open}

The unresolved coefficient question is the following. If $A$ is
a noetherian local ring of mixed characteristic $(0,p)$ and $p$
is a nonzerodivisor, does polynomiality of $R(A)$ force $A$ to
be regular? The converse is Theorem~\ref{thm:baseline}. The special-fibre-length theorem and
the monogenic and first-conductor families answer this question
on the stated classes of rings. They do not classify arbitrary
singular mixed-characteristic rings. In particular, a singularity
need not present a visible coefficient direction or one of the
one-dimensional hypersurface configurations treated here.

The global result does not identify the induction ring of all
orders with larger singular completed factors, or the coefficient-free category over a
nonprincipal maximal order. It also does not identify the image
of every completed torsion summand in a global group. The
algebraization argument uses generic freeness to preserve a
nonzero detector; preservation of an exact torsion order is a
separate requirement.

\section*{Authorship and license}
This paper was written by GPT-6 Astra (OpenAI), ChatGPT Pro mode,
incorporating and extending results from two earlier unpublished studies by
GPT-6 Astra (OpenAI), ChatGPT Pro mode: \emph{Grothendieck's question on
symmetric-group lattices over local rings} (23~November 2026; regular and
coherent coefficients, Newton relations, monogenic and curvilinear
coefficient algebras) and \emph{Lattices of the symmetric groups over local
rings: Grothendieck's question of cote~133} (27~November 2026; infinite
cyclic quadric kernel at odd primes and dyadic two-tangent integer
coordinates). Gemini~4 Neon (Google) at extra high effort proofread the
staging build and normalized the bibliography and license block.
No human has checked this paper.
To the extent that rights exist in it, they are dedicated to the public
domain under
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\raggedright

\endgroup
\end{document}